\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{placeins,titlesec,aliascnt}
\usepackage{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\colorlet{linkink}{blue}
\definecolor{deep}{HTML}{1F526D}
\definecolor{teal}{HTML}{13746E}
\definecolor{rust}{HTML}{AD562D}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
  pdftitle={},pdfcreator={},pdfproducer={},pdfcreationdate={},pdfmoddate={},
  pdfauthor={},pdfsubject={},pdfkeywords={}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\setlist[enumerate]{topsep=5pt,itemsep=3pt,parsep=0pt,partopsep=0pt}
\titlespacing*{\section}{0pt}{2.5ex plus .8ex minus .2ex}{1.3ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2ex plus .6ex minus .2ex}{1ex plus .2ex}
\titlespacing*{\paragraph}{0pt}{2ex plus .5ex minus .2ex}{1em}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{9pt plus 2pt minus 1pt}
 \setlength{\belowdisplayskip}{9pt plus 2pt minus 1pt}
 \setlength{\abovedisplayshortskip}{3pt plus 2pt}
 \setlength{\belowdisplayshortskip}{6pt plus 2pt}
 \setlength{\textfloatsep}{12pt plus 3pt minus 2pt}
 \setlength{\intextsep}{10pt plus 2pt minus 1pt}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}
\newcommand{\E}{\mathbb{E}}

\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\g}{\gamma}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pos}[1]{\big[#1\big]_+}
\newcommand{\LB}{\mathcal L}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\cfo}{C_{\mathrm{FO}}}
\newcommand{\kfo}{k_{\mathrm{FO}}}

\title{Sharp Sample Complexity and Polynomial-Time\\ Learning for the Free-Order Prophet Inequality}
\author{Andr\'es Cristi\thanks{EPFL, Switzerland,
  \textsf{\textnormal{\{}andres.cristi,jiechen.zhang\textnormal{\}}@epfl.ch}.}%
  \and
  Jiechen Zhang\footnotemark[1]%
}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the free-order prophet inequality, a decision maker chooses the
order in which to inspect $n$ independent nonnegative random variables.
The order is fixed before any online value is revealed. At each
inspection the decision maker must immediately accept or reject the
value, selecting at most one. Let $\cfo$ be the optimal competitive
ratio against the expected maximum when the distributions are known,
uniformly over all finite $n$. We study how many independent samples
from each unknown distribution suffice to achieve ratio $\cfo-\eps$.
We allow arbitrary distributions with positive, finite expected maximum.
For sufficiently large $n$ and sufficiently small $\eps>0$, the sharp
sample complexity is $\Theta(\min\{n,1/\eps\})$ per distribution.
The uniform bound of $\Theta(1/\eps)$ improves the $O(\eps^{-5})$
upper bound of Cristi and Ziliotto (STOC 2024). The learner runs in
time polynomial in $n$ and its sample budget in the sampling and
real-arithmetic model. The lower bound holds even for i.i.d.\ values
and adaptive sampling. At zero error the sharp budget is $\Theta(n)$
per distribution. We also show that the optimal full-information ratio
at horizon $n$ exceeds $\cfo$ by $\Theta(1/n)$.
The learner pools samples to estimate a common stopping threshold,
then uses samples from each variable to adjust its inspection time.
Independent simulations calibrate how long the learner keeps searching
so that it can still reach rare, large values missed in training.
For the lower bound, we construct two i.i.d.\ instances that are hard
to distinguish from samples but require different stopping decisions
over a constant fraction of the horizon.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Introduction}\label{sec:intro}

In the free-order prophet inequality, a decision maker chooses a
permutation of $n$ independent nonnegative random variables before
observing any of their values. The decision maker inspects the
variables in this order and must accept or reject each value immediately.
The reward is the first accepted value, or zero if no value is accepted.
A competitive ratio is the fraction of the expected maximum that a
policy guarantees in expected reward on every instance. Let $\cfo$
denote the optimal competitive ratio when the distributions are known,
uniformly over all finite $n$. Here the distributions are unknown.
Before choosing the order, the learner receives samples from each
distribution, independent of one another and of the online values.

How many samples does the learner need to come within $\eps$ of
$\cfo$? A budget of order $1/\eps$ per distribution suffices at
every horizon. At a fixed horizon the budget stops growing at order
$n$. With that many samples the learner can guarantee $\cfo$
itself.\footnote{We used AI tools in developing the analysis and
algorithm. The \hyperref[sec:ai]{Declaration of AI use} gives details.}

Suppose a seller has one item and chooses the order in which to visit
$n$ buyers. A buyer who offers $1/p$ with probability $p$ and zero
otherwise has an expected offer of one. Yet with probability at least
$1-kp$, all $k$ samples from this buyer are zero. When $kp$ is small,
the seller is unlikely to learn which buyer makes the rare high offer.
To collect it, the seller must still have the item when that buyer is
visited. This is why our learner controls the probability of reaching
\emph{each} buyer.

Cristi and Ziliotto~\cite{CZ2024} showed that $O(\eps^{-5})$ samples
per distribution suffice to achieve $\cfo-\eps$, independently of $n$.
We improve this bound to $O(1/\eps)$ and prove a matching lower bound
even for i.i.d.\ values. A hard sample budget limits the number of
samples requested from each distribution on every training outcome,
including when requests depend on earlier observations. The reward
guarantee averages over training samples, online values and private
randomness.

\begin{theorem}[Sharp sample complexity]\label{thm:main}
There are universal constants $0<a\le A<\infty$, $d<\infty$ and
$\eps_0>0$ such that for every $0<\eps\le\eps_0$, a single
randomized learner achieves competitive ratio $\cfo-\eps$ on
every finite instance with positive, finite expected maximum.
Its hard budget is at most $A/\eps$ training samples per distribution.
On every outcome it uses at most $A(n+1/\eps)^d$ arithmetic operations,
comparisons and internal random bits. Any learner with this guarantee
requires a hard budget of at least $a/\eps$ samples per distribution
in the worst case, even for i.i.d.\ values and adaptive sample requests.
\end{theorem}

\Cref{thm:upper,thm:sl-lower} give the upper and lower bounds.
We combine them in \Cref{sec:completion} to prove \Cref{thm:main}.

How does the sample complexity depend on the number of variables?
Write $C_{\mathrm{FO},n}$ for the optimal full-information ratio
restricted to $n$ variables. Let $k_n(\eps)$ be the least hard sample
budget per distribution that guarantees $\cfo-\eps$ on every instance
of length $n$. The target uses the same universal constant at every
horizon.

\begin{theorem}[Dependence on the horizon]\label{thm:horizon}
There are universal constants $0<a\le A<\infty$, $n_0$ and
$\eps_0>0$ such that for $n\ge n_0$ and $0\le\eps\le\eps_0$,
\[
 a\min\{n,1/\eps\}\le k_n(\eps)\le A\min\{n,1/\eps\},
 \qquad 1/0=\infty .
\]
The lower bound holds for i.i.d.\ values and allows adaptive sampling.
The upper bound is achieved in time polynomial in $n$ and the sample
budget in the sampling and real-arithmetic model. Moreover,
\[
             a/n\le C_{\mathrm{FO},n}-\cfo\le A/n .
\]
\end{theorem}

For rationally encoded observations and accuracy, the bit complexity
is polynomial in $n$, the sample budget and the total input length.
The bounds include the computation of the inspection order.

Why does the sample budget stop growing once $\eps$ falls below
$1/n$? With full information, every instance at horizon $n$ allows
a ratio strictly above $\cfo$. Our learner preserves a margin of
order $1/n$ before paying the statistical error of order $1/k$.
Taking $k$ to be a sufficiently large multiple of $n$ therefore
guarantees at least $\cfo$.

\subsection{Technical highlights}

\paragraph{The cost of pooling small offers.}
Suppose each of $n$ buyers offers one with probability $1/n$ and
otherwise offers zero. The number of positive offers is approximately
Poisson with mean one. If we use this approximation to compute the
expected maximum, we lose
\[
 \big[1-(1-1/n)^n\big]-(1-e^{-1})
       =\frac{1}{2en}+O(n^{-2}).
\]
This loss is already comparable to the full margin we want to retain
at horizon $n$. It persists even with infinitely many samples.

We use the Poisson process to set a threshold that falls over time.
To understand how we recover the loss, imagine assigning each
buyer a random time in $[0,1]$ and visiting buyers in increasing
order of their times. Suppose buyer $i$ has an appointment at noon.
The only way to miss that appointment is to have accepted an offer
from \emph{another} buyer before noon. Thus the seller is at least
as likely to reach $i$ at noon as to be still searching at noon
without knowing the appointment time. We can use some of this
difference to schedule $i$ later in the day, when the seller is
more likely to accept a moderate offer. Once we have estimated the
common threshold, samples from $i$ alone determine how to adjust
that buyer's appointment time.

\subsection{Proof overview}

\paragraph{Choosing the inspection order.}
Let $v(u)$ be the expected reward from continuing at time $u$, and
let $q(u)$ be the probability of still searching. If we inspect
variable $i$ at that time, the expected improvement over continuing
is $h_i(v(u))$, where $h_i(x)=\E[(V_i-x)_+]$. This suggests increasing
the density of inspection times where $q(u)h_i(v(u))$ is large.
The density must still integrate to one, and the change should
preserve the chance of reaching $i$.

For instances close to equality in the Poisson comparison, we show
that the survival curve $q$ approaches a single function $q_*$.
We therefore project $q_* h_i(v)$ off the span of $1$ and $q_*$.
The resulting change in density integrates to zero against each
function. Its contribution to reward in the limit is a squared norm.
When that norm is zero, convexity forces $h_i$ to be proportional
to the aggregate expected excess on the range of thresholds used
by the projection. We compute a strict gain for this family directly.
We also reserve some variables for a final inspection so that the
rule can earn rewards below this range.

\paragraph{The effect of estimation error.}
Consider a fixed offer $x$. If the threshold is too high by at most
$\delta$, the rule can wrongly reject $x$ only while the correct
threshold lies between $x-\delta$ and $x$. A lower bound on the speed
of the threshold limits this interval to length $O(\delta)$. The
loss from a wrong decision is at most $\delta$, so randomizing the
inspection time gives a loss of order $\delta^2$. This argument
works even when many offers equal $x$ exactly.

The probability of reaching a future buyer can still change by
order $\delta$. To control this error we draw an independent
uniform checkpoint in each simulated round. A rule that searches
for a fraction $s$ of the round reaches the checkpoint with
probability $s$. We can therefore estimate its expected duration
by counting how often it reaches these checkpoints. We record the
smallest threshold multiplier that would have made the rule wait
until each checkpoint. Choosing the right rank among these multipliers
makes the expected duration equal to the target up to $O(1/k)$,
even though the multiplier itself fluctuates on a larger scale.

\paragraph{Computing an order.}
There are $n!$ possible orders. We use two weighted averages to
avoid searching through them. For finite distributions we split
each variable into tasks, one for each relevant acceptance threshold.
Sorting the tasks by a weighted sum of the costs they incur finds
a schedule that meets all the variables' probability constraints
on average. We turn that schedule into one order by fixing the
random choices one at a time. The learner then uses this computation
on the empirical distributions. It puts more weight on variables
whose reach probabilities have been too low in previous orders.
Drawing one of the resulting orders uniformly gives a single policy
with simultaneous guarantees.

\paragraph{The lower bound at a competitive benchmark.}
Suppose that no learner can come within $1/k$ of the optimal policy
on a given family of instances. If that policy earns much more than
$\cfo$ times the expected maximum, a learner could incur the entire
loss and still meet the competitive guarantee. Our lower bound
therefore controls the advantage of the optimal policy itself.

We start from an equality case and change the scale of the distribution
of the maximum on an interior interval. Leaving both ends of the
support fixed makes the change hard to detect. A scale change of
order $1/\sqrt{k}$ moves the optimal thresholds by the same order,
so every learner loses order $1/k$ on one of the two instances.
By choosing the interior interval sufficiently long, we make the
full-information advantage on both instances smaller than this loss.

\subsection{Related work}\label{sec:related-work}

How much does it help to choose the order? Hill~\cite{Hill1983}
studied this question for independent bounded variables. Arsenis,
Drosis and Kleinberg~\cite{ADK2021} consider a decision maker who
can choose from a prescribed family of permutations. Even with all
permutations available, the order makes no difference on i.i.d.\
instances. The sharp i.i.d.\ ratio of about $0.74544$ therefore
bounds $\cfo$ from above~\cite{CFHOV2021,HK1982,Kertz1986}.

Peng and Tang~\cite{PT22} obtained a ratio of $0.725$ by assigning
independent arrival times to the variables. Bubna and
Chiplunkar~\cite{BC2023} allowed the threshold to depend on the
variable and raised the guarantee to $0.7258$. They also proved an
upper bound of $0.7254$ for uniformly random order, even if the
decision maker sees the permutation in advance. When the permutation
is revealed one arrival at a time, Giambartolomei, Mallmann-Trenn and
Saona~\cite{GMS2023} give an upper bound of $0.7235$.

Peng and Tang~\cite{PT26} show that order selection attains the sharp
i.i.d.\ ratio. Their allocation rule relates a variable's probability
of selection, conditional on its value, to its probability of being
the maximum. For learning, we need to know how much reward we can
gain above this ratio when a variable has large mean
and is likely to attain the maximum. In \Cref{thm:reserve} we leave room
for one last inspection and quantify its contribution to reward.
\Cref{app:allocation,app:load,app:interval} give the full argument.

The computational question also depends on the benchmark.
Agrawal, Sethuraman and Zhang~\cite{ASZ2020} show that finding an
order that maximizes the expected stopping reward for given
distributions is NP-hard even for three-point distributions.
Liu et al.~\cite{Liu2021} and Segev and Singla~\cite{SS2021} give
efficient polynomial-time approximation schemes for this problem.
Our learner needs an order that preserves the extra term in
\eqref{eq:external} up to a small loss relative to the expected
maximum. For finite distributions, \Cref{thm:finite-order} computes
such an order in time polynomial in both the input size and the
reciprocal accuracy.

Azar, Kleinberg and Weinberg~\cite{AKW2014} studied prophet inequalities
with sample access to the distributions. In fixed order, one sample per
distribution suffices for the optimal ratio $1/2$~\cite{RWW2020}.
In random order, Correa, Cristi, Epstein and Soto~\cite{CCES2022}
obtain $0.63518$ with one sample per distribution. Cristi and
Ziliotto~\cite{CZ2024} show that $O(\eps^{-5})$ samples per distribution
suffice to approach the respective optimal ratios within $\eps$ in
both random and free order, uniformly in $n$. Their reduction explains
why a learner for bounded values must also control the probability
of reaching each variable. We use this reduction in \Cref{sec:lift}.

In our companion paper on prophet secretary~\cite{CZPS}, we obtain
the same $\Theta(\min\{n,1/\eps\})$ sample rate for the random-order
benchmark. Both learners use independent simulations to calibrate how
long they search. In free order the learner also chooses when each
variable is inspected. Moving a buyer later can improve the reward
from a moderate offer but reduce the chance of seeing a rare high
offer from that buyer. The projection in \Cref{sec:sharp-clock}
controls this tradeoff separately for each buyer.

When all variables have the same distribution, samples can be pooled.
For fixed accuracy, Correa, D\"utting, Fischer and
Schewior~\cite{CDFS2019} give an $O(n^2)$ total sample bound, which
Rubinstein, Wang and Weinberg~\cite{RWW2020} reduce to $O(n)$.
Correa et al.~\cite{CDFSZ2021} study the ratio attainable with a
prescribed multiple of $n$ samples. Correa, Cristi, Epstein and
Soto~\cite{CCES2024} obtain an $O(n/\eps)$ bound for sufficiently
large $n$ as a function of $1/\eps$. Our lower bound gives the matching
$\Omega(n/\eps)$ in this regime. Indeed, a learner with $N$ samples
from the common distribution can be simulated with $\lceil N/n\rceil$
samples per label by pooling them. The upper bound in \Cref{thm:main}
allows all $n$ distributions to differ.

The statistical cost changes if the goal is to learn the best policy
for each instance. For independent values in $[0,1]$ arriving in a
fixed order, Jin, Kesselheim, Ma and Singla~\cite{JKMS2024} show that
learning posted prices to within additive $\eps$ of the optimal
expected welfare requires $\Theta(\eps^{-2})$ samples per distribution
at fixed confidence. In our setting a loss of $\eps$ in the competitive ratio permits
an expected reward of $(\cfo-\eps)\E_P[X^*]$. To prove a lower
bound, we must therefore control how much the best stopping rule
can earn above $\cfo\E_P[X^*]$ on each of the two instances in
\Cref{thm:sl-lower}.

\subsection{Organization}

\Cref{fig:routes} shows how the proofs fit together.
After the model and the full-information comparison in \Cref{sec:model},
the reader can proceed directly to either part.
\Cref{part:upper} constructs the learner. For variables of small mean,
\Cref{sec:poisson,sec:sharp-clock,sec:calibrate} develop the common
threshold, the inspection order and the calibration rule.
\Cref{sec:implementation,sec:sharp-margin,sec:lift} give the implementation
and extend the guarantee to general distributions.
\Cref{part:lower} constructs the two i.i.d.\ instances and completes
the proofs of \Cref{thm:main,thm:horizon}.
\Cref{sec:formalization} describes the Lean proofs.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\normalsize, x=1cm, y=1cm,
 box/.style={align=center,text width=6.85cm,inner sep=6pt,
   minimum height=1.21cm,draw=deep!55,fill=deep!3,rounded corners=1mm},
 flow/.style={-{Stealth[length=4pt]},deep!80,semithick}]
 \node[box] (a) at (0,0) {\textbf{Choose the inspection order}\\
   Correct the loss from pooling.};
 \node[box] (b) at (0,-1.8) {\textbf{Calibrate with independent samples}\\
   Match a target probability of waiting.};
 \node[box] (c) at (0,-3.6) {\textbf{Recover the upper tail}\\
   Reach protects unseen large rewards.};
 \node[box,draw=teal!60,fill=teal!3] (x) at (7.9,0)
   {\textbf{Perturb an equality case}\\
   Move thresholds while keeping support.};
 \node[box,draw=teal!60,fill=teal!3] (y) at (7.9,-1.8)
   {\textbf{Construct two finite i.i.d.\ laws}\\
   Keep training histories close.};
 \node[box,draw=teal!60,fill=teal!3] (z) at (7.9,-3.6)
   {\textbf{Compare decisions}\\
   Bound the loss at a common history.};
 \draw[flow] (a)--(b); \draw[flow] (b)--(c);
 \draw[flow] (x)--(y); \draw[flow] (y)--(z);
 \node[anchor=south,deep] at (0,.74) {\textbf{Upper bound}\quad $O(1/\eps)$};
 \node[anchor=south,teal] at (7.9,.74) {\textbf{Lower bound}\quad $\Omega(1/\eps)$};
\end{tikzpicture}
\caption{The two proofs use the same competitive benchmark. The lower
bound needs only its defining integral.}\label{fig:routes}
\end{figure}
\FloatBarrier
\section{Preliminaries}\label{sec:model}
\subsection{Samples, inspection orders, and reward}
Write $[n]=\{1,\ldots,n\}$. An instance $\mathbf V=(V_1,\ldots,V_n)$
consists of independent nonnegative random variables with product law
$P=\bigotimes_i P_i$. Write $X^*=\max_i V_i$ for the realized maximum.
We assume $0<\E_P[X^*]<\infty$
unless otherwise specified. A full training round is a vector of
independent samples with law $P$. All rounds are independent, and the
online vector is a fresh draw from $P$. We call $i$ the identity of the variable. Write
$\widehat P_i$ for the empirical distribution of its training
observations and $\widehat P=\bigotimes_i\widehat P_i$.
Expectations under $P$ include training and policy randomness
unless we condition on them. Under $\widehat P$ the training data
are held fixed and the online observations are fresh draws. A learner with a hard budget $k$ may use at most $k$
observations from each $P_i$, including when it chooses the next
distribution to sample based on earlier observations. Such a learner
can be simulated from $k$ full rounds by exposing each column in
order as requested.

Given its observations and independent randomness, the learner fixes
a permutation $\sigma$ of $[n]$. At position $j$ it observes
$V_{\sigma(j)}$ and either accepts it, ending the search, or rejects it
irrevocably. The decision can depend on the observed history.
Write $X_j=V_{\sigma(j)}$ for the value at position $j$ and
$X_{n+1}=0$. The stopping position $\tau_\pi$ is the position
accepted by policy $\pi$, or $n+1$ if it accepts nothing.
The reward is $X_{\tau_\pi}$. We omit $\pi$ when it is fixed.
A policy that would stop without accepting can continue to inspect
and reject the remaining variables. The reach probability
$q_i(P,\pi)=\Pr_P(\text{inspect }i)$ includes an acceptance at $i$. We write $q_i$ when the product and policy are clear. Conditional
on training and the random choice of a plan, reaching $i$ is independent
of the live $V_i$. This observation is useful because
\[
 \E\!\left[(V_i-H)_+\1_{\{\text{inspect }i\}}\right]
    =q_i\,\E[(V_i-H)_+]
\]
for every fixed $H$. Thus a policy that accepts every reached value
at least $H$ can collect a fraction $q_i$ of the entire excess,
including values never observed in training.

\paragraph{Computational model.}
In the sampling and real-arithmetic model we count sample requests,
arithmetic operations $+,-,\times,/$, comparisons and independent
fair random bits. We count both training and online decisions on every
outcome. For rational inputs we also bound the number of bit operations
in terms of the total binary encoding length of the observations and
the requested accuracy. The block-size version of the algorithm takes
an integer parameter and does not need an accuracy input.

\subsection{The value with inspection bonuses}

For a vector of nonnegative numbers $c=(c_i)_{i=1}^n$ define
\[
 V(P;c)=\sup_\pi\left(\E_P[X_{\tau_\pi}]+\sum_i c_i q_i(P,\pi)\right)
\]
over full-information policies with a precommitted order. The
additional term pays $c_i$ when label $i$ is inspected. It is a
device for proving several inequalities with one policy. For a
specified order, backward induction starts at continuation zero
and uses the maps
\[
 T_i(t)=c_i+\E[\max\{V_i,t\}]
       =c_i+t+\E[(V_i-t)_+] .
\]
Each map is nondecreasing and $1$-Lipschitz. Conditional on reaching
$i$, an optimal rule accepts above $t$ and rejects below $t$.
The value of an order is the composition of these maps with the
first inspected variable on the outside. A maximizing order exists
because there are finitely many permutations. Randomization is useful
when we ask one policy to satisfy several constraints at once.

The optimal universal ratio and its sample complexity are
\[
 \cfo=\inf_{n,P}\frac{V(P;0)}{\E_P[X^*]},\qquad
 \kfo(\eps)=\sup_{n\ge1} k_n(\eps).
\]
The infimum ranges over all finite $n$ and the products just
specified. Restricting the infimum to one $n$ gives
$C_{\mathrm{FO},n}$.

Define $C\in(0,1)$ by the Hill--Kertz equation
\begin{equation}\label{eq:sl-root}
            \int_0^1\frac{\dd y}{C^{-1}-1+y(1-\log y)}=1 .
\end{equation}
The left side increases continuously from zero to infinity with $C$.
We show that $C=\cfo$ and use the following stronger inequality.
\begin{theorem}[Full information with a reserved inspection]\label{thm:reserve}
For every finite product $P$, we can couple $\mathbf V\sim P$, a
maximizing label $I^*$ and a uniform random variable $U$ on $[0,1]$
such that
\begin{equation}\label{eq:external}
 V(P;0)\ge C\E_P[X^*]+\frac1{8000}\sum_i a_i \E_P[V_i],\qquad
                  a_i=2\E[U\1_{\{I^*=i\}}].
\end{equation}
Here $I^*$ can break ties according to the coupling. No independence
between $I^*$ and $U$ is required.
\end{theorem}

The proof in \Cref{app:allocation,app:load,app:interval} includes a
computer-assisted estimate of a single variable's arrival probability.
We derive the load inequality, prove feasibility of the allocation
by convex separation and give the error bounds for the computation.
The \href{https://github.com/GO-EPFL/free-order-prophet-sample-complexity/tree/eb6344160e87eea9c5059aad3680baa151c25867/certificate}{public repository}
contains the coefficient tables, the interval verifier, a record
of the computation, and the sources and licenses of the numerical
inputs and verification code.
For finite distributions, \Cref{app:finite-order} constructs an
order in polynomial time while preserving the extra term in
\eqref{eq:external} and losing an arbitrarily small fraction of $\E_P[X^*]$.

In particular $\cfo\ge C$. For the reverse inequality, take the first
of the two i.i.d.\ laws of \Cref{lem:sl-finite} and let $n$ and the
largest value $H$ tend to infinity. Its optimal value tends to $V$
in \eqref{eq:sl-anchor}, and its expected maximum tends to $V/C$.
This proves $\cfo=C$. The construction in \Cref{lem:sl-finite}
uses only \eqref{eq:sl-root}, so this argument is independent of the
learning guarantee. For orientation, $C$ is approximately $0.74544$.
The rational comparisons in \Cref{app:allocation} give
$.744<C<.746$, which suffices throughout the proofs.

\subsection{Notation for bounded instances}
In the upper bound, a normalized instance takes values in $[0,1]$.
We call a plan \emph{cap-compatible} if it always rejects zero and
always accepts one when reached. Write
\[
 \mu_i=\E_P[V_i],\qquad S(P)=\sum_i\mu_i,\qquad
 d=\max_i\mu_i,\qquad Q=\sum_i\mu_i^2 .
\]
Write $L(P)=\sum_i\Pr_P(V_i>0)$ for the expected number of positive
values. We abbreviate $S(P)$ to $S$ for a fixed instance.
Two useful inequalities are $(\E_P[X^*])^2/n\le Q\le Sd$. The first turns an
improvement proportional to $Q$ into an improvement of order $1/n$.
The second lets us absorb terms of order $Q^2$ when $S$ is bounded
and every mean is small. Constants denoted by $K$ may vary between
occurrences. In the bounded problem they can depend on fixed
normalization parameters, but never on $n$ or the training budget.
\part{The upper bound}\label{part:upper}
\section{The learner and its guarantees}\label{sec:learning}

\begin{theorem}[Learning with a prescribed sample budget]\label{thm:upper}
There are universal constants $A,\rho>0$ such that, for every
$n,k\ge1$, a randomized learner with a hard budget of $k$ samples
per distribution guarantees
\[
 \E_P[X_\tau]\ge
 \left(\cfo+\rho\min\left\{\frac1n,\frac1{1+\log k}\right\}
                   -\frac Ak\right)\E_P[X^*].
\]
It runs in time polynomial in $n,k$ on every outcome. For rational
observations its bit cost is polynomial also in their total encoding
length.
\end{theorem}

The proof concludes in \Cref{sec:lift}. We use $m$ for the number
of full training rounds in one block and $k$ for the total budget
per distribution. The learner uses a constant number of blocks.
We first consider bounded instances with small marginal means.

\begin{theorem}[Small marginal means]\label{thm:small}
Fix $B\ge1$ and $\mu_{\min}>0$. Suppose the variables take values in $[0,1]$,
$\mu_{\min}\le\E_P[X^*]\le .005$, $\Pr_P(X^*=1)\le .003$, and $S\le B$.
There are constants $d_{\rm s},\kappa_{\rm s}>0$ such that, for
$d\le d_{\rm s}$ and every integer $m\ge1$, a cap-compatible learner
uses $O(m)$ samples per distribution and guarantees
\[
 \E_P[X_\tau]\ge C\E_P[X^*]+\kappa_{\rm s}Q-O(1/m),\qquad
 q_i\ge C-O(1/m)\quad\text{for every }i .
\]
All constants depend only on $B$ and $\mu_{\min}$.
\end{theorem}

The surplus $\kappa_{\rm s}Q$ lets us take a small extra chance of
waiting for the cap. Since $Q\ge \mu_{\min}^2/n$, this increases the reach
of every variable by order $1/n$ while retaining a positive
fraction of the surplus. We use this observation in
\Cref{sec:sharp-margin}.

\subsection{How the training samples are used}

The following four steps describe the learner of \Cref{thm:small}.
All simulations use independent training observations. In particular,
drawing the final inspection order does not require observing any of the
online values.

\begin{enumerate}
\item \textbf{Estimate a single threshold curve.}
Pool the positive observations in $m$ full training rounds. In a
Poisson process with this empirical intensity, optimize expected
reward plus a payment $b$ per unit of time spent searching.
Choose $b$ to minimize the excess over the benchmark that pays
$C$ times the expected maximum plus $Cb$. If this excess is at least a
fixed tolerance, the learner can finish here. It uses uniform inspection
times and the estimated thresholds, occasionally switching to a rule
that accepts only the cap. Otherwise use the cutoff in
\eqref{eq:root-choice} to discard very small observations, recompute
$b$ and the threshold curve $\widehat v$, and continue to Step 2.
\item \textbf{Specify how to sample an order.}
Place each variable independently in an initial block, a main block
or a terminal block. The initial block accepts only caps. The terminal
block takes the first positive value. In the main block assign each
variable a time in $[0,1]$ and inspect in increasing time order.
The density in \eqref{eq:sharp-rho} is implemented by a fixed number
of fresh samples from that variable. The main rule at time $u$ accepts
a retained value above $\lambda\widehat v(u)$.
\item \textbf{Choose the multiplier $\lambda$.}
Generate $m$ independent simulated orders and observations, using
new samples for each. In each simulation record the smallest
multiplier at which the search would survive to an independent
uniform time. A randomized order statistic of these scores selects
the multiplier, as described in \Cref{sec:calibrate}.
\item \textbf{Commit to the order.}
Use fresh training samples to draw the final placements and
inspection times. Fix their order, then apply the chosen rule to
the online observations. No online observation is used to assign
a time or change the permutation.
\end{enumerate}

A variable with mean much smaller than $1/m$ illustrates why Step 2
is useful. Most of its samples may be zero. To make a small change
to its distribution of inspection times, we can toss a coin whose
success probability is the value of a fresh sample. The unconditional
probability of success is exactly the unknown mean. On success we
may change the density of the inspection time by a fixed amount.
\Cref{sec:sharp-clock} uses this idea to generate the required
distribution without dividing by a noisy estimate of the mean.
\section{The Poisson comparison and the empirical cutoff}\label{sec:poisson}
When each variable has small mean, the learner pools the observations
from all labels to estimate a single threshold curve. We derive the
curve by solving a stopping problem in continuous time. A bonus for
time spent searching lets us control how often the rule reaches a
given inspection. At equality in the resulting bound, the probability
of still searching at each time is the same at every reward scale.
This gives us the survival curve used to choose the inspection order
in \Cref{sec:sharp-clock}.

\subsection{The value of time in the Poisson process}
Consider a Poisson process on $[0,1]\times(0,1]$ with intensity
$\dd u\,\nu(\dd x)$, where $\int x\,\nu(\dd x)<\infty$. A point
$(u,x)$ represents an offer of value $x$ at time $u$. Counts in
disjoint sets of finite intensity are independent Poisson variables
with means given by the intensity. The number of offers above $x>0$
has mean $N(x)=\nu((x,\infty))$. Thus the maximum has distribution
function $G=e^{-N}$ on $[0,\infty)$ and mean
$M_L=\int_0^\infty(1-G(x))\,dx$.

Suppose the rule earns a bonus of $b\ge0$ per unit of time until
it accepts an offer or reaches time one. When the continuation value
is $x$, an offer of size $y$ adds $(y-x)_+$ if we act optimally.
The expected gain per unit of time, including the bonus, is therefore
$g(x)$ below. We call $g$ the generator and write $v(u)$ for the
continuation value at time $u$. We compare the initial value $V$
with the benchmark $C(M_L+b)$ and denote the difference by $F$.
\[
 g(x)=b+\int_x^\infty N(t)\,dt,\quad
 v'(u)=-g(v(u)),\quad v(1)=0,\quad V=v(0),\quad
 F=V-C(M_L+b).
\]
We solve for $v$ backward from time one. Since $g$ is nonincreasing,
the distance between two solutions cannot grow as we move backward.
Where $g>0$, integrating $1/g$ gives the time needed to move between
two values. If $b=0$ and $\nu\ne0$, local Lipschitz continuity of $g$
at any positive zero prevents the solution from reaching that zero
in finite time. If $b=0$ and $\nu=0$, we take $v\equiv0$.

To verify optimality, first suppose $\nu$ has finite total mass
$\Lambda$. Conditional on having reached time $u$, the probability
of waiting until $t$ for the next offer is $e^{-\Lambda(t-u)}$.
Conditioning on that offer gives
\[
 v(u)=\int_u^1 e^{-\Lambda(t-u)}
 \left(b+\int\max\{x,v(t)\}\nu(\dd x)\right)\dd t .
\]
The first term integrates the bonus over the expected waiting time.
The second gives the value of choosing between the next offer and
continuation. Differentiation recovers the differential equation
for $v$, and integration by parts gives the converse. Iterating the
integral equation over the first $j$ offers proves optimality of
accepting above $v$. Indeed, the probability of seeing more than $j$
offers tends to zero, and the payoff is bounded by $1+b$. In
particular $V\le M_L+b$.

To allow infinitely many small offers, delete those of value at most
$h$. The expected maximum changes by at most $h$. The same is true
of the continuation value at every time. To see this, raise the
solution for the truncated process by $h$. At this higher threshold
all deleted offers contribute zero, and the remaining offers contribute
at most as much as before. The translated solution therefore bounds
the original solution from above. Letting $h$ decrease to zero extends
the comparison to every $\nu$ with finite first moment.

Let $q(u)$ be the probability that the optimal rule is still searching
at time $u$. Its integral is the expected duration of the search.
For $b>0$ this duration measures how the initial value changes with
the bonus rate.
\begin{equation}\label{eq:duration}
 q(u)=\exp\left(-\int_0^u N(v(t))\,dt\right)
     =\frac{g(V)}{g(v(u))},\qquad
 \frac{\partial V}{\partial b}=g(V)\int_0^V\frac{dx}{g(x)^2}
      =\int_0^1 q(u)\,du .
\end{equation}
The first expression for $q(u)$ is the probability of seeing no offer
above the threshold before $u$. To obtain the quotient, integrate
$(\log g(v(u)))'=N(v(u))$. Here $g'=-N$ almost everywhere, and
$|v'|\ge b$ ensures that $v$ spends zero time at exceptional levels.
Differentiating $\int_0^V 1/g=1$ with respect to $b$ and changing
variables from $x$ to $v(u)$ gives the second identity.

\subsection{The equality case}
We now compare the probability $G(v(u))$ that the maximum is at
most the threshold with a reference curve determined by $C$.
It is convenient to run time backward. Put $x(t)=v(1-t)$ and
$l(t)=g(x(t))$, so $x'=l$. Define the reference curve by
$z(0)=0$ and $z'=C^{-1}-1+z(1-\log z)$. The defining equation
\eqref{eq:sl-root} gives $z(1)=1$.
To measure the discrepancy between two values $r\ge0$ and $s>0$,
write $\mathcal D(r,s)=s-r+r\log(r/s)$ with $0\log 0=0$.
Convexity gives $\mathcal D(r,s)\ge0$, with equality only at $r=s$.

\begin{lemma}[Gap identity]\label{lem:entropy}
If $g(0)>0$, then
\begin{equation}\label{eq:entropy}
 \frac F C=
 \int_0^1 l(t)\mathcal D(z(t),G(x(t)))\,dt
 +\int_V^\infty [N(y)-1+G(y)]\,dy .
\end{equation}
\end{lemma}
\begin{proof}
Since $l'=-N(x)l$ almost everywhere, the equation for $z$ gives
$l\mathcal D=(C^{-1}-1+G(x))l-(zl)'$. Integrate over $t$ and change
variables using $dx=l(t)\,dt$. The boundary term at one is
$l(1)=b+\int_V^\infty N$. At zero we take a limit, using
$\int N<\infty$ and $z(t)l(t)\to0$.
\end{proof}
Both integrals are nonnegative, since $e^{-N}\ge1-N$ in the second.
Thus $F\ge0$ for every $b$ and $\nu$, including the case $g(0)=0$.

If $F=0$ and $M_L>0$, both integrals vanish. Right continuity gives
$G(x(t))=z(t)$ for $0<t<1$, and $N=0$ above $V$. Taking $t$ up to
one shows that $G(V-)=1$, so there is no atom at $V$. We now have
$l(1)=b$. In particular $b>0$, since at rate zero the solution cannot
reach a positive zero of $g$ in finite time. The relation
$(\log l)'=\log z=-(\log z')'$ then gives $l(t)=b/(C z'(t))$.
Thus the rate $b$ determines the scale of the equality case. We use
stars for its curves and write $y=G_*(x)$. Substitution gives
\begin{equation}\label{eq:pure}
\begin{gathered}
 q_*(u)=Cz'(1-u),\qquad
 \int_0^1 q_*=C,\qquad q_*(1)=1-C,\\
 g_*(x)=\frac{b_*}{1-C+Cy(1-\log y)},\qquad
 \frac{dx}{dy}=\frac{C b_*}{[1-C+Cy(1-\log y)]^2}.
\end{gathered}
\end{equation}
The intensity has a strictly positive continuous density on $(0,V_*)$.
In particular, changing $b_*$ rescales offer values but leaves the
survival probability $q_*(u)$ unchanged at every time $u$.

\paragraph{Convergence near equality.}
When the empirical gap is small, we need to know how closely the
threshold and survival curves follow those in \eqref{eq:pure}.
We first establish convergence away from time one.

First suppose the first moments are uniformly bounded. Apply weak
compactness to the measures $x\,\nu(dx)$ on $[0,1]$ and discard any
limiting mass at zero. This gives a vaguely convergent subsequence
on $(0,1]$ whose limit has finite first moment. The tails converge
at every positive continuity point of the limiting tail. Fix such a
point $h$ and delete all offers of size at most $h$. The remaining
tails are uniformly bounded, so integration gives uniform convergence
of the generators. The continuation curves then converge uniformly,
and the expected maxima converge as well. Restoring the deleted
offers changes each quantity by at most $h$. We can therefore let
$h$ decrease to zero. The same conclusions hold for convergent bonus
rates, since a change of $h$ in the rate moves the curve by at most
$|h|$.

Suppose now $M_L\ge \mu_{\min}/3$ and the first moment is at most $B+1$.
At $b=0$ the gap has a strictly positive lower bound. Otherwise the
preceding compactness argument would give equality in \eqref{eq:entropy}
at rate zero with a positive expected maximum. Choose $0<b_0<.01$
so small that this lower bound is at least $4b_0$.

For rates in $[b_0,1/4]$ the same argument shows that every sequence
with $F\to0$ has a subsequence converging to an equality case.
The possible scales lie in a compact positive interval. The limiting
tail is continuous at every positive level, so monotonicity gives
uniform convergence of the tails on compact subsets of $(0,\infty)$.
On $[0,1-\eta]$ the thresholds are at least $b_0\eta$, and hence
the survival curves converge uniformly to $q_*$ there for each
$\eta>0$. At time one the threshold reaches zero. A sequence of
small offers can carry a positive first moment all the way to zero,
so we will need a separate estimate for survival at that time.

\subsection{How pooling changes the expected maximum}
Before pooling the observations, the learner may discard small
offers. We randomize the cutoff so that the empirical gap varies
continuously with the cutoff parameter, even for distributions with
atoms. For now fix $a\ge0$. For each draw $V_i$ take an independent
$U$ uniform on $[1,2]$. Set $V_i^a=V_i$ if $V_i>aU$ and $V_i^a=0$
otherwise. We call this operation censoring. The Poisson process
pools the positive censored values. Its intensity, the individual
tails, and the expected excesses at threshold $x$ are
\[
 \nu=\sum_i {\cal L}(V_i^a)|_{(0,1]},\quad
 p_i(x)=\Pr(V_i^a>x),\quad h_i(x)=\E[(V_i^a-x)_+] .
\]
Thus $N=\sum_i p_i$ and $g=b+\sum_i h_i$. We keep $\E_P[X^*]$ and $\mu_i$
for the expected maximum and the individual means before censoring.
For a fixed $a_0>2a$, split the contribution of offers at most $a_0$
to $\mu_i$ into the part discarded and the part retained. Write
\[
 \ell_i^c=\E[V_i-V_i^a],\qquad
 \ell_i^r=\E[V_i^a\1_{\{V_i^a\le a_0\}}].
\]
In particular $\ell_i^c+\ell_i^r=\E[V_i\1_{\{V_i\le a_0\}}]$.

\begin{lemma}[Lower tail of the maximum]\label{lem:lowcdf}
For $b\ge b_0$ the distribution of the Poisson maximum satisfies
\begin{equation}\label{eq:lowcdf}
                   G(x)\le K(x+\sqrt F),\qquad x>0 .
\end{equation}
\end{lemma}
\begin{proof}
Add an independent Poisson process of rate one whose offers all
equal $2x$. If it makes an offer and the original maximum is at most
$x$, the maximum increases by at least $x$. Hence the expected
maximum increases by at least $(1-e^{-1})xG(x)$. In backward time
$t$ the original continuation value is at least $bt$. Since the
generator is nonincreasing, the increase in the stopping value is
at most $\int_0^1(2x-bt)_+dt\le 2x^2/b$.
The gap identity applies to any bounded support. Applying $F\ge0$
to the enlarged process gives $G(x)\le K(x+F/x)$. This proves
\eqref{eq:lowcdf} for $x\ge\sqrt F$. For smaller $x$ use
$G(x)\le G(\sqrt F)$.
\end{proof}

Let $M_a=\E[\max_i V_i^a]$. Censoring changes the maximum only if
all original draws are at most $2a$. This event has probability
$\prod_i(1-p_i(2a))\le G(2a)$, so $0\le \E_P[X^*]-M_a\le2a G(2a)$.
To bound the further loss $M_a-M_L$ from pooling, compare the
distribution functions at each $x$ (suppressing the argument $x$).
\[
 0\le G-\prod_i(1-p_i)
   =G\left[1-\prod_i(1-p_i)e^{p_i}\right]
   \le K G\min(1,\textstyle\sum_i p_i^2).
\]
For the last inequality, use $1-(1-p)e^p=O(p^2)$ for $0\le p\le1$
and bound one minus a product by the sum of the individual deficits.
Splitting the integral at $\sqrt Q$ and using
$\sum_i p_i(x)^2\le Q/x^2$ above that point gives $M_a-M_L=O(\sqrt Q)$.
In particular, before censoring the pooled maximum has mean at least
$\mu_{\min}/2$ for small $d$, since $Q\le Bd$.

\paragraph{The second-order comparison.}
The choice of inspection order in the next section gives a gain of
order $Q$. To compare it with the loss from pooling, we need a
sharper bound than $O(\sqrt Q)$. Below $a_0$ we use the small
probability that the Poisson maximum lies near zero. Above $a_0$
we compute the leading coefficient of the loss.

Set $Q'=\sum_i(\ell_i^r+a_0p_i(a_0))^2$, where each summand is the
square of $\E[\min(V_i^a,a_0)]$. On $(0,a_0)$ apply \eqref{eq:lowcdf}
to the preceding bound for the difference of distribution functions.
The term proportional to $x$ contributes $O(Q')$, since monotonicity
of $p_i$ gives $\int_0^{a_0}x p_i(x)^2 dx\le(\int_0^{a_0}p_i)^2$.
For the term proportional to $\sqrt F$, splitting at $\sqrt{Q'}$
as above bounds the integral of $\min(1,\sum_i p_i^2)$ by
$O(\sqrt{Q'})$. Thus the loss below $a_0$ is $O(Q'+\sqrt{F Q'})$.
For $x\ge a_0$, expand $\log(1-p_i)+p_i$ to second order. Combining
the two intervals with the loss from censoring gives, for fixed
$a_0$ as $d\to0$,
\begin{align}
 C(\E_P[X^*]-M_L)&\le K a(a+\sqrt F)+F/4+K_2 Q'
       +\frac C2\sum_i\int_{a_0}^1 G(x)p_i(x)^2dx+o(Q).
 \label{eq:poolcost}
\end{align}
Young's inequality bounds the mixed term by $F/4$ plus a constant
times $Q'$, with $K_2$ independent of $a_0$. The expansion error is
uniform on $[a_0,1]$ because $\max_i p_i\le d/a_0$ and
$\sum_i p_i^2\le Q/a_0^2$ there. We use $K$ for finite constants
that may change from one occurrence to the next.

\subsection{Learning the aggregate tail}
The learner chooses the cutoff and the bonus rate from the same
first block of $m$ independent training rounds, which we call the
\emph{pilot}. We first bound the error of the pooled tail before
censoring. A deterministic comparison will then give an error bound
for every choice of cutoff and rate.

Assign mass $1/m$ to each positive observation in the pilot. Write
$\widehat N^{\rm raw}$ for the tail of this empirical measure and
$N^{\rm raw}$ for the true aggregate tail. Measure the error by
$D_{\rm raw}=\int_0^1|\widehat N^{\rm raw}-N^{\rm raw}|$.
At each $x$ independence bounds the variance of the empirical tail
by $N^{\rm raw}(x)/m$. Since $\int_0^1 N^{\rm raw}=S$,
Cauchy--Schwarz gives
\begin{equation}\label{eq:pilot}
                    \E[D_{\rm raw}^2]\le S/m .
\end{equation}
For a proposed cutoff $a$, weight each observation of value $x$ by
its probability of retention $\pi_a(x)=\int_1^2\1_{\{x>ta\}}dt$.
Temporarily write $N_a$ for the true censored tail. Conditioning on
the uniform draw in the censoring rule gives
\[
 N_a(x)=\int_1^2 N^{\rm raw}(\max(x,ta))\,dt ,
\]
and likewise for the estimate. Thus simultaneously for every $a\ge0$,
\begin{equation}\label{eq:pullback}
 D_a=\int_0^1|\widehat N_a-N_a|\le3D_{\rm raw}.
\end{equation}
For each $t$, the region $x\ge ta$ contributes at most $D_{\rm raw}$.
On $x<ta$ the tail error is constant in $x$, so this region contributes
at most $\int_1^2 ta|\widehat N^{\rm raw}(ta)-N^{\rm raw}(ta)|dt
\le2D_{\rm raw}$ after averaging over $t$.

At any common rate $b$, the error in the expected maximum is at most
$D_a$, since $s\mapsto e^{-s}$ is $1$-Lipschitz for $s\ge0$.
Integrating the tail error also bounds the difference between the
two generators by $D_a$ at every threshold. As the generators are
nonincreasing, the distance between the two continuation values
can grow by at most $D_a$ per unit of backward time. We obtain
\begin{equation}\label{eq:path-transfer}
 |\widehat v(u)-v(u)|\le (1-u)D_a,\qquad
 \int_0^1|\widehat N_a(\widehat v)-N_a(\widehat v)|\,du\le D_a/b_0
 \quad(b\ge b_0).
\end{equation}
The second inequality follows by changing variables along the
empirical curve, whose speed is at least $b_0$. These bounds hold
simultaneously for all rates in the indicated range, so they apply
to the rate chosen from the pilot.

\subsection{Choosing the rate and the cutoff}
For each $a$, minimize the empirical gap over $b\in[b_0,1/4]$.
Write $\widehat F_a$ for the minimum and use the smallest minimizing
rate in case of ties. The learner first computes $t=\widehat F_0$,
the minimum before censoring. This quantity determines whether we
need to adjust the inspection order.

For the analysis, suppose $D_{\rm raw}$ and $d$ are below sufficiently
small fixed constants. The learner does not need to test these
conditions. Before censoring and for all sufficiently small cutoffs,
the empirical expected maximum lies between $\mu_{\min}/3$ and $.01$, the
empirical first moment is at most $B+1/2$, and the speed of the
empirical curve is at most $B+1$. These bounds follow from the
$O(\sqrt Q)$ loss from pooling, the censoring loss of at most $2a$,
and \eqref{eq:pullback}.

The gap at $b=1/4$ is at least $(1-C)/4-C\cdot .01$, whereas the
gap at $b_0$ is at most $(1-C)(.01+b_0)$. Thus the upper endpoint
cannot minimize the gap. At $b_0$ the gap is at least $3b_0$, since
the stopping value is nondecreasing in $b$ and the gap at zero
is at least $4b_0$. By \eqref{eq:duration}, the derivative of the
empirical gap is the empirical expected duration minus $C$.
Consequently this duration equals $C$ at an interior minimizer
and is at least $C$ if the lower endpoint minimizes the gap.

Fix a sufficiently small constant $t_0>0$.
\paragraph{A fixed positive gap.}
If $t\ge t_0$, use the empirical process before censoring at its
minimizing rate. Its optimal rule earns at least
$C\widehat M_L+\min(t_0,3b_0)$ in expected reward excluding the bonus.
Indeed, at an interior minimizer the expected bonus is $Cb$.
At the lower endpoint, the bonus is at most $b_0$, and the value
including the bonus is at least $\widehat V(0)$, the empirical
value at rate zero. The expected reward is therefore at least
$\widehat V(0)-b_0$.

Assign independent uniform inspection times and use the empirical
continuation curve as the threshold. A variable assigned time $u$
cannot itself have stopped the search before $u$. Its conditional
probability of being reached is therefore at least the probability
of survival to $u$ before conditioning on its inspection time.
Averaging over $u$ bounds its reach from below by the integral of
the survival probability over $[0,1]$. This integral differs from the empirical
expected duration by $O(D_{\rm raw}+Q)$. The term $D_{\rm raw}$
comes from \eqref{eq:path-transfer}. For the $Q$ term, expand the
product of the individual survival probabilities, using the bound
$\mu_i/b_0$ on the probability that variable $i$ has arrived and
exceeded its threshold by any given time.

The expected reward plus $b$ times the integrated survival probability
is at least the empirical value minus $D_{\rm raw}$. To see this,
follow the empirical continuation value until the rule stops. Each
variable contributes its expected excess at the threshold times the
probability of survival with that variable omitted. Replacing this
probability by the smaller overall survival probability gives a lower
bound. The sum of the expected excesses then differs from the
empirical sum by at most $D_{\rm raw}$ at every time.

Since $\E_P[X^*]-\widehat M_L\le O(\sqrt Q)+D_{\rm raw}$, the expected reward
still exceeds $C\E_P[X^*]$ by a fixed positive amount. With a small fixed
probability, replace this rule by one that accepts only the cap.
This preserves at least half the reward margin. The replacement
reaches every variable with probability at least $.997$, so it also
raises the lower bound on reach strictly above $C$ for sufficiently
small $D_{\rm raw}$ and $d$. This completes the construction when
$t\ge t_0$. Throughout the construction the learner always rejects
zero and accepts the cap, even on samples for which the estimates
above fail.

\paragraph{A small gap.}
Suppose $t<t_0$. If the cutoff is too low, small retained offers may
substantially reduce the probability of reaching the terminal block.
If it is too high, discarding offers may cost more than the remaining
gap. We choose $a$ according to the gap \emph{after} censoring.
Fix a sufficiently large constant $A$. We will choose $t_0$ after
the other design parameters. Take the smallest positive solution of
\begin{equation}\label{eq:root-choice}
               a=A\widehat F_a,\qquad 0<a\le2At .
\end{equation}
The empirical process has finite intensity, so its maximum has
positive probability of being zero. By \eqref{eq:lowcdf} this rules
out $t=0$. Moreover, each of the finitely many positive observations
has a retention probability continuous in $a$. The generator comparison
and compactness of the rate interval therefore imply that
$\widehat F_a$ is continuous in $a$.

To see where the two sides of \eqref{eq:root-choice} cross, keep the
rate that minimized the gap before censoring. Censoring can only
decrease the stopping value. It changes the empirical Poisson maximum
only if all offers are at most $2a$. Thus
\[
 \widehat F_a\le t+2Ca\widehat G_0(2a)
               \le t+K a(a+\sqrt t).
\]
At $a=2At$ this upper bound is strictly less than $2t$ for sufficiently
small $t_0$. Since $A\widehat F_0>0$, continuity gives a root in
the stated interval. The smallest root is measurable, as one can
test for a zero by minimizing the absolute difference on compact
subintervals. At this root $\widehat F_a\le2t<3b_0$, so the new
minimizing rate $b$ is interior under the error bounds above.

From now on we omit the subscript $a$ on the tails and write $D=D_a$.
Let $F$ be the true gap for this cutoff at the rate chosen from the
pilot. The bounds on the continuation value and the expected maximum,
together with \eqref{eq:root-choice}, give
\begin{equation}\label{eq:gap-paid}
 |F-\widehat F_a|\le(1+C)D,\qquad
 a^2\le 2A^2(F^2+(1+C)^2D^2).
\end{equation}
By taking $t_0$ and the upper bound on $D_{\rm raw}$ small enough,
we can make $F$ arbitrarily small. Hence any fixed multiple of
$a^2$ is at most $F/4+O_A(D^2)$, since the term in $F^2$ can then
be bounded by $F/4$.

\paragraph{Controlling very small marks.}
At time one the survival formula \eqref{eq:duration} depends on
$\widehat g(0)$, which includes the entire first moment of the
retained offers. We will bound the contribution of offers close to
zero. Fix $0<x<b_0/2$ and delete from the empirical process all
retained offers of size at most $x$, keeping the selected rate $b$.

Both generators lie between $b_0$ and $B+1$. The smaller initial
value is at least $b_0$, hence exceeds $x$. Up to that value, the
integral of the absolute difference of the reciprocal generators is
at least $\int_{(0,x]} y^2\widehat\nu(dy)/(2(B+1)^2)$.
Indeed each deleted offer of size $y$ contributes $(y-t)_+$ to the
difference of the generators at level $t$, and integrating this
contribution from zero to $y$ gives $y^2/2$. Each reciprocal
generator integrates to one up to its own initial value. Since each
is at most $1/b_0$, multiplying the preceding lower bound by $b_0$
gives a lower bound on the drop in the initial value.

On the other hand, the expected maximum decreases by at most
$x\widehat G(x)$, and the gap after deletion is nonnegative.
Thus the drop in the initial value is at most
$\widehat F_a+Cx\widehat G(x)$. Applying \eqref{eq:lowcdf} gives
\[
 \int_{(0,x]}y^2\,\widehat\nu(dy)
          \le K(\widehat F_a+x^2+x\sqrt{\widehat F_a}).
\]
On each interval $(z/2,z]$ we have $y\le 2y^2/z$, so the preceding
estimate also bounds the first moment on that interval. All retained
offers exceed $a$. Summing over $z=x,x/2,x/4,\ldots$ down to $a$
and using \eqref{eq:root-choice} gives, for fixed $x$ as $t\downarrow0$,
\begin{equation}\label{eq:small-marks}
 \int_0^x N(y)\,dy
 \le D+\int_0^x\widehat N(y)\,dy
 \le D+K(x+1/A)+x\widehat N(x)+o(1).
\end{equation}
Indeed the first moments sum to at most
$K(x+\widehat F_a/a+\sqrt{\widehat F_a}(1+\log(x/a)))$.
The middle term inside the parentheses is $1/A$ by our choice of
cutoff, and the last tends to zero. The integral $\int_0^x\widehat N$
also counts $x\widehat N(x)$ from offers above $x$. Along any
subsequence converging to an equality case, $\widehat N(x)$ tends to
$-\log G_*(x)$ at each fixed $x>0$. By \eqref{eq:pure}, this limit
is $O(1+|\log x|)$ as $x$ decreases to zero, uniformly over scales.

It follows that, as $t,D,d\to0$, the empirical probability of
reaching time one with threshold $\widehat v$ differs from $1-C$
by at most $K/A+o(1)$. Indeed this probability equals
$\widehat g(\widehat v(0))/\widehat g(0)$. Along a converging
subsequence the numerator tends to $b_*$. In the denominator the
integrated tails converge above $x$, and \eqref{eq:small-marks}
bounds their contribution below $x$. Letting $x$ decrease to zero
leaves an error of at most $K/A$ in the comparison with
$b_*/g_*(0)=1-C$. The bound is uniform since every sequence has
such a subsequence.

The same estimate controls how many variables we set aside for
the initial and terminal blocks in the next section. For fixed
$\beta_1\ge\beta_0>0$, define each variable's reserve probability
by $r_i=\beta_0\ell_i^c+\beta_1\ell_i^r$. Then
\begin{equation}\label{eq:reserve-mass}
 \sum_i r_i\le \beta_0 B+
 \beta_1\big[D+K(a_0(1+|\log a_0|)+1/A)+o(1)\big]
\end{equation}
for sufficiently small fixed $a_0$. Indeed $\sum_i\ell_i^c\le B$
and $\sum_i\ell_i^r\le\int_0^{a_0}N$. Here $o(1)$ tends to zero
as $t,D,d\to0$ with $A,a_0$ fixed.
\section{Choosing the inspection order}
\label{sec:sharp-clock}

If we give each variable an independent uniform time, all orders
are equally likely. The reward guarantee we get directly from the Poisson process
then refers to the smaller expected maximum $M_L$. We will adjust the
density of inspection times twice. The first adjustment favors later
times, when the threshold is lower. The second uses the expected
excess of each variable to choose the times at which inspecting it
is most rewarding. We show that together these adjustments recover
the loss in \eqref{eq:poolcost} without reducing any individual
reach probability below the expected duration of the main block,
conditional on placement in that block.

\subsection{A distribution of times for each label}
Fix the first sample block, the probability $\tau_{\rm end}$ that a reserved
variable goes to the terminal block, and a threshold multiplier $\lambda$. The probabilities below average over fresh placement samples,
inspection times, censoring coins and online observations.
We work on the small-gap branch from \Cref{sec:poisson}, with
$F,D,d,|\lambda-1|$ sufficiently small. In particular the true and
estimated thresholds decrease at speeds between $b_0$ and $B+1$,
and \eqref{eq:path-transfer} gives
$|\widehat v(u)-v(u)|\le(1-u)D$.

We change the density only up to time $j=1-\eta$, where $\eta>0$
is a small constant. On $J=[0,j]$ every threshold we use is bounded
away from zero. Take $a_0=2(B+1)\eta$ and $2a\le b_0\eta/4$. These
choices put $a_0$ above $v(j)$ and ensure that censoring removes
no offer that could qualify on $J$.

If we change the density by a function $\psi$ on $J$, it must
satisfy $\int_J\psi=0$. At the limiting survival curve the direct
change in reach is $\int_J q_*\psi$. To set this integral to zero
as well, use the weight $w(u)=j-u$ and let $P$ project orthogonally
off the span of $1,q_*$ in $L^2(J,w\,du)$. Equivalently, $Pf$ is
the residual after fitting $f$ by a linear combination of $1,q_*$
by weighted least squares. Any adjustment $wPf$ satisfies both
constraints. The two functions are linearly independent on $J$
by \eqref{eq:pure}. Their two-by-two Gram matrix has a nonsingular
limit as $\eta\downarrow0$, so the operator norms of $P$ on
$L^\infty$ and on $L^1(w\,du)$ are uniformly bounded.

To choose the first adjustment, temporarily raise the estimated
threshold by a factor $1+\delta$, for a small fixed $\delta>0$.
If $|\lambda-1|<\delta$, any offer that passes this higher threshold
also passes the calibrated one. Set $\beta=2/5$ and define
\[
 e(u)=(1+\delta)\widehat v(u),\qquad
 A_i(u)=\int_0^u p_i(e(t))\,dt,\qquad
 \overline A_i=j^{-1}\int_J A_i(u)\,du .
\]
With a uniform inspection time, $A_i(u)$ is the probability
that $i$ arrives by $u$ and passes the higher threshold.
By interchanging integrals we have
$j\overline A_i=\int_J w p_i(e)$. This identity explains the weight
$w$. It will let us compare the reach cost of the projected term to
$\overline A_i$ even when that number is very small.

For a fixed integer $m_{\rm trig}$ and
a small fixed $\zeta>0$ define
\[
 D_0=\zeta m_{\rm trig},\qquad
 B_i=\zeta\,\frac{1-(1-\mu_i)^{m_{\rm trig}}}{\mu_i}
      =D_0+O_{m_{\rm trig}}(\mu_i),
\]
using the continuous extension $B_i=D_0$ at zero. Conditional on
placement in the main block, variable $i$ has density one off $J$ and
density
\begin{equation}\label{eq:sharp-rho}
 \rho_i(u)=1+\beta(A_i(u)-\overline A_i)
        +B_i w(u)P\big[q_* h_i(e)\big](u),\qquad u\in J .
\end{equation}
Since $A_i$ is nondecreasing, the first adjustment moves probability
from earlier to later times. The second uses $q_*h_i(e)$ because
this is the expected excess at the raised threshold weighted by the
probability of reaching it in the limiting process. Its contribution
to the reward will be a squared projection norm when $\delta=0$.
For reach we use the estimates
\begin{equation}\label{eq:sharp-rho-mass}
 \int_J w|P[q_*h_i(e)]|
       \le K\int_J w h_i(e)\le K j\overline A_i ,
 \qquad
 \|\rho_i-1\|_\infty\le K_{D_0}\mu_i .
\end{equation}
Indeed $0\le h_i(e)\le p_i(e)$ since rewards are at most one,
$h_i\le\mu_i$, and $\int_J p_i(e)\le\mu_i/b_0$ by the speed bound.

\paragraph{Exact simulation.}
The learner does not know $p_i$, $h_i$ or $\mu_i$. It generates
the density in \eqref{eq:sharp-rho} by averaging over fresh samples.
For the first adjustment, replace $p_i(e(t))$ by
$\1_{\{Y^a>e(t)\}}$ throughout $A_i$ and $\overline A_i$ using
a single fresh observation $Y$ with an independent censoring draw.  Independently take $m_{\rm trig}$ fresh samples,
each triggering with probability equal to its uncensored value, using
independent coins.  If no sample triggers, add no projected term.  If $Y'$
is the first sample to trigger, add
\[
       \zeta w P\left[q_*\frac{((Y')^a-e)_+}{Y'}\right].
\]
Here $(Y')^a=Y'\1_{\{Y'>aU\}}$ with an independent uniform
$U$ on $[1,2]$.  The triggered value is positive and has the
size-biased law $yP_i(\dd y)/\mu_i$ conditional on a trigger. Thus,
when $\mu_i>0$, the mean of the function inside the projection
conditional on a trigger is $q_*h_i(e)/\mu_i$. Multiplying by the
trigger probability $1-(1-\mu_i)^{m_{\rm trig}}$ and by $\zeta$ yields precisely
the last term of \eqref{eq:sharp-rho}. When $\mu_i=0$ the density is
identically one.
Each realized density integrates to one.  Choose $\zeta$ so that the
projected term has sup norm at most $1/5$, using the $L^\infty$ bound for
$P$.  The first adjustment has magnitude at most $2/5$, so the realized densities
lie in $[2/5,8/5]$ regardless of $m_{\rm trig}$.  Hence $D_0$ can be taken as large
as needed.  All these samples are independent across variables and independent
of the reserve flags and the online values.  Averaging them therefore
gives independent clocks with exactly the stated densities.  This simulation uses the same number of observations regardless
of how rarely a particular variable is positive.

\subsection{A comparison with the pooled value}
A small probability of reserving a variable for the end helps when
most of its mean comes from observations well below the main
thresholds. For reach, some of the reserved variables are instead
inspected at the beginning. We use the same split probability
$\tau_{\rm end}$ for every variable and specify it in \Cref{sec:calibrate}.
The reserve probability is $r_i=\beta_0\ell_i^c+\beta_1\ell_i^r$,
where $0<\beta_0\le\beta_1$ and $\beta_1 a_0\le1$.  It can be generated
with another fresh sample and its independent censoring coin.  Use
$\beta_0$ times its value if deleted, $\beta_1$ times its value if
retained at or below $a_0$, and zero otherwise.
A reserved variable goes to the terminal block with probability $\tau_{\rm end}$ and
to the initial block otherwise. In the initial block the rule accepts
only the cap. In the main block it accepts if $V_i^a>\lambda\widehat v(u)$.
In the terminal block it accepts the first strictly positive uncensored
value. For the parameters considered here
the main threshold is strictly below one, since
$\widehat v(0)\le M_L+D+b\le .005+D+1/4$.  All placements and the two
block orders are chosen before online play.  Define
\[
 \begin{split}
 c_i&=(1-\tau_{\rm end})r_i\Pr(V_i=1),\qquad
 D_i(u)=(1-r_i)\int_0^u \rho_i(t)p_i(\lambda\widehat v(t))\,dt,\\
 q_o(u)&=\prod_i(1-c_i-D_i(u)),\qquad
 q_{-i}(u)=\prod_{h\ne i}(1-c_h-D_h(u)),\qquad
 T=\int_0^1 q_o(u)\,du .
 \end{split}
\]
Here $c_i$ is the probability of an initial cap at label $i$, and
$D_i(u)$ is the probability that $i$ would qualify in the main block
by time $u$ if no other label stopped the search. The two events are
disjoint. Thus $q_o(u)$ is survival up to main time $u$ and $q_{-i}$
is the corresponding survival with label $i$ omitted. The integral $T$
is the expected fraction of the main time interval spent searching.
Since $r_i\le\beta_1\mu_i$, we have $c_i\le\beta_1\mu_i^2$,
$D_i(1)\le K\mu_i$ and, uniformly in $u$,
\begin{equation}\label{eq:sharp-main-survival}
 D_i(u)=\int_0^u p_i(\lambda\widehat v(t))\,dt+
                  O_{D_0,\beta_1}(\mu_i^2),\qquad
 q_o(u)=\exp\left(-\int_0^u N(\lambda\widehat v(t))\,dt\right)
                  +O_{D_0,\beta_1}(Q).
\end{equation}
These follow from \eqref{eq:sharp-rho-mass}, the speed bound and
the log product expansion, with $Q\le Bd$.  In particular $q_o,q_{-i}$
are uniformly close to $q_*$ on $J$ as $F,D,d,|\lambda-1|\to0$.
This follows from the convergence in \Cref{sec:poisson} at strictly positive
thresholds.  For this assertion $\eta$ and $D_0$ are fixed.
No convergence at the terminal clock is used here.

Write $R$ for the total expected ordinary reward, $R_{\rm end}$
for its unconditional terminal contribution and
\[
 U_i(u)=\E\!\left[(V_i^a-v(u))\1_{\{V_i^a>\lambda\widehat v(u)\}}\right],
 \qquad L=\int_0^1\sum_i \big[h_i(v(u))-U_i(u)\big]\,du .
\]
Each action loss in brackets is nonnegative.  The exact potential
identity is
\begin{align}
 R+bT
 &=V+(1-V)\Pr(\text{initial cap stop})+R_{\rm end}
       -\int_0^1 q_o\sum_i [h_i(v)-U_i]\,du \notag\\
 &\quad+\sum_i\int_0^1 q_{-i}
          [\,\rho_i-1+D_i+c_i\,]U_i\,du
         -\sum_i r_i\int_0^1 q_{-i}\rho_i U_i\,du .
 \label{eq:sharp-bellman}
\end{align}
Indeed the initial cap replaces continuation $V$ by one, and the main
block contributes the change in continuation $v'=-b-\sum_i h_i(v)$
at each time at which the search is still active.
At an inspection at time $u$ the expected stopping increment relative
to continuing is $U_i(u)$, with inspection density
$(1-r_i)\rho_i q_{-i}$.  Subtract $q_o U_i$ from this contribution
and use $q_o=q_{-i}(1-c_i-D_i)$ to obtain the displayed formula.
The terminal potential is zero.

\subsection{Paying the loss in the expected maximum}
We compare the extra gain in \eqref{eq:sharp-bellman} with the
loss in \eqref{eq:poolcost}. The argument first isolates the
possible limiting shapes of one marginal distribution. This is
why its constants can be independent of the number of variables.
\begin{lemma}[Gain from the inspection order]\label{lemma:sharp-clock}
There are fixed choices of the parameters such that whenever
$F,D,d,|\lambda-1|$ are sufficiently small and $2a\le b_0\eta/4$,
each label has conditional reach at least $T$ given placement in
the main block.
Suppose that
\[
 R_{\rm end}\ge(d_0-e_0)\sum_i r_i\mu_i,\qquad d_0=(1-C)^2/C
\]
for a sufficiently small fixed $e_0>0$.  Then for some $\kappa>0$,
\begin{equation}\label{eq:sharp-clock-fine}
             R+bT\ge C(\E_P[X^*]+b)+\kappa Q+F/2-K a^2-K L .
\end{equation}
\end{lemma}

\begin{proof}
Conditional on placing $i$ in the main block at time $u$, we only
need the other variables to have rejected by that time. Hence its
conditional reach in the main block is $\int \rho_i q_{-i}$. Subtracting
$T=\int q_o$ and using $q_o=q_{-i}(1-c_i-D_i)$ gives
\[
 \int_0^1 q_o
       \left[\rho_i-1+\frac{\rho_i(c_i+D_i)}{1-c_i-D_i}\right]du .
\]
Off $J$ the integrand is nonnegative.  Take $|\lambda-1|<\delta$.
On $J$, $D_i\ge (1-O_{D_0,\beta_1}(d))A_i$.  Omitting the projected
term of $\rho_i-1$ for a moment, the difference is bounded below by
\[
 \left[(1+\beta-o(1))j\min_J q_o-\beta\int_J q_o\right]\overline A_i .
\]
For fixed $\eta$, $q_o$ converges uniformly to $q_*$ on $J$
as $F,D,d,|\lambda-1|$ tend to zero. As $\eta$ then decreases to
zero the coefficient tends to
\[
       (1+\beta)(1-C)-\beta C\ge1/20,
\]
because $\min q_*=1-C$, $\int q_*=C$ and $C\le3/4$.
The projected term integrates to zero against $q_*$. Therefore its
absolute contribution to the reach difference is at most
$K D_0\|q_o-q_*\|_{\infty,J}\overline A_i$ by
\eqref{eq:sharp-rho-mass}. For fixed $D_0$ the positive coefficient
above absorbs this error. Both terms vanish if $\overline A_i=0$.

\paragraph{The limit for a single variable.}
We next analyze the gain terms in \eqref{eq:sharp-bellman}.  For a variable
of positive mean write
\[
 f_i(x)=\E[(V_i-x)_+]/\mu_i .
\]
We normalize by the uncensored mean because a variable may earn
most of its reward below the cutoff. A variable of mean zero makes
no contribution. The functions $f_i$ are convex,
nonincreasing, bounded between zero and one, vanish on $[1,\infty)$,
and are $1/x$-Lipschitz on $[x,\infty)$ for $x>0$.
Thus every sequence has a subsequence converging uniformly on each
compact subinterval of $(0,\infty)$, by Arzel\`a--Ascoli and a
diagonal argument.
For a limiting profile $f$ put $p=-f'_+$ on $(0,\infty)$.  Choose any
sequence of instances with $F,D,d,|\lambda-1|\to0$ and any one
positive-mean variable in each instance.  Along a subsequence its profiles
converge to $f$, and the aggregate converges to an equality case of \eqref{eq:entropy},
denoted by stars.  Write
\[
 A_f(u)=\int_0^u p(v_*(t))\,dt,\qquad
 A_f^e(u)=\int_0^u p((1+\delta)v_*(t))\,dt,\qquad
 \overline A_f^e=j^{-1}\int_J A_f^e .
\]
For fixed $\eta,\delta,D_0$, the first sum on the second line of
\eqref{eq:sharp-bellman}, restricted to that variable and to $J$,
divided by $\mu_i^2$, converges to
\begin{align}
 \mathcal G_\delta(f)
 &=\int_J q_* f(v_*)[A_f+\beta(A_f^e-\overline A_f^e)]\,du
       +D_0\,\mathcal P_\delta(f),\notag\\
 \mathcal P_\delta(f)
 &=\left\langle P[q_*f(v_*)],P[q_* f((1+\delta)v_*)]\right\rangle_{L^2(w)} .
 \label{eq:sharp-gain-limit}
\end{align}
Indeed for all thresholds on $J$ the censor is inactive.  The normalized
tails converge at every differentiability point of $f$, including along
moving arguments tending to that point, by convex secant bounds.
The paths cross the countably many exceptional levels in a null set,
and normalized tails on $J$ are bounded by a fixed constant depending
on $\eta$.  Dominated convergence and \eqref{eq:sharp-main-survival}
then give the two cumulative acceptance terms.  On the same prefix,
$U_i/\mu_i-f_i(v)=o(1)$ uniformly by the positive threshold lower
bound and vanishing threshold discrepancy.  The projection is continuous
in the uniform norm, $B_i\to D_0$, and $c_i/\mu_i\to0$.
This proves \eqref{eq:sharp-gain-limit}.  The same argument shows
joint continuity in $f$, scale, and $\delta\ge0$ near zero.
In particular,
$\mathcal P_0(f)=\|P[q_*f(v_*)]\|^2_{L^2(w)}$. A positive value
lets us increase the reward by choosing $D_0$ large. We first
handle the profiles for which this term is zero.

Outside $J$ the bracket $\rho_i-1+D_i+c_i$ is nonnegative and bounded
by $K\mu_i$.  If $U_i<0$, its negative part is at most that variable's
action loss.  Thus the possible negative contribution outside $J$ is
at most $KdL$.  The reserve removal in \eqref{eq:sharp-bellman}
is bounded in absolute value by $K\sum_i r_i\mu_i$, since
$|U_i|\le K\mu_i$ when $\lambda\widehat v\ge v/2$,
as guaranteed by \eqref{eq:path-transfer} and $v(u)\ge b_0(1-u)$.
More precisely the removal integral before multiplication by $r_i$,
divided by $\mu_i$, is at most
\begin{equation}\label{eq:sharp-removal}
                  \int_J q_* f(v_*)\,du+K\eta+o(1)
\end{equation}
along this subsequence, by prefix convergence and the same
absolute bound on the last interval.  The constant of $\eta$ is
independent of $D_0$ by the uniform bound on realized densities.

\paragraph{When the projection vanishes.}
The part of the prophet loss above $a_0$ assigned to
the selected variable, in units of $\mu_i^2$, tends to
\[
               \mathcal H(f)=\frac C2\int_{a_0}^1 G_*(x)p(x)^2\,dx .
\]
This uses the same slope convergence and is continuous in the profile
and the scale of the equality case.  If $\mathcal P_0(f)=0$, then $q_* f(v_*)$ is affine
in $q_*$ on $J$, by continuity and positivity of $w$ in its interior.
Since $q_*g_*(v_*)=b_*$, this gives $f(x)=s(g_*(x)-b_*)+t$ for
$v_*(j)\le x\le V_*$.  Both $f$ and $g_*$ are nonincreasing, and $g_*$ is strictly
decreasing below $V_*$, so $s\ge0$.
The left derivative at $V_*$ is zero since the limiting intensity has no
atom there and no marks above $V_*$.  Convexity and monotonicity
then force $f$ to be constant on $[V_*,\infty)$, hence zero there.
Thus $t=0$.  Put
\[
                  \theta=s(g_*(0)-b_*)=s b_* C/(1-C).
\]
The parameter $\theta$ measures how much normalized mean the
proportional curve would account for if extended to zero.
The coefficient $s$ is uniformly bounded for small $\eta$ since
$f\le1$ and $g_*(v_*(j))-b_*$ stays bounded away from zero.

We show that there is $m_2>0$, independent of sufficiently small $\eta$,
such that on this null space
\begin{equation}\label{eq:sharp-tilt-strict}
                \mathcal G_0(f)-\mathcal H(f)\ge m_2\theta^2 .
\end{equation}
For the full proportional profile $g_*-b_*$ on the whole clock, let
$A=-\log q_*$.  Since $q_*(g_*(v_*)-b_*)=b_*(1-q_*)$,
the base gain divided by $b_*$ is
\[
     (1+\beta C)\int_0^1 A\,du-(1+\beta)\int_0^1 q_* A\,du .
\]
In the coordinate $y=G_*(x)$ write
$Q_*(y)=1-C+Cy(1-\log y)$.  Then $q_*=Q_*(y)$,
$|du|=C\,dy/Q_*(y)$ and $dx=Cb_*\,dy/Q_*(y)^2$.
The full prophet-loss coefficient divided by $b_*$ is
\[
 \frac{C}{2b_*}\int_0^{V_*}G_*(x)(-\log G_*(x))^2\,dx
       =\frac12\int_0^1 y(Q_*'/Q_*)^2\,dy
       =\tfrac12[-\log(1-C)-1].
\]
For the last identity use
$(yQ_*'/Q_*)'=Q_*'/Q_*-C/Q_*-y(Q_*'/Q_*)^2$.
The boundary terms vanish and $\int_0^1 C/Q_*=1$.

Here is an explicit rational check of the strict sign.  For
$t(y)=1-y(1-\log y)$ let
\[
 I_m=\int_0^1 t(y)^m\,dy
     =\sum_{h=0}^m(-1)^h \binom{m}{h}
        \sum_{\ell=0}^h\binom{h}{\ell}\frac{\ell!}{(h+1)^{\ell+1}},
 \qquad H_m=\sum_{\ell=1}^m\frac1\ell .
\]
Expanding $-\log(1-Ct)$ and its quotient by $1-Ct$ gives for the
base gain divided by $b_*$
\[
 \sum_{m\ge1} C^{m+1}I_m
       \left[(1+\beta C)H_m-\frac{1+\beta}{m}\right].
\]
The $m=1$ term is $-\beta C^2(1-C)/4$, increasing on
$[.74,.75]$, and every later term is positive and increasing there.
Put $l=37/50$ and $h=3/4$. Truncating the positive terms in the
gain series and bounding the tail of the logarithmic series gives
\[
 \sum_{m=1}^{20} l^{m+1} I_m
       \left[(1+\beta l)H_m-\frac{1+\beta}{m}\right]
       >\frac{1939}{10000},\qquad
 \frac12\left[\sum_{m=1}^{60}\frac{h^m}{m}
           +\frac{h^{61}}{61(1-h)}-1\right]<\frac{1932}{10000}.
\]
These are finite rational comparisons. The first sum bounds the gain
from below, and the second expression bounds the loss from above.  The same moment formula gives
$\sum_{m=0}^{30}l^{m+1}I_m+l^{32}/(1-l)<1$, so the defining
integral for $C$ is less than one at $l$, verifying $C>l$.
Conversely $\sum_{m=0}^7 h^{m+1}I_m>1$ gives $C<h$.
For a profile with zero projection the prefix gain is
$s^2$ times the corresponding proportional prefix gain, and the high
loss is at most $s^2$ times the full proportional loss since
$a_0>v_*(j)$.  Passing from the full clock to $J$ and replacing the
full mean of $A$ by its prefix mean costs $O(\eta)s^2 b_*$
because $0\le A\le-\log(1-C)$.  This proves
\eqref{eq:sharp-tilt-strict} uniformly, including $s=0$.

\paragraph{The reserve and the remaining profiles.}
Along the selected subsequence let $l_c,l_r$ be limits of
$\ell_i^c/\mu_i,\ell_i^r/\mu_i$, and let $t_*$ be the limit of
$a_0 p_i(a_0)/\mu_i$, passing to another subsequence if necessary.
All three numbers belong to $[0,1]$.  When the projection vanishes,
$a_0$ is strictly inside the proportional interval for small $\eta$.
The normalized tail therefore converges there, giving
\[
 t_*=s a_0(-\log G_*(a_0))=o_\eta(1)\theta,\qquad
 l_c+l_r=1-f(a_0)-t_*=1-\theta+o_\eta(1)\theta .
\]
The equalities follow from the ordinary truncated mean identity,
and the small remainders hold uniformly by the compact range of scales in the equality case.  In particular $0\le\theta\le1+o_\eta(1)$.
Also $\int_J q_* f(v_*)\,du\le s b_*(1-C)=d_0\theta$.

We now compare the value of keeping $i$ in the main block with
the reward we get by reserving it. The loss from removing a variable
is proportional to $\theta$. Its terminal reward uses the original
observation and thus counts the part of its mean below the cutoff
as well. In the sum for the terminal reward, assign
$(d_0-e_0)r_i\mu_i$ to variable $i$.  By \eqref{eq:sharp-removal} and
\eqref{eq:sharp-tilt-strict}, when the projection vanishes the limiting net gain
in units of $\mu_i^2$, after subtracting the high loss and the
low quadratic charge $K_2(l_r+t_*)^2$, is at least
\begin{equation}\label{eq:sharp-null-gain}
 m_2\theta^2+(\beta_0 l_c+\beta_1 l_r)
     [d_0(1-\theta)-e_0-K\eta]-2K_2 l_r^2-o_\eta(1)\theta^2 .
\end{equation}
In \eqref{eq:sharp-null-gain}, $K_2$ is the constant multiplying the low-value term in \eqref{eq:poolcost}.
Choose $\beta_1$ with $d_0\beta_1/4>2K_2+1$.
For $\theta\ge1/2$ the reserve term is at least
$d_0(\beta_0 l_c^2+\beta_1 l_r^2)-\beta_1(e_0+o_\eta(1))$.
Take $e_0$ sufficiently small and then $\eta$ sufficiently small
so that the errors are absorbed by $m_2\theta^2/2$.
For $\theta<1/2$ the bracket is at least $d_0/4$ and
$l_c+l_r\ge1/3$, so the positive quadratic terms give a fixed
strict margin for every fixed $\beta_0>0$.
These choices allow $\beta_0$ to be arbitrarily small after $e_0$
is fixed, and $\eta$ may subsequently be decreased further.

\paragraph{A uniform choice of the adjustment.}
It remains to choose a single amplitude $D_0$ for all marginal
distributions. Take the closure of the possible tuples
$(f_i,\ell_i^c/\mu_i,\ell_i^r/\mu_i,a_0p_i(a_0)/\mu_i)$ and the
compact set of scales in \eqref{eq:pure}.  The first coordinate uses locally uniform
convergence, and the other coordinates use ordinary convergence.
On every tuple with $\mathcal P_0(f)=0$ the relations just used hold,
including at $a_0$ by differentiability there.  On this compact space
the continuous function
\[
 \begin{split}
 &\int_J q_* f(v_*)[A_f+\beta(A_f-\overline A_f)]\,du-\mathcal H(f)\\
 &\quad+(\beta_0l_c+\beta_1l_r)
       \left[d_0-e_0-\int_J q_* f(v_*)\,du-K\eta\right]
       -K_2(l_r+t_*)^2
 \end{split}
\]
is strictly positive on the zero set of $\mathcal P_0$.  Here
$\overline A_f$ is the prefix mean of $A_f$.
Consequently adding $D_0\mathcal P_0$ makes it uniformly positive
everywhere for a sufficiently large fixed $D_0=\zeta m_{\rm trig}$.
Indeed outside a neighborhood of the zero set, $\mathcal P_0$ has
a positive minimum.  By uniform continuity, the same strict margin,
possibly halved, holds with the elevated base and projected terms
in \eqref{eq:sharp-gain-limit} for a sufficiently small fixed
$\delta>0$.

This gives a uniform lower bound for every variable when
$F,D,d,|\lambda-1|$ are sufficiently small. Otherwise, for a sequence
of such parameters tending to zero, choose one violating label from
each instance. Compactness gives a convergent subsequence of these
labels' tuples and of the aggregate scales. The comparison
\eqref{eq:sharp-gain-limit} on that subsequence contradicts the strict
margin just proved.
Summing gives a positive multiple of $Q$ after paying the high loss
and $K_2\sum_i(\ell_i^r+a_0p_i(a_0))^2$.
By \eqref{eq:poolcost}, the part of $C(\E_P[X^*]-M_L)$ still to be
covered is at most $F/4+K a(a+\sqrt F)+o(Q)$.
By Young's inequality $K a(a+\sqrt F)\le F/4+K' a^2$.
Taking $d$ sufficiently small absorbs the $o(Q)$ term in the strict
margin.  Substitution into \eqref{eq:sharp-bellman}, keeping the
action loss bound and dropping the nonnegative initial cap residual,
yields \eqref{eq:sharp-clock-fine}.
\end{proof}
\section{Calibrating the stopping rule}\label{sec:calibrate}
To finish the proof of \Cref{thm:small}, we must choose a
multiplier $\lambda$ for the threshold $\widehat v$. The comparison
in \eqref{eq:sharp-clock-fine} gives a lower bound on $R+bT$ relative
to $C(\E_P[X^*]+b)$. Subtracting the bonus leaves a term $b(C-T)$ in the
reward bound. We would therefore like $T$ to be at most $C$. Yet
the lower bound on the probability of reaching a variable in the
main block is $T$, so we would also like $T$ to be at least $C$.
We use independent simulations to choose $\lambda$ so that $T$ has
mean $C$ up to an error of order $1/m$.

We first consider the case $t<t_0$ and specify how to
split the reserved variables between the initial and terminal blocks.
For a small fixed $\xi>0$, set the probability of terminal placement to
\[
                  \tau_{\rm end}=\frac{1-C}{C+\xi}.
\]
We use the order rule of \Cref{sec:sharp-clock}. Within
each reserve block the labels appear in a fixed order. In the main
block we inspect them in increasing order of their assigned times.
The learner draws the entire permutation before seeing any online
value.

\subsection{Reaching a reserved variable}
We need enough probability of reaching the terminal block for its
expected reward to cover the cost of setting variables aside. For
all multipliers in a sufficiently small fixed neighborhood of one,
we can choose the parameters so that
\begin{equation}\label{eq:terminal}
 q_o(1)-\sum_i r_i\ge 1-C-\xi/2,\qquad
                     \beta_1 Q\le\tau_{\rm end}\xi/2 .
\end{equation}
To prove the first inequality, start with multiplier one.
By \eqref{eq:path-transfer}, the empirical and true cumulative
Poisson hazards along $\widehat v$ differ by at most $D/b_0$.
Changing the multiplier from one to $\lambda$ changes the times
at which an offer of value $x$ qualifies only while $\widehat v$
lies between $x$ and $x/\lambda$. This interval of times has length
at most $x|1-1/\lambda|/b_0$. Integrating over offers bounds the
change in cumulative hazard by $K B|\lambda-1|$.
Now \eqref{eq:sharp-main-survival} compares $q_o(1)$ with the
corresponding Poisson survival probability. The estimate following
\eqref{eq:small-marks} places the latter at multiplier one within
$K/A+o(1)+O(D)$ of $1-C$. By \eqref{eq:reserve-mass} we can also
make the sum of the reserve probabilities arbitrarily small.
The second inequality follows from $Q\le Bd$. We give the order
of the parameter choices at the end of the section.

Conditional on terminal placement of variable $i$, the probability
of surviving the initial and main blocks is $q_{-i}(1)\ge q_o(1)$.
To reach $i$ it suffices to survive these blocks and have no other
variable in the terminal block. A union bound thus gives a reach
probability of at least $q_o(1)-\sum_h r_h$.
Conditional on initial placement, only a cap
in the initial block can prevent us from reaching $i$, so its reach
probability is at least $1-\sum_h c_h\ge1-\beta_1 Q$.
Averaging the two bounds with terminal probability $\tau_{\rm end}$ gives
a conditional reach probability of at least
$1-\tau_{\rm end}(C+\xi/2)-\beta_1 Q\ge C$ for each reserved variable.

The terminal rule accepts the first positive value. Whether $i$
is placed in the terminal block and reached there is independent
of its own online value. Hence
\[
 R_{\rm end}\ge \tau_{\rm end}(1-C-\xi/2)\sum_i r_i\mu_i .
\]
As $\xi$ decreases to zero, the coefficient on the right tends to
$d_0=(1-C)^2/C$. Choose $\xi$ small enough that
$\tau_{\rm end}(1-C-\xi/2)\ge d_0-e_0$. This verifies the additional hypothesis
of \Cref{lemma:sharp-clock}.

\subsection{A random checkpoint and an order statistic}
Condition on the pilot, the first block of samples used to estimate
the aggregate tail. For a proposed multiplier $s$, let $q_o(u;s)$
be the probability of reaching time $u$ in the main block. If we
draw an independent uniform checkpoint $W$ in $[0,1]$, then the
probability of reaching it is $T(s)=\int_0^1 q_o(u;s)\,du$.
This gives a way to estimate $T$ for all multipliers from the same
simulations.

Run $m$ independent simulations. In each one, use fresh samples to
draw the placements and inspection times, separate samples for the
online values, and an independent checkpoint $W$. Record the
smallest multiplier for which the search would reach $W$.
If an initial variable has the cap, set this score to infinity.
Otherwise the score is the maximum of $V_i^a/\widehat v(u_i)$ over
main arrivals $u_i<W$, with empty maximum zero. Indeed, an offer
before $W$ stops the search exactly when its ratio exceeds $s$,
provided the search has reached that offer. \Cref{fig:checkpoint}
illustrates why a larger ratio after $W$ has no effect on the score.

Thus for $0<s<\infty$ the distribution function of the score is
$T(s)$ when the main rule uses only its threshold test. Near one,
that test already accepts every cap. The score has no atoms at
finite positive values, even when the offers have atoms. Conditional
on the placements and offer values, each main inspection time has
a density and $\widehat v$ is strictly decreasing.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=12.4cm,y=1cm,>=Stealth]
 \fill[deep!5] (0,0) rectangle (.66,2.9);
 \draw[->,black!60] (0,0)--(1.03,0) node[right] {$u$};
 \draw[->,black!60] (0,0)--(0,3.05) node[above] {$V_i^a/\widehat v(u_i)$};
 \draw[teal,densely dashed,thick] (.66,0)--(.66,3.0);
 \node[teal,above] at (.66,3.0) {checkpoint $W$};
 \draw[deep,thick] (0,2.1)--(.66,2.1);
 \node[deep,left] at (0,2.1) {$1.2$};
 \foreach \xx/\yy in {.12/.87,.34/2.1,.53/1.32,.82/2.58,.92/.52}{
   \draw[black!42,densely dotted] (\xx,0)--(\xx,\yy);
   \fill[deep] (\xx,\yy) circle (2.2pt);
 }
 \node[above,deep] at (.34,2.15) {largest earlier ratio};
 \node[above,black!70] at (.84,2.64) {arrives too late};
 \node[below] at (0,0) {$0$};
 \node[below] at (.66,0) {$W$};
 \node[below] at (1,0) {$1$};
\end{tikzpicture}
\caption{One calibration round with no initial cap. The score is
$1.2$. The rule reaches the checkpoint exactly when the multiplier
is at least $1.2$, regardless of larger ratios after the checkpoint.}
\label{fig:checkpoint}
\end{figure}

To break ties at zero and infinity, attach an independent uniform
tag to each score and sort the tagged scores lexicographically.
For sufficiently large $m$, we can choose an index $j$ with mean
$(m+1)C$ by randomizing between the two adjacent integers bracketing
this number. Choose $j$ independently of all scores and tags. Take
$\lambda$ to be the numerical score at position $j$.

Let $Z$ be the probability that a fresh tagged score lies below the
selected tagged score, given the pilot and the selected pair.
This population rank satisfies
\[
 \E[Z\mid\text{pilot}]=C,\qquad
 \E[(Z-C)^2\mid\text{pilot}]\le K/m .
\]
Indeed the independent tags make the population ranks uniform
on $[0,1]$. Conditional on $j$, the selected rank has law
$\operatorname{Beta}(j,m+1-j)$ with mean $j/(m+1)$ and variance
at most $1/(4(m+2))$. Randomizing between adjacent indices adds
at most $1/(4(m+1)^2)$ to the variance. Since the score has no
finite positive atoms, $Z=T(\lambda)$ almost surely whenever
$0<\lambda<\infty$.

If $\lambda$ falls outside the chosen neighborhood of one, the
learner accepts only caps. Otherwise it uses fresh samples,
independent of the simulations, to draw the permutation for online
play.

To bound the error in $\lambda$, we show that a small change in
the multiplier near one produces at least a proportional change in
$T$. First, the empirical expected duration equals $C$ because the
chosen bonus rate is an interior minimizer. By
\eqref{eq:sharp-main-survival} and \eqref{eq:path-transfer}, this
gives $|T(1)-C|\le K(D+Q)$ when $D_{\rm raw}$ and $d$ are
sufficiently small.

Choose $0<x_1<x_2<b_0/2$. This interval lies strictly inside
$(0,V_*)$ at every possible scale. By \eqref{eq:pure}, each limiting
intensity has a positive continuous density there. Compactness
therefore bounds the true retained intensity of $[x_1,x_2]$ away
from zero whenever $F,D,d$ are sufficiently small.

Fix $s_1<s_2$ near one. An offer $x\in[x_1,x_2]$ qualifies for
$s_1$ alone while $\widehat v$ decreases from $x/s_1$ to $x/s_2$.
Since the speed is at most $B+1$, this takes at least
$x(1/s_1-1/s_2)/(B+1)$ units of time. From the end of that interval
the curve still has to descend by $x/s_2$ before it reaches zero.
Thus a fixed positive fraction of all checkpoints occurs after the
intervals for every $x$ in the band.

Each variable has probability bounded away from zero of entering
the main block, and its inspection time there has density bounded
away from zero. For each of these late checkpoints, integration over
$[x_1,x_2]$ shows that the sum over labels of the decreases in their
qualification probabilities is at least a constant times $s_2-s_1$.
In the difference of the two survival products, each such decrease
is multiplied by a product of survival factors from other labels.
These products are bounded away from zero since each
$c_i+D_i(1)\le K\mu_i<1/2$ and their sum is bounded.
Telescoping the products and integrating over the late checkpoints
therefore gives
\begin{equation}\label{eq:cdf-slope}
                  T(s_2)-T(s_1)\ge c_*(s_2-s_1)
\end{equation}
for a fixed $c_*>0$. The argument integrates over inspection times
and so applies equally to discrete offers.

Fix the neighborhood of one and let $\mathcal A$ be the event
that $\lambda$ belongs to it. Take $D_{\rm raw}$ and $d$ small enough
that $|T(1)-C|$ is less than half the increase guaranteed by
\eqref{eq:cdf-slope} between one and either boundary.
Then a score outside this neighborhood, including zero or infinity,
forces $|Z-C|$ to exceed a fixed positive constant. Conditional on
any pilot satisfying the stated error bound, we have
\begin{equation}\label{eq:calibration}
 \Pr(\mathcal A^c)\le K/m,\quad
 \E[\1_{\mathcal A}|\lambda-1|^2]\le K(m^{-1}+D^2+Q^2),
 \quad \left|\E[\1_{\mathcal A}(T(\lambda)-C)]\right|\le K/m .
\end{equation}
The first bound follows from the second moment of $Z-C$. On
$\mathcal A$, \eqref{eq:cdf-slope} gives
$c_*|\lambda-1|\le |Z-C|+|T(1)-C|$, which proves the middle bound.
For the last bound, the conditional mean of $Z-C$ is zero before
we restrict to $\mathcal A$. The omitted event has probability
$O(1/m)$ and $|Z-C|\le1$, so the restriction changes this mean
by at most $O(1/m)$. This cancellation uses the average over the
calibration samples.

\subsection{The cost of a threshold error}
\begin{proof}[Proof of \Cref{thm:small}]
Continue to condition on the first sample block. On $\mathcal A$,
\Cref{lemma:sharp-clock} gives a reach probability of at least
$T(\lambda)$ conditional on main placement. Conditional on reserve
placement the reach probability is at least $C$. The probability
$r_i$ of reserve placement is fixed by the pilot and the underlying
laws, independently of the simulation results. Thus the first and
last bounds in \eqref{eq:calibration} give a reach probability of
at least $C-O(1/m)$ for each variable after averaging over calibration.

We next bound the loss $L$ from using $\lambda\widehat v$ in place
of $v$. By \eqref{eq:path-transfer} and $v(u)\ge b_0(1-u)$, the
relative error for $u<1$ on $\mathcal A$ is at most
$h=K(D+|\lambda-1|)$, which we may take below $1/2$. Fix an offer
$x>0$. If the two thresholds lead to different decisions, $x$
lies between them. Hence $|v(u)-x|\le hv(u)\le 2hx$.
As illustrated in \Cref{fig:decisions}, the loss at each such time
is at most $2hx$, and the set of these times has length at most
$4hx/b_0$ because $v$ decreases at speed at least $b_0$.
Integrating first over time and then over offers gives
\[
 L\le K h^2\int x^2\,\nu(dx)\le K B h^2 .
\]
By \eqref{eq:gap-paid}, the term $K a^2$ in
\eqref{eq:sharp-clock-fine} is at most $F/4+O_A(D^2)$.
The middle bound in \eqref{eq:calibration} controls the expected
decision loss on $\mathcal A$.
To remove the bonus, use the last bound in \eqref{eq:calibration}.
The rate $b$ is fixed given the pilot, so the term $b(C-T(\lambda))$
contributes at worst $-O(1/m)$ in expectation on $\mathcal A$.
On $\mathcal A^c$ we use nonnegativity of the reward and the first
bound in \eqref{eq:calibration}. The resulting conditional expected
reward is at least
\[
                C\E_P[X^*]+\kappa Q-K(m^{-1}+D^2+Q^2).
\]
Choose $d_{\rm s}$ small enough that $Q\le B d_{\rm s}$ gives
$KQ^2\le\kappa Q/2$. For $t\ge t_0$, the fixed positive reward
margin obtained in the preceding analysis also bounds a positive
multiple of $Q$. By \eqref{eq:pilot}, the probability that
$D_{\rm raw}$ exceeds its fixed upper bound is $O(1/m)$.
Moreover, on the event that $t<t_0$ and the cutoff is defined,
$D^2\le 9D_{\rm raw}^2$ by \eqref{eq:pullback}. Its contribution
to the unconditional second moment is therefore $O(1/m)$.
Averaging over the first sample block now proves both guarantees
of \Cref{thm:small}.

The learner tests only conditions it can evaluate from its data.
It accepts only caps if a computation is undefined or an observable
parameter falls outside its prescribed range. Per variable, the
pilot uses $m$ observations. Each of the $m$ simulations uses at
most $m_{\rm trig}+3$ observations, one for the reserve decision, one for
the base density, $m_{\rm trig}$ for the projection, and one to simulate
the online value. Drawing the final permutation takes at most
$m_{\rm trig}+2$ more. For the finitely many smaller $m$ for which the
construction does not apply, we increase the error constant and
accept only caps.

\end{proof}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,semithick]
 \begin{scope}
 \node at (3.35,3.6) {\textbf{A fixed observation $x$}};
 \draw[->,black!55] (0,0)--(6.65,0) node[right] {$u$};
 \draw[->,black!55] (0,0)--(0,3.2);
 \fill[teal!16] (2.5,1.6)--(4.25,1.6)--(4.25,.9)--cycle;
 \draw[deep,thick] (.25,2.5)--(6,.2);
 \draw[rust,thick] (.25,3.2)--(6,.9);
 \draw[black!65,densely dashed] (0,1.6) node[left] {$x$}--(6.3,1.6);
 \draw[black!50,densely dashed] (2.5,1.6)--(2.5,0) node[below] {$u_0$};
 \draw[black!50,densely dashed] (4.25,1.6)--(4.25,0) node[below] {$u_1$};
 \node[anchor=west,deep] at (5.95,.26) {$v$};
 \node[anchor=west,rust] at (5.95,.95) {$\lambda\widehat v$};
 \draw[<->,teal] (2.5,.38)--(4.25,.38);
 \node[teal,above] at (3.375,.38) {$O(hx)$};
 \end{scope}
 \begin{scope}[xshift=8.35cm]
 \node at (3.15,3.6) {\textbf{A fixed inspection position}};
 \draw[->,black!55] (0,0)--(6.45,0) node[right] {$x$};
 \draw[->,black!55] (0,0)--(0,3.2);
 \fill[teal!16] (1,0)--(3.15,2.15)--(5.3,0)--cycle;
 \draw[rust,thick] (1,0)--(3.75,2.75);
 \draw[deep,thick] (2.55,2.75)--(5.3,0);
 \node[deep,left] at (2.55,2.8) {$t_1-x$};
 \node[rust,right] at (3.75,2.8) {$x-t_0$};
 \node[below] at (1,0) {$t_0$};
 \node[below] at (5.3,0) {$t_1$};
 \node[teal] at (3.15,.65) {$\frac14(t_1-t_0)^2$};
 \end{scope}
\end{tikzpicture}
\caption{Two quadratic losses. On the left the estimated threshold
rejects $x$ for too long. The shaded area is the integrated decision
loss for parallel thresholds. On the right a decision common to
two instances loses at least the smaller of the two indicated
amounts in total.}\label{fig:decisions}
\end{figure}
\FloatBarrier
\paragraph{Order of the constants.}
First fix $b_0$ and $K_2$ in the Poisson comparison. In
\Cref{lemma:sharp-clock} take $\beta_1$ large and then $e_0$
small. Choose $\xi$ so that the coefficient of the terminal reward
is at least $d_0-e_0$. Next take $\beta_0>0$ and then $\eta>0$
small enough for the positive margin when the projection vanishes
and for the bound on $\sum_i r_i$. In particular we require
$a_0=2(B+1)\eta<b_0/2$ and $\beta_1a_0\le1$. Fix the coefficient
of the projection and then the threshold elevation. Choose $A$
large enough to make the $K/A$ errors in \eqref{eq:terminal}
sufficiently small, and then choose a sufficiently narrow
neighborhood of one for the multiplier.

Finally take $t_0$, the upper bound on $D_{\rm raw}$, and
$d_{\rm s}$ small enough for the estimates near equality, including
$4At_0\le b_0\eta/4$ and the bound on $a^2$ from \eqref{eq:gap-paid}.
With $t_0$ fixed, choose the probability of accepting only caps when
$t\ge t_0$. Decrease the upper bounds on $D_{\rm raw}$ and $d$
further if needed. All choices are independent of the number of
labels and of $m$.
\section{Polynomial-time implementation}\label{sec:implementation}

The proof so far uses continuous inspection times and exact solutions
of scalar equations. We first give two elementary computational tools.
We then discretize the small-mean policy. For the other instances,
\Cref{sec:sharp-margin} uses the same tools to find an order for a
finite product and to combine several orders. All three computations
reuse the available observations.

\begin{lemma}[Computing the benchmark]\label{lem:root-approx}
For rational $0<\xi\le 1/1000$, one can compute a rational within
$\xi$ of $C$ using a number of arithmetic operations polynomial in
$1/\xi$. The bit cost is polynomial in $1/\xi$ and the encoding
length of $\xi$.
\end{lemma}
\begin{proof}
For $z\in[.74,.75]$ expand the left side of \eqref{eq:sl-root} as
$\sum_{j\ge0}z^{j+1}I_j$, with $I_j$ as in \Cref{sec:sharp-clock}.
Its slope is at least one, since $I_0=1$ and all moments are
nonnegative. Keep terms through the first $j=N$ for which
$4(3/4)^{N+2}\le\xi/4$. The omitted sum is at most $\xi/4$.
On a uniform grid of $\lceil 1/\xi\rceil$ intervals in $[.74,.75]$,
return the first grid point where the partial sum is at least one.
The partial sum is below one to the left of $C$ and at least one
at every point to the right of $C+\xi/4$. The bounds
$.744<C<.746$ ensure that the scan succeeds. The finite formula for
$I_j$ uses only binomial coefficients, factorials and integer powers
of polynomial bit length. Taking common denominators in the two
finite sums gives the stated bounds.
\end{proof}

\begin{lemma}[Multiplicative weights]\label{lem:mw}
Start with weight one on each of $d\ge1$ tests. In round $t$ let
$w_t$ be the normalized weights, choose scores $s_t\in[-1,1]^d$
and multiply weight $j$ by $1-\eta s_{tj}$. If
$0<\eta\le1/2$ and $T\ge1$ satisfies $T\eta^2\ge\log d$, then
\[
 \min_j\frac1T\sum_{t=1}^T s_{tj}
 \ge \frac1T\sum_{t=1}^T\sum_j w_{tj}s_{tj}-2\eta .
\]
\end{lemma}
\begin{proof}
The total weight is multiplied by $1-\eta\sum_j w_{tj}s_{tj}$
in round $t$. Its final logarithm is at most
$\log d-\eta\sum_{t,j} w_{tj}s_{tj}$. It is at least the logarithm
of each individual weight, which is at least
$-\eta\sum_t s_{tj}-T\eta^2$. Here
$-x-x^2\le\log(1-x)\le-x$ for $|x|\le1/2$, as follows by
differentiation. Rearranging proves the claim.
\end{proof}

\subsection{Computing the small-mean policy}

\begin{lemma}[Finite implementation for small means]\label{lem:finite-small}
The two guarantees of \Cref{thm:small} hold with a learner that takes
polynomial time in $n,m$ in the real-arithmetic model. For rational
observations the bit cost is polynomial in $n,m$ and the total bit
length of the observations. The learner uses polynomially many fair
random bits and has the same hard sample budget as the construction
in \Cref{sec:calibrate}.
\end{lemma}

\begin{proof}
We keep the observed values, including the live ones, at their
original precision. We discretize the two choices of the pilot,
the inspection times and the calibration scores. The analysis compares
the resulting rule to a continuous-time policy with the \emph{same}
pilot choices. This lets the pilot have several nearly optimal rates
or several roots of \eqref{eq:root-choice}.

Choose the fixed design parameters rationally, using the strict
margins in the order of choices at the end of \Cref{sec:calibrate}.
We can use a rational upper bound for $B$ and a positive rational
lower bound for $\mu_{\min}$. Quantities defined by formulas involving $C$,
such as the terminal placement probability, are evaluated to the
precision stated below. We give the construction for $n\ge1$ and
sufficiently large $m$. For the remaining $m$ we use the cap-only
rule as before. If the sum of empirical means exceeds $B+1/2$,
use the cap-only rule as well. This test passes whenever
$D_{\rm raw}\le1/2$, since integrating the uncensored empirical
tail gives the sum of empirical means.

\paragraph{Evaluating a pilot.}
Write $f(a,b)$ for the empirical gap at cutoff $a$ and rate $b$,
and $f(a)=\min_{b_0\le b\le1/4}f(a,b)$. Let
$g_{a,b},V_{a,b}$ be the corresponding empirical generator and
initial value. For $a>0$ an observation $y$ has weight
$m^{-1}\max\{0,\min\{1,y/a-1\}\}$, and at zero cutoff we retain
all positive observations. These formulas give the tail and generator
by finite sums. On the retained pilot,
$b_0\le g_{a,b}\le B+1$. To evaluate the threshold at time $u$,
solve
\[
                 \int_0^x \frac{\dd z}{g_{a,b}(z)}=1-u
                 \qquad (0\le x\le B+1).
\]
A uniform mesh of width at most $s$ gives an absolute integration error
at most $s/b_0$ by monotonicity. The reciprocal generator is at
least $1/(B+1)$, so the first mesh crossing, clipped to the last
point if necessary, has value error $O(s)$. The empirical Poisson
maximum is another integral of a monotone function, now on $[0,1]$
with range in $[0,1]$. The same mesh gives error $O(s)$, including
at atoms. Its exponential evaluations have arguments in $[-n,0]$.
For example, to compute $\exp(-z)$ with $0\le z\le n$, use
$(1-z/p)^p$ with $p=\lceil 2n+4n^2/s\rceil$. Since
$0\le-\log(1-w)-w\le w^2$ for $0\le w\le1/2$, the error is
at most $n^2/p$. Together with \Cref{lem:root-approx} this gives
$f(a,b)$ and any threshold to absolute error $s$ in time polynomial
in $n,m,1/s$, by reducing the mesh width by a fixed factor.

\paragraph{A grid for the rate.}
Subdivide $[b_0,1/4]$ into equal intervals of length
$h\asymp 1/((n+1)m^2)$. Evaluate each objective to error $h^2$
and take any least computed value. Denote it by $\widetilde f(a)$
and the chosen rate by $b(a)$. Since $V_{a,b}$ is $1$-Lipschitz
in $b$, we have $|\widetilde f(a)-f(a)|=O(h)$ and
$f(a,b(a))\le f(a)+O(h)$, uniformly in $a$.

We need better control of the derivative than this estimate alone
gives. For fixed $a$, \eqref{eq:duration} gives the derivative of
$V_{a,b}$ as
\[
           g_{a,b}(V_{a,b})\int_0^{V_{a,b}}g_{a,b}(z)^{-2}\dd z .
\]
The generator is $n$-Lipschitz in its argument and changes by exactly
the change in the rate at a fixed argument. The first factor is thus
$(n+1)$-Lipschitz, and the second is $O(1)$-Lipschitz since its
integrand has rate derivative bounded by $2/b_0^3$ and its upper
limit is $1$-Lipschitz. Both factors are bounded. At the chosen grid
point each available neighbor has true objective at least
$f(a,b(a))-2h^2$. Comparing the two difference quotients with the
derivative gives
\[
     |\partial_b f(a,b(a))|=O((n+1)h)=O(m^{-2})
\]
at interior grid points. At $b_0$ the derivative is at least
$-O(m^{-2})$. Thus the empirical expected duration differs from
$C$ by $O(m^{-2})$ at an interior point, and is at least
$C-O(m^{-2})$ at the lower endpoint. The fixed gaps at the two
endpoints proved in \Cref{sec:poisson} still exclude the upper
endpoint on a good pilot and the lower one in the small-gap case.

\paragraph{Choosing a cutoff.}
Put $t=f(0)$ and use the small-gap branch when
$\widetilde f(0)<t_0$. Otherwise $t\ge t_0/2$ for large $m$,
so we choose the cap-only mixing probability using the smaller
margin $\min\{t_0/2,3b_0\}$. On
the small-gap branch $t\le2t_0$. Instead of solving for an exact
root, put $s_0=t+1/m$ and consider
$H(a)=a-A(f(a)+1/m)$. The crossing estimate in
\Cref{sec:poisson} gives
\[
 H(0)<0,\qquad
 H(2As_0)\ge A s_0-K A^2s_0(2As_0+\sqrt t)>0 .
\]
Here and below we may decrease $t_0$ and increase the fixed lower
bound on $m$. In particular choose $8At_0<b_0\eta/4$,
then take $m$ large enough that $4A(2t_0+1/m)\le b_0\eta/4$.
The additional $1/m$ keeps the chosen cutoff away
from zero even on a pilot with a very small gap.

For each observation $y$, the function $y\pi_a(y)$ is $4$-Lipschitz
in $a$. Its only nonconstant piece has $y/2<a<y$, with derivative
$-y^2/a^2$. Monotone retention therefore bounds the integrated
difference of the two empirical tails by $4n|a-a'|$. The generator
and maximum comparisons used in \eqref{eq:path-transfer} show that
$f$ is $8n$-Lipschitz, since the same bound holds at every fixed rate.
Scan $[0,1]$ in increasing order on an equal mesh of width at most
$A/[16m(1+8An)]$. Use the first point for which
\[
          |a-A(\widetilde f(a)+1/m)|\le A/(8m).
\]
A grid point immediately below a zero of $H$ in $[0,2As_0]$
passes this test for large $m$, by the two error estimates. If
the scan fails, use the cap-only rule. On a good pilot it produces
$a\le2As_0$, and with $b=b(a)$ and $\widehat F=f(a,b)$ we have
\[
      |a-A(\widehat F+1/m)|\le A/(4m),\qquad
      \widehat F/a\le 1/A .
\]
These inequalities suffice wherever \eqref{eq:root-choice} was used.
In \eqref{eq:small-marks} the dyadic sum uses only the bound on
$\widehat F/a$, and
$\sqrt{\widehat F}(1+\log(x/a))$ still tends to zero as $a\downarrow0$.
The empirical gap at the chosen rate is at most $a/A\le 2s_0$,
which is small enough for the interior comparison. The estimate \eqref{eq:gap-paid} becomes
$a^2\le K_A(F^2+D^2+m^{-2})$. We again absorb the term in $F^2$
by choosing the gap tolerance small. The bound
$2a\le b_0\eta/4$ is preserved by the same choice and sufficiently
large $m$. The duration error adds $O(m^{-2})$ to the comparison
of $T(1)$ with $C$.

\paragraph{Inspection times.}
Consider first the ideal continuous clocks with these grid choices.
We describe how to couple one complete draw of the schedule, values
and checkpoint to a finite simulation. Let $s=(nm)^{-4}$.
Round each uniform draw down to a dyadic mesh of width at most $s$.
For a Bernoulli draw clamp the computed probability $p$ to $[0,1]$
and test whether the rounded uniform is strictly less than $p$.
Keep probabilities zero and one exact. Test for a zero sample before
performing any division by a triggered value.
For any specified Bernoulli probability, rounding the probability
to error $O(s)$ and using such a uniform draw changes the outcome
with probability $O(s)$. This includes the terminal placement
probability, computed using \Cref{lem:root-approx}. For the test $y>aU$, the exceptional
interval of $U$ has length at most $s$, also when $a$ is very small.
If $a=0$, just test $y>0$. Keep all comparisons with $0,1,a_0$
exact. Use the same convention for the cap-only rule, and explicitly
reject zero and accept the cap whenever reached.

Take an equal mesh on $J$ and on its complement, of widths at most
$s$ and at least a fixed multiple of $s$. For each realized density
from \eqref{eq:sharp-rho}, compute approximations at cell midpoints.
The first adjustment uses the integral of an indicator with at
most one jump. Its integral on every prefix is computed to $O(s)$
by rectangular sums, even if the threshold evaluations have error
$s$, because the raised threshold decreases at speed at least $b_0$.
In the projected adjustment a triggered value below $b_0\eta/2$
contributes zero on $J$. For larger values the reciprocal of the triggered value is at
most $2/(b_0\eta)$. Thus the divided excess lies in $[0,1]$,
has Lipschitz constant at most $2(1+\delta)(B+1)/(b_0\eta)$ on
$J$, and changes by at most $2(1+\delta)s/(b_0\eta)$ under the
threshold approximation. The bound holds separately for every
triggered value and either outcome of its censoring coin.

To compute $q_*$, invert the integral of the reciprocal of
$C^{-1}-1+y(1-\log y)$ as in \Cref{sec:poisson}. This reciprocal
is monotone and bounded above and below by positive constants.
Divide $[0,1]$ into $\lceil1/s\rceil$ equal intervals and use
right-endpoint sums, approximating $C$ and each integrand to $O(s)$.
Every evaluation point $y$ satisfies $y\ge s/2$. One can therefore
integrate $1/z$ from $y$ to $1$ by a mesh of order $s^2$, since the
total variation of $1/z$ there is at most $2/s$. The inverse has error $O(s)$ and on $J$
the argument of the logarithm in \eqref{eq:pure} stays a fixed
distance above zero. Hence $q_*$ is Lipschitz on $J$ and is available
there to error $O(s)$. The weighted Gram matrix and the two inner
products defining $P$ are now rectangular sums with error $O(s)$.
The determinant of the exact matrix is a fixed positive number.
For small $s$ the computed determinant is at least half that number,
so the formula for the inverse changes each coefficient by $O(s)$,
uniformly over the two bounded inner products. Thus all density
evaluations have error $O(s)$, including for a schedule with no
trigger, when the projected term is zero. The exact realized densities
are uniformly Lipschitz on each of the two intervals, since even the
indicator in the first adjustment occurs inside an integral.

Multiply the computed densities by the cell lengths and normalize.
Their total variation distance from the ideal cell probabilities
is $O(s)$. The lower density bound ensures positivity for large $m$.
Sample from the cumulative probabilities with a dyadic uniform mesh
of width at most $s^2$, so rounding at $O(1/s)$ boundaries costs
$O(s)$ in total. Conditional on the samples and the placement coins,
we can couple the selected cell to the cell of the ideal time with
mismatch probability $O(s)$. Use its midpoint as the finite time.
All clocks use independent randomness across labels, including
independent samples for the adjustments. A singular computed matrix
or invalid probabilities trigger the cap-only rule.

\paragraph{Scores and their ties.}
Choose a fixed rational interval around one strictly inside the
neighborhood where \eqref{eq:cdf-slope} holds. Subdivide it into
equal steps of order $1/m$, with endpoints $s_1<\cdots<s_L$.
Fix the endpoints $s_1<1<s_L$ before choosing the tolerances for
the pilot error and the largest mean. Shrink these tolerances and
increase the minimum block size so that
\[
 |T(1)-C|\le (c_*/2)\min\{1-s_1,s_L-1\}.
\]
This is possible by the $O(D+Q+m^{-2})$ bound just proved.
Use the same rounded checkpoint for all grid points.
In one simulation record the first grid multiplier at which the
checkpoint is reached, or an upper sentinel if there is none.
Use a lower sentinel if the first grid point already succeeds.
Test the inequalities by multiplication, using the same nonnegative
rounded thresholds for every multiplier. An initial cap gives the
upper sentinel. The grid lies where the main threshold accepts
the cap on every good pilot. For the implementation we may enforce
that rule explicitly. A sentinel selected for play gives the
cap-only policy.

For a fixed grid point, a change of the decision at a given label
requires its ideal time to lie in an interval of length $O(s)$,
apart from failure of the placement or clock coupling. Indeed,
conditional on the online value and the censoring coin, the ideal
threshold crosses that value at speed bounded below, and the time
and threshold errors change the test by $O(s)$. This argument covers
atoms, since it uses the bounded density of the independent clock.
An inspection order or a comparison with the checkpoint can change
only when two times are within $2s$, except on a coupling failure.
A union bound over pairs and over the $L=O(m)$ tests gives failure
probability $O((n^2+nm)s)$ per simulation. The same bound applies
to the final draw. Over all simulations and the final draw the total
is $O(1/m)$. Ties of rounded clocks may be broken by label. A failed
coupling costs at most one in any reach or bounded reward estimate.

It remains to justify calibration for the ideal clocks with
\emph{grid} scores. Attach independent continuous tags in the
analysis. Sorting the numerical scores already gives the selected
numerical multiplier, regardless of the tags. Choose the index as
in \Cref{sec:calibrate}, approximating $C$ to error $s$ and rounding
the mixing probability to error $s$. The mean of the tagged
population rank $Z$ is then $C+O(s)$ and its mean squared distance
from $C$ is $O(1/m)$. For an interior grid score $s_j$ the selected
rank lies between $T(s_{j-1})$ and $T(s_j)$. The difference is
$O(1/m)$, since each value $x$ changes qualification over a time
interval of length at most $x|1/s_{j-1}-1/s_j|/b_0$. Summing uses
the density bound and $S\le B$. At the lower sentinel $Z\le T(s_1)$ and at the upper sentinel
$Z\ge T(s_L)$. Thus at either sentinel the rank stays a
fixed distance from $C$ by \eqref{eq:cdf-slope} and the bound on
$T(1)-C$. Consequently \eqref{eq:calibration} still holds, with
$|T(\lambda)-Z|=O(1/m)$ on the event of an interior score.
In particular the signed duration error remains $O(1/m)$.
The fixed-gap branch uses uniform times and needs only the same
coupling for one draw. The proof of \Cref{thm:small} now applies
with an additional $O(1/m)$ error in reward and in each reach.

\paragraph{Resources.}
The grids use polynomially many points. Powers in the exponential
approximation may be computed by repeated multiplication. To bound
the bit cost, store primitive mesh values and approximations to
transcendental quantities as rationals, rounding each completed
approximation to a dyadic of the requested accuracy. The powers
have polynomial exponents. In the real-arithmetic model all rounding
of bounded quantities can use comparisons with a polynomial-size
mesh. Each displayed sum has polynomially
many terms, and a common denominator can be taken to be the
product of the denominators of its terms. The number of successive
stages of sums, divisions and fixed-size matrix inversions is bounded
independently of $n,m$. Grid searches retain an index and compare
values, without feeding previous rational outputs into a growing
recursion. Thus all intermediate bit lengths and the number of
arithmetic operations are polynomial. All random choices use
polynomially many bits, with no rejection loop. The pilot takes
$m$ samples per label, the $m$ simulations take at most
$(m_{\rm trig}+3)m$ more, and the final schedule takes at most $m_{\rm trig}+2$.
Each simulation reuses its own draws for every multiplier.
The learner fixes its entire schedule before seeing the live offers.
\end{proof}
\section{Simultaneous reward and reach for bounded values}
\label{sec:sharp-margin}

We now remove the restrictions on the sum $S$ and the largest mean
$d$ in \Cref{thm:small}. We retain a bound on the expected number of
positive observations. The cutoff in \Cref{sec:lift} will enforce
this bound even when the original variables are always positive.

\begin{theorem}[Bounded reward and reach]\label{prop:sharp-reduce}
Fix $\mu_{\min}>0$. There are constants $\rho,K>0$ such that the following
holds for all $n,m\ge1$. Let $V_1,\ldots,V_n$ be independent
random variables in $[0,1]$ with
\[
 \mu_{\min}\le\E_P[X^*]\le .005,\qquad
 \Pr_P(X^*=1)\le .003,\qquad
 L(P)\le 2\log(em).
\]
Set $s_{n,m}=\min\{1/n,1/\log(em)\}$. A cap-compatible learner
using at most $Km$ samples per distribution satisfies
\begin{equation}\label{eq:simul}
 \E_P[X_\tau]\ge C\E_P[X^*]+\rho s_{n,m}-K/m,\qquad
 q_i\ge C+\rho s_{n,m}-K/m\quad\text{for every }i.
\end{equation}
\end{theorem}

The two terms in $s_{n,m}$ come from different choices of policy.
Let $d_{\rm s}$ and $\kappa_{\rm s}$ be the constants in \Cref{thm:small}
for $B=6$. When $S\le6$ and $d\le d_{\rm s}$, the extra reward
$\kappa_{\rm s}Q$ is at least $\kappa_{\rm s}\mu_{\min}^2/n$. Occasionally
accepting only the cap raises every reach probability while using
at most half of this extra reward.

For the remaining instances we obtain a margin of order $1/\log(em)$.
We group variables that rarely take positive values, then learn
a mixture of orders on the smaller instance. In each round we find an
order for a weighted sum of reward and reach probabilities. Increasing
the relative weights of the smallest scores makes the uniform mixture
of the computed orders good for every score.

\subsection{Choosing the learner and grouping rare observations}

Write $L=2(1+\lceil\log_2 m\rceil)$, so $2\log(em)\le L=O(\log(em))$, and suppose $m$ is sufficiently large in terms of
$\mu_{\min}$. From $m$ full training rounds compute the sum $\widehat S$ and
maximum $\widehat d$ of the empirical means. If $\widehat S\le5$
and $\widehat d\le d_{\rm s}/2$, use the learner of \Cref{thm:small}
with the modification below. Otherwise group the variables as
described below. Both procedures use fresh samples.

The cutoffs leave room for estimation error. Except with probability
$O(1/m)$, the first procedure is used only when $S\le6$ and
$d\le d_{\rm s}$. The second is used only when $S\ge4$ or when
$S\le6$ and $d\ge d_{\rm s}/4$. Indeed $\operatorname{Var}(\widehat S)
\le S/m$. When $S\le6$, Chebyshev's inequality bounds the probability
of an error larger than one by $6/m$. Summing the individual variance
bounds shows that any empirical mean differs from its true mean by
more than $d_{\rm s}/4$ with probability at most $16S/(m d_{\rm s}^2)$.
When $S>6$, only a lower tail matters, and
$\Pr(\widehat S\le5)\le S/(m(S-5)^2)\le6/m$.

\paragraph{When the means are small.}
Since $S\ge\E_P[X^*]\ge \mu_{\min}$, we have $Q\ge S^2/n\ge \mu_{\min}^2/n$. With probability
$h_0/n$ use the plan that accepts only the cap, and otherwise run
the learner from \Cref{thm:small} on fresh samples. Here
$0<h_0<\min\{1,\kappa_{\rm s}\mu_{\min}^2/2\}$ is fixed. This costs at
most $h_0/n$ in reward. The cap-only plan reaches every variable
whenever no value equals one, an event of probability at least $.997$.
Thus on the class covered by \Cref{thm:small} we have
\[
 \E_P[X_\tau]\ge C\E_P[X^*]+\frac{\kappa_{\rm s}\mu_{\min}^2-h_0}{n}-O(1/m),\qquad
 q_i\ge C+\frac{h_0(.997-C)}{n}-O(1/m).
\]

\paragraph{When one mean or their sum is large.}
The learner estimates each law separately only when the corresponding
variable is positive often enough in training. It estimates one
measure for all other labels together. Write $p_i=\Pr(V_i>0)$ and
$\tau_{\rm grp}=L^{-4}$.
In $m$ fresh training rounds, let $J$ consist of the labels with
empirical positive frequency greater than $\tau_{\rm grp}$. Except
with probability $O(1/m)$,
\[
 |J|\le 2L/\tau_{\rm grp},\qquad \max_{i\notin J}p_i\le2\tau_{\rm grp} ,
\]
with an empty maximum interpreted as zero. The first bound follows
by applying a Chernoff bound to the total number of positive samples,
whose mean is at most $mL$. For the second, at most $L/(2\tau_{\rm grp})$
variables have $p_i>2\tau_{\rm grp}$, and each is missed with probability
at most $\exp(-m\tau_{\rm grp}/4)$. In particular if $d\ge d_{\rm s}/4$,
a variable of mean at least $d_{\rm s}/4$ is kept separately for
all sufficiently large $m$.

To see what the learner must estimate, first consider the auxiliary
instance obtained by keeping the variables in $J$ and replacing all
others by $N=\lceil L^8\rceil$ independent variables with a common
law. Call these new variables \emph{slots}. Pool the positive parts
of the remaining distributions into the measure
\[
          \nu(D)=\sum_{i\notin J}\Pr(V_i\in D,\ V_i>0).
\]
Each slot has law $\nu/N$ on $(0,1]$ and the remaining probability
at zero. This preserves both $S$ and the expected number of positive
observations. Write $P'$ for this auxiliary product.

A plan for the auxiliary instance specifies a permutation and a
threshold at each position, including the decision at equality.
To use it on the original variables, assign each label outside $J$
to a uniform slot. Make these assignments independently of one
another and of the plan. Before play, replace each slot by its
assigned labels in a fixed order. All these labels use the threshold
of that slot. Skip empty slots.

\begin{lemma}[Transferring a plan]\label{lem:slot-transfer}
Let $\bar q'$ be the average probability of reaching a slot under
a cap-compatible plan for the auxiliary instance. The expected maximum,
the probability of a cap, the expected reward and each reach in $J$
change by at
most
\begin{equation}\label{eq:slot-error}
 \Delta=\sum_{i\notin J}p_i^2+\nu((0,1])^2/N=O(L^{-3})
\end{equation}
when passing between the auxiliary and original products. Every
label outside $J$ is reached in the original product with probability
at least $\bar q'-\Delta-1/N$.
\end{lemma}
\begin{proof}
We couple the lists of positive values in the slots through a common
Poisson process. For each original label $i\notin J$, replace the
indicator of a positive observation by a Poisson count with mean $p_i$.
For each occurrence draw a value from the conditional positive law
and assign it independently to a uniform slot. This gives independent
Poisson processes of intensity $\nu/N$ in the slots. Starting from
the auxiliary instance gives exactly the same processes if we replace
each slot's positive indicator by a Poisson count of mean $\nu((0,1])/N$
and draw the values from the slot's conditional positive law.
The total variation distance between a Bernoulli and a Poisson
variable of common mean $p\in[0,1]$ is $p(1-e^{-p})\le p^2$.
Adding these errors bounds the probability of disagreement by
$\Delta$ in \eqref{eq:slot-error}, with $\Delta\le 2\tau_{\rm grp} L+L^2/N$.
Couple the variables in $J$ identically.
When the lists agree, each slot contains at most one positive value,
and the plan rejects every zero. The maximum, reward, occurrence of
a cap and inspections in $J$ therefore agree as well.

For an individual label $i\notin J$, the coupling of positive values
does not identify its position. Fix a slot $s$ and first run the
plan without $i$. If nothing is accepted through the end of $s$,
the plan will reach $i$ when we insert it anywhere in $s$. Since
the other assignments are independent of $i$'s assignment, this
gives a lower bound on reach conditional on assigning $i$ to $s$.
Reinserting $i$ into an independent uniform slot can only decrease
the probability of surviving through $s$. The resulting probability
is within $\Delta$ of the corresponding one in the auxiliary instance.
Finally average over $s$. In the auxiliary instance, the probability
of reaching a slot exceeds the probability of surviving through it
by the probability of accepting there. Summed over all slots this
difference is at most one, which accounts for the term $1/N$.
Conditioning on the plan proves the same bounds for a mixture.
\end{proof}

\subsection{Estimating the scores of all policies}

Suppose the initial choice and the grouping satisfy the bounds above.
By \Cref{lem:slot-transfer}, for large $m$ the auxiliary instance has
$\E_{P'}[X^*]\le .006$ and a cap occurs with probability at most $.004$.
Write $q'_i=q_i(P',\pi)$ and let $\bar q'$ be the average reach
over slots. The scores of a plan $\pi$ are
\begin{equation}\label{eq:slot-scores}
              \E_{P'}[X_\tau]-C\E_{P'}[X^*],\qquad (q'_i-C)_{i\in J},\qquad \bar q'-C.
\end{equation}
The last score controls the reach of every label outside $J$ by
\Cref{lem:slot-transfer}. We want a single mixture of plans for
which every score is positive. We estimate these scores on the auxiliary
instance before computing the mixture.

Use $m$ fresh training rounds to estimate the distributions in $J$
and the pooled measure $\nu$ by their empirical counterparts. Form
the auxiliary instance with these estimates. If the estimated pooled
mass exceeds $N$ or if $|J|>2L/\tau_{\rm grp}$, use the cap-only plan.

\paragraph{Estimating all plans from the same observations.}
For each measure on $(0,1]$ take the supremum over $t\in[0,1]$ of
the absolute error in the mass of $(t,1]$. This also bounds the
error for $[t,1]$ at $t>0$ by taking left limits. Let $D$ be the
sum of these errors over $J$, plus the error of the pooled measure.
Conditional on the grouping,
\begin{equation}\label{eq:aux-fourth}
 \E[D^4]\le K_1\big(|J|^4+L^2+L\big)/m^2
\end{equation}
for an absolute $K_1$. To prove this, replace the expectations in
the centered sums of threshold indicators by an independent copy
of the sample. Jensen's inequality bounds the original fourth moment
by that of the differences. Swapping each observation with its copy
independently leaves the joint law unchanged, so we may multiply the
differences by independent random signs. The triangle inequality
in $L^4$ then reduces the bound to twice the norm of a single signed
sample. Conditional on the values, sort the positive ones in decreasing order.
Every signed threshold sum is a partial sum of the independent signs.
With $b$ positive observations the expected fourth power of the
maximal absolute partial sum is at most a constant times $b^2$ by
the martingale maximal inequality. For a single label $b\le m$.
For the pooled measure $\E[b^2]\le(mL)^2+mL$, by independence.
Divide the sums by $m$ and add their $L^4$ norms to obtain
\eqref{eq:aux-fourth}. Since $|J|\le2L^5$, Markov's inequality gives
$D\le L^{-2}$ except with probability $O(L^{28}/m^2)=O(1/m)$.
On this event the empirical pooled mass is below $N$.

The sum of the marginal tail errors in the auxiliary product is at
most $D$, since each of the $N$ slot errors is divided by $N$.
For any fixed plan, telescoping the rejection products bounds the
change of each reach by $D$. Integrating the analogous comparison
of maximum distribution functions bounds the change of $\E_{P'}[X^*]$ by $D$.
For a threshold $t$, the accepted mean equals $t$ times the acceptance
probability plus the integral of the strict tail above $t$. Its error
is at most the marginal tail error for either decision at a positive
tie. As continuation rewards are at most one, telescoping backward
updates bounds the reward change by $2D$. Hence every score and
every convex combination of scores changes by at most $3D$,
uniformly over the plans.

\subsection{Computing a mixture of orders and thresholds}

We use the same empirical distributions in every step of a
multiplicative weights algorithm. Its opponent puts weight on the
scores that have been smallest so far. Given these weights, we
compute one order and use backward induction to find its thresholds.
The only calls to the full-information algorithm are on finite
distributions built from the samples.

\begin{lemma}\label{lem:finite-heavy}
Under the hypotheses of \Cref{prop:sharp-reduce}, suppose $S\ge4$ or $d\ge d_{\rm s}/4$, the grouping satisfies
$|J|\le 2L^5$ and $\max_{i\notin J}p_i\le 2L^{-4}$, and
$D\le L^{-2}$. For all sufficiently large $m$, we can compute a
mixture of cap-compatible plans on the empirical auxiliary instance
whose transfer to the original labels satisfies
\[
       \E_P[X_\tau]-C\E_P[X^*]\ge c_*/L,\qquad q_i-C\ge c_*/L\quad(i\in[n])
\]
for a constant $c_*>0$ depending only on $d_{\rm s}$.
The computation and the support size of the auxiliary mixture are
polynomial in $n$ and $m$. For rational observations the bit cost is
polynomial also in their total encoding length. On every input the
algorithm produces a cap-compatible plan or mixture.
\end{lemma}

\begin{proof}
Write $\widehat P'$ for the empirical auxiliary product. In this
proof the values $V_i$ have distribution $\widehat P'$ jointly.
We abbreviate $S(\widehat P')$ to $\widehat S'$ and take all
probabilities and expectations under this product unless specified.
Use the cap-only plan if the empirical slot distribution is invalid,
if $|J|>2L^5$, or if the estimates fail any of the tests below.
\[
 \E_{\widehat P'}[X^*]\le .007,\qquad \Pr(\max_i V_i=1)\le .005,\qquad
 \sum_i\Pr(V_i>0)\le 2L .
\]
To evaluate the first two quantities, multiply the marginal
distribution functions at the sorted support values and integrate
the resulting step function or take its jump at one.
On the stated event the tests pass for large $m$. Indeed, the first
two quantities differ from those for the true auxiliary instance by
at most $D$ each, and the last differs by at most $D$ from the
original positive count. Integration of the tail errors also gives
$|\widehat S'-S|\le D$. Thus either $\widehat S'\ge3$ or one of the labels in $J$
has empirical mean at least $a=d_{\rm s}/8$. For the latter claim,
a label of original mean at least $d_{\rm s}/4$ has positive
probability at least that large, so it belongs to $J$.

\paragraph{One call with inspection bonuses.}
Set $\delta=1/(1000L^2)$ and $U=1/\delta$. For any subproblem
with independent offers $Z_i\in[0,1]$ and total bonus $B_c\le1/9$,
replace $Z_i$ by $U$ with probability $c_i/U$, independently across
labels. Write $Y$ for the resulting product and $M_Z,M_Y$ for the
two expected maxima. The union bound and its correction for pairs
give
\[
 M_Z+B_c-\delta(B_c M_Z+B_c^2/2)\le M_Y\le M_Z+B_c.
\]
Run \Cref{thm:finite-order} with accuracy parameter $\delta$ on
$Y$. Keep the returned order and recompute the optimal thresholds
for $Z$ with bonuses. At each continuation value $t\ge0$,
$\E[\max\{Y_i,t\}]\le c_i+\E[\max\{Z_i,t\}]$.
Monotonicity therefore compares the two values for this very order.
Its value with bonuses is at least
\[
 C(M_Z+B_c)+\frac1{8000}\sum_i a_i\E[Y_i]-6\delta ,
\]
where $a_i$ are the weights of \Cref{thm:finite-order} for $Y$.
Here $4\delta M_Y\le 4\delta(1+1/9)$ and the loss in replacing
$M_Y$ by $M_Z+B_c$ is at most $\delta$. The empty subproblem has
value zero and needs no call.

\paragraph{Responding to the weights.}
Use the scores in \eqref{eq:slot-scores} evaluated under $\widehat P'$, and
let $w$ be the weight on reward. If $w\le .9$, the cap-only plan
has weighted score at least
$(.995-C)(1-w)-.007Cw>.01$, since $C<.746$.
Otherwise divide all weights by $w$. Give each label in $J$ its
resulting reach weight as an inspection bonus, and divide the
resulting slot weight equally among the $N$ slots. The total bonus
is $B_c=(1-w)/w\le1/9$. The weighted score for an order with its
optimal thresholds is $w$ times the excess of its value with
bonuses over $C(\E_{\widehat P'}[X^*]+B_c)$. Every suffix has value at most
$\E_{\widehat P'}[X^*]+B_c<1$, so we can reject every zero and accept every one.

If $\widehat S'<3$, use one call with $Z=\mathbf V$.
To see why the extra term is bounded below, let $y=a/2$, $h=a/4$
and $I=\{i:\Pr(Y_i>y)\ge h\}$. A label of empirical mean at
least $a$ belongs to $I$, since its probability of exceeding $y$
before replacement is at least $a-y$. Also $\sum_i\E[Y_i]<4$.
The event that this label exceeds $y$ and all labels outside $I$
are at most $y$ has probability at least $h\exp(-8/y)$, by
independence and $1-p\ge\exp(-2p)$ for $0\le p\le1/2$.
On that event the winning label lies in $I$. If the winners in two
independent copies both belong to $I$, the better winner does too.
Thus $\sum_{i\in I}a_i\ge h^2\exp(-16/y)$ by the definition of
the weights. Each label in $I$ has mean at least $yh$, giving
\[
           \sum_i a_i\E[Y_i]\ge yh^3\exp(-16/y).
\]
This constant is independent of $m$. The response therefore has
weighted score bounded below by a positive constant for large $m$.

If $\widehat S'\ge3$, we first find a deterministic split into main and
reserve labels. For a split write $M_{\rm main}$ and $M_{\rm res}$
for the corresponding expected maxima, with empty maximum zero.
We choose the split to make
\[
       M_{\rm main}+B_{\rm main}+M_{\rm res}/4
         \ge \E_{\widehat P'}[X^*]+B_c+.15/L ,
\]
where $B_{\rm main}$ is the total bonus in the main set.
Indeed, reserve each label independently with probability $1/(2L)$.
The main set retains any fixed winner and each bonus with probability
$1-1/(2L)$. At level $t\ge0$ put
$z=\sum_i\Pr(V_i>t)/(2L)\le1$. The reserve maximum exceeds $t$
with probability at least $1-\exp(-z)\ge(1-\ee^{-1})z$.
Integration gives the claimed inequality in expectation, since
$((1-\ee^{-1})3/4-.007-1/9)/2>.15$.
Fix the labels one at a time, taking the choice with the larger
conditional expectation. To compute either conditional maximum,
use the product of $1-p_i(t)\alpha_i$ at each support level, where
$p_i(t)=\Pr(V_i>t)$ and $\alpha_i$ is the conditional probability
that label $i$ belongs to the set in question. For fixed labels
$\alpha_i$ is zero or one. The remaining assignments stay independent,
so these products give the exact conditional distribution functions.

Use the first call on the reserve without bonuses and let $r$ be the
exact value of its order. Use the second call on the main excesses
$(V_i-r)_+$ with the main bonuses. Concatenate the main order and
the reserve order, then recompute the thresholds under $\widehat P'$ with all
bonuses. Even ignoring the reserve bonuses, continuation after
the main set is worth $r$. Subtracting $r$ from the main continuation
values gives exactly the recursion on the excesses. The resulting
value is at least
\begin{align*}
 r+C(M_{\rm main}-r+B_{\rm main})-6\delta
 &\ge C(M_{\rm main}+B_{\rm main}+M_{\rm res}/4)-12\delta \\
 &\ge C(\E_{\widehat P'}[X^*]+B_c)+.15C/L-12\delta ,
\end{align*}
since $r\ge CM_{\rm res}-6\delta$ and $1-C\ge1/4$.
Thus in both cases the weighted score is at least $c_0/L$
for some $c_0>0$ independent of the weights and $m$.

\paragraph{A single mixture.}
There are $d_0=|J|+2$ scores. Use \Cref{lem:root-approx} to choose
a rational $C'\in[0,1]$ within $\delta$ of $C$. In the updates
replace $C$ by $C'$ in all scores. Each coordinate changes by at
most $\delta$ and stays in $[-1,1]$. Run \Cref{lem:mw} with step
$L^{-2}$ for $2d_0L^4$ rounds, using the response above each time.
The constant $C$ does not enter the computation of the response.
The uniform mixture of the returned plans has every empirical
score, measured again with $C$, at least
$c_0/L-2\delta-2L^{-2}$. Passing to the true auxiliary distributions
costs at most $3D$ per score. By \Cref{lem:slot-transfer}, passing
to the actual labels costs at most $(1+C)\Delta$ on reward and
$\Delta+1/N$ on any reach. All these losses are $o(1/L)$.
Choose a plan from the mixture and assign the grouped labels to
slots before observing any live value. Only the list of auxiliary
plans needs to be stored.

\paragraph{Arithmetic and bit lengths.}
The empirical supports have polynomial total size, even with all
$N$ copies of the slot distribution. All marginal masses have common
denominator $W=mN$. For rational observations take $Q_0$ to be the
product of the denominators of the observed values, and let
$p=|J|+N$. The bit length of $Q_0$ is at most the total input length
plus one. The empirical maximum, the expected reward of any fixed
threshold plan and all its reaches can be computed by sorting,
multiplying rejection probabilities and summing the expected accepted
values times the corresponding reaches. Their denominators divide
$Q_0W^p$, since each term uses at most one probability factor per
label. With $q$ the denominator of $C'$, all update scores thus
have common denominator $D_0=qNQ_0W^p$, independent of the round.

In real arithmetic use the unnormalized factors $1-s_j/L^2$
directly. For the bit bound, start with integer weights one
and implement an update on score
$s_j$ by multiplying its weight by the positive integer
$L^2D_0-D_0s_j$. The common factor cancels on normalization.
The bit length of each weight grows by at most
$O(1+\log(L^2D_0))$ per round. If the reward weight before
normalization is the integer $w_0$, the bonuses have common
denominator $Nw_0$. Each conditional split calculation uses products
with at most $p$ factors of denominator dividing $2LW$.
The reserve value has denominator dividing $Q_0W^p$, so the excesses
in the second call have a common denominator dividing $Q_0W^p$ too.
The replacement probabilities have denominator dividing $UNw_0$.
These bounds give polynomial input length for both calls.
Only their orders are used. Exact backward induction on the original
empirical distributions with bonuses uses a common denominator
dividing $Q_0 Nw_0 W^p$, and all comparisons at ties are exact.
The number of updates is polynomial, and no step requests additional
observations.
\end{proof}

\begin{proof}[Proof of \Cref{prop:sharp-reduce}]
Use the initial test on the empirical means. In the small-mean
branch use \Cref{lem:finite-small} and the independent cap-only
choice above. In the other branch use \Cref{lem:finite-heavy}.
Conditional on a correct initial test, the fresh samples of the
chosen branch have their original distribution. The small-mean
branch gives a common positive margin of order $1/n$, up to
$O(1/m)$. The other branch gives a margin of order $1/L$ on the
event of successful grouping and estimation. All exceptional
events together have probability $O(1/m)$ and cost at most this
much in each guarantee, since the scores lie in $[-1,1]$.
This proves \eqref{eq:simul} after decreasing $\rho$ and increasing
$K$. For the finitely many smaller block sizes the cap-only policy
suffices. All choices of order precede the online observations.
\end{proof}
\section{Recovering unbounded rewards}\label{sec:lift}

We now return to the original offers. Following the reward and
reach approach of Cristi and Ziliotto~\cite{CZ2024}, we will cap
large offers during training and accept every offer that reaches
the cap during play. To apply \Cref{prop:sharp-reduce} we also need
the expected number of positive offers to be at most $2\log(em)$.
We first show that discarding the smallest observations achieves
this bound at an expected cost of at most $\E_P[X^*]/(m+1)$,
where the expectation refers to the original values.

\begin{proof}[Proof of \Cref{thm:upper}]
Attach to
each draw an independent uniform tag, and compare tagged draws in
lexicographic order. Take the smallest of the tagged maxima of $m$
training rounds as a cutoff $T_0$. In each subsequent round and
during play use
\[
               Y_i=V_i\1_{\{(V_i,U_i)>T_0\}},
\]
with fresh tags $U_i$. Given $T_0$, the new values are independent.
The population rank $W_0$ of $T_0$ in the law of the tagged maximum
has the $\operatorname{Beta}(1,m)$ distribution. Indeed that law has
no point masses, including at ties of the numerical maximum where
we take the largest tag. Its probability rank is uniform, and $W_0$
is the minimum of $m$ independent such ranks.

Write $M_Y$ for the conditional mean of $\max_i Y_i$. We discard the
maximum on a bottom fraction $W_0$ of the distribution, whose conditional
mean is no larger than the overall mean. Also, the probability that
all $Y_i$ vanish is at least $W_0$. Independence therefore gives
\[
 \E[M_Y]\ge\left(1-\frac1{m+1}\right) \E_P[X^*],\qquad
 \sum_i\Pr(Y_i>0\mid T_0)\le-\log W_0 .
\]
The last quantity is at most $2\log(em)$ except with probability
at most $m(em)^{-2}$.

\paragraph{Choosing the scale.}
Use $m$ fresh rounds of $Y$. Let $B_{\rm cap}$ be the
$\lceil .002m\rceil$-th largest of their numerical maxima.
Except with probability $O(1/m)$, a fresh maximum satisfies
\[
 \Pr(\max_i Y_i>B_{\rm cap})\le .003,\qquad
 \Pr(\max_i Y_i\ge B_{\rm cap})\ge .001 .
\]
To see this, break ties of the sample maxima by independent
uniform tags. The number of ranks in the top fraction $p$ has
mean $mp$ and variance at most $mp$. For $p=.003$ and $p=.001$,
Chebyshev's inequality puts these counts on the respective sides
of $\lceil .002m\rceil$ except with probability $O(1/m)$.
Dropping the tags gives the strict and weak inequalities above.
Hereafter condition
on the two blocks used to determine $T_0$ and $B_{\rm cap}$, and
suppose these probability bounds and the positive-count bound hold.

If $B_{\rm cap}=0$, take the first positive $Y_i$ in any order. Every
variable is reached with probability at least $.997$, giving expected
reward at least $.997M_Y$. Otherwise set $H=1000B_{\rm cap}$ and use
\Cref{prop:sharp-reduce} with $\mu_{\min}=10^{-6}$ on the normalized values
$Z_i=\min\{Y_i,H\}/H$. Indeed, for $M_Z=\E[\max_i Z_i]$,
\[
 \mu_{\min}\le M_Z\le .001+.003<.005,\qquad
 \Pr(\max_i Z_i=1)\le .003,\qquad H\le 10^6 M_Y .
\]
The learner trains on fresh normalized draws and receives the original
value of the accepted variable.

\paragraph{Collecting the excess.}
Put $e_i=\E[(Y_i-H)_+]$ and $E_H=\sum_i e_i$. The reach probabilities
$q_i$ here average over all the remaining training and online randomness.
Since every reached cap is accepted, the excess collected has expectation
$\sum_i q_i e_i$. Moreover
\[
 M_Y\le HM_Z+E_H,\qquad .997 E_H\le M_Y .
\]
For the second inequality keep only the outcomes on which exactly one
value exceeds $H$. Each individual excess survives this restriction
with probability at least $.997$ independently of its own value, and
the resulting events are disjoint.

Denote the conditional expected original reward by $\overline R$.
With $s_{n,m}=\min\{1/n,1/\log(em)\}$, \eqref{eq:simul} gives
\begin{align*}
 \overline R
 &\ge C(HM_Z+E_H)+\rho s_{n,m}(H+E_H)-\frac{K}{m}(H+E_H)\\
 &\ge \left(C+\rho s_{n,m}-\frac{K'}m\right)M_Y .
\end{align*}
Use $M_Y\le H+E_H\le(10^6+1/.997)M_Y$ for the two error terms
separately. Decreasing $\rho$ if needed covers $B_{\rm cap}=0$ as
well. The bounds on the two sample cutoffs fail with probability
$O(1/m)$. Since $M_Y\le \E_P[X^*]$ for every cutoff and the reward
is nonnegative, these events cost at most $O(\E_P[X^*]/m)$
in expectation. Averaging over the two blocks gives
\begin{equation}\label{eq:outer-result}
              \E_P[X_\tau]\ge \left(C+\rho s_{n,m}-K''/m\right)\E_P[X^*].
\end{equation}
\paragraph{Finite randomness and the hard budget.}
All tags used for the bottom cutoff or a comparison with it can be
drawn before play. There are at most $R_0=O(nm)$ tags, including
one per live value. Couple each tag to its first $b$ binary digits.
Unless two tags share a cell, all comparisons of tagged values
agree, including comparisons at atoms. The collision probability
is at most $R_0^2 2^{-b}$. The event depends only on private bits,
so the expected maximum on this event, counted with its probability,
is at most $R_0^2 2^{-b}\E_P[X^*]$. Choose $2^b\ge mR_0^2$
and break any remaining ties by index.

The finite mixture and slot assignments in \Cref{lem:finite-heavy}
and the cap-only coin in \Cref{sec:sharp-margin} require only
polynomially many draws from finite lists of polynomial length.
If their number and support sizes are bounded by $P_0$, round
each sampling uniform down to a grid with at least $mP_0^2$ dyadic
cells. For any given list, only cells containing cumulative probability
boundaries can change the selected index. Conditional on all training
and online values, at the first disagreement the two algorithms
still use the same list. A union bound thus gives probability at
most $1/m$ for any disagreement, uniformly in these values.
Multiplying by the realized maximum and integrating gives an
additional loss at most $\E_P[X^*]/m$. The error for the
small-mean policy was already charged on the bounded scale in
\Cref{lem:finite-small}. Every version accepts each reached cap,
so the excess calculation remains valid.

\enlargethispage{1.7\baselineskip}
The two cutoffs, the bounded learner and the final schedule use
at most $Dm$ samples per distribution for an absolute integer $D$.
The computations outside the bounded learner consist of sorting,
comparisons, scaling and sampling from the finite lists just described.
With rational observations these operations have polynomial bit cost.
For a prescribed budget $k\ge2D$ use $m=\lfloor k/D\rfloor$.
Then $m\ge k/(2D)$ and $1+\log m\le1+\log k$. Substitute these
bounds into \eqref{eq:outer-result}. For $k<2D$, accepting the first
positive value suffices after increasing the error constant.
\end{proof}
\FloatBarrier
\clearpage
\part{The lower bound}\label{part:lower}
\section{The sample lower bound}\label{sec:sharp-linear-lower}

Even if the learner knows that the offers are i.i.d., it must learn
when to stop. Whatever order it chooses from the training data, the
next offer has the same law as every other unseen offer. We construct
two possible laws for which the learner often faces the same decision
but the optimal actions differ. The construction uses only the
Hill--Kertz equation \eqref{eq:sl-root} for $C$.

\begin{theorem}[Two i.i.d.\ instances]\label{thm:sl-lower}
There are universal constants $c,K>0$ such that, for all integers
$k\ge 1$ and $n\ge K(k+1)$, there are two distributions on
$[0,K(k+1)]$ with the following property. Every learner with a hard
budget of $k$ samples per distribution has expected competitive ratio
at most $C-c/(k+1)$ on at least one of the two i.i.d.\ instances of
size $n$. The learner may request its training samples adaptively.
\end{theorem}

Consider a position at which the two optimal continuation values are
$t_0<t_1$. If the current offer satisfies $t_0<x<t_1$, the optimal
rule accepts it only in the first instance. A learner with the same
observations and random seed must take the same action in both.
As illustrated in the right panel of \Cref{fig:decisions}, the resulting
loss, summed over the two instances, is at least
$\min\{x-t_0,t_1-x\}$. Its integral over $x\in[t_0,t_1]$ is the area
of the shaded triangle, $(t_1-t_0)^2/4$.

We arrange for the thresholds to differ by order $\theta$ at a
constant fraction of the positions. At each such position the offer
has density at least a constant times $1/n$ between the thresholds.
If the learner reaches each of these
positions with a constant probability on histories common to both
instances, the triangles give a total expected regret of order
$\theta^2$. Taking $\theta$ proportional to $1/\sqrt{k+1}$ ensures
enough overlap even after the learner has seen its training samples.
We also show that stopping too early already incurs the required regret.

This regret measures the loss relative to the best stopping rule.
The learner can lose the entire excess of that rule's reward over
$C$ times the expected maximum and still attain ratio $C$. To make
the excess smaller than the regret, we start with a family that
attains equality in a continuous stopping problem and change its
scale by a factor $1+\theta$. A direct rescaling would make the
two laws easy to distinguish. We therefore modify the scaled law
near the endpoints of the original support. The key estimate is
that changing the law on two intervals of width $O(a)$ costs only
$O(a\theta^2)$ in excess reward, while the threshold separation
on the interior remains at least a constant times $\theta$
independently of small $a$.

\subsection{Changing the scale on an interior interval}

We specify the distribution of the maximum first. Later, taking the
$n$th root of its distribution function will give the law of one
ordinary offer. Define
\[
 w(y)=1-C+Cy(1-\log y),\qquad
 x(y)=C\int_0^y\frac{dz}{w(z)^2},\qquad V=x(1),
\]
with the continuous convention at zero. Let $G$ be the inverse of
$x$ on $[0,V]$, extended by one above $V$. Put
\[
 N=-\log G,\qquad
 g(t)=1+\int_t^\infty N(s)\,ds,\qquad
 M=\int_0^\infty(1-G(s))\,ds .
\]
Here $N$ is defined on the positive half-line. Since $1-C\le w\le1$,
the derivative $G'$ is bounded above and away from zero on $(0,V)$.
In particular $G(t)\asymp t$ there, $N\in L^1\cap L^2$, and
$\sup_{0<t<V}t|N'(t)|<\infty$.

We work in backward time, so $u$ denotes the fraction of observations
remaining. Let $v(0)=0$ and $v'=g(v)$. The function $g$ represents
the expected increase in the continuation value per unit of time.
The constant term in $g$ accounts for a rare offer whose contribution
to the expected maximum tends to one. We will obtain this contribution
by adding an atom at a high value in the finite construction. The
optimal value $V$ and the limiting expected maximum $M+1$ satisfy
\begin{equation}\label{eq:sl-anchor}
 v(1)=V,\qquad CG'(t)=\frac{1}{g(t)^2}\quad(0<t<V),\qquad
 V=C(M+1).
\end{equation}
Indeed $g(x(y))$ and $1/w(y)$ both equal one at $y=1$ and both
have derivative $C\log y/w(y)^2$. Hence the time for $v$ to reach
$V$ is $\int_0^Vdt/g(t)=C\int_0^1dy/w(y)=1$ by \eqref{eq:sl-root}.
The formula for $G'$ follows by inverting $x'(y)=C/w(y)^2$.
For the last identity, change variables from $t$ to $y=G(t)$ to obtain
\[
 V-CM=C\int_0^1\frac{1-C+Cy}{w(y)^2}\,dy
      =C\left[\frac{y}{w(y)}\right]_0^1=C .
\]

Multiplying all values by $\lambda=1+\theta$ preserves the ratio
in \eqref{eq:sl-anchor} and multiplies every threshold by $\lambda$.
The scaled functions are $N_{[\lambda]}(t)=N(t/\lambda)$,
$G_{[\lambda]}(t)=G(t/\lambda)$, and
\[
 g_{[\lambda]}(t)=\lambda+\int_t^\infty N_{[\lambda]}(s)\,ds
                  =\lambda g(t/\lambda).
\]
The scaled maximum exceeds $V$ with probability $1-G(V/\lambda)$,
which is of order $\theta$ since $G'$ is bounded above and away
from zero. A single such observation would reveal the scale.
With $k$ independent training maxima, the probability of seeing
none is $G(V/\lambda)^k$, which tends to zero when
$\theta$ is of order $1/\sqrt{k}$.

We keep the original law near both endpoints and use the scaled law
throughout the interior. Fix $0<a<V/16$ and choose a smooth function
$\chi$ with values in
$[0,1]$, supported on $[a,V-a]$ and equal to one on $[2a,V-2a]$.
Define
\begin{equation}\label{eq:sl-splice}
 \begin{aligned}
 N_0&=N, & b_0&=1,\\
 N_1&=N+\chi(N_{[\lambda]}-N), & b_1&=\lambda .
 \end{aligned}
\end{equation}
In \eqref{eq:sl-splice} the subscripts $j=0,1$ distinguish the two experiments.
Write
\[
 G_j=e^{-N_j},\qquad M_j=\int_0^\infty(1-G_j(s))\,ds,\qquad
 g_j(t)=b_j+\int_t^\infty N_j(s)\,ds .
\]
Let $v_j$ solve $v_j'=g_j(v_j)$ with $v_j(0)=0$. Its initial stopping value is $v_j(1)$.
In particular $v_0=v$. Constants with a subscript $a$ may depend on
the chosen cutoff and its smooth function. Other constants in the
following estimates are uniform in small $a$.

\begin{lemma}[Cost of matching the endpoints]\label{lem:sl-interior}
For each fixed $a$ and sufficiently small $\theta>0$, $G_1$ is a
continuous distribution function on $[0,V]$, and
\begin{align}
 \sup_{0\le u\le1}|v_1(u)-\lambda v(u)|&\le K_1 a\theta,
        \label{eq:sl-threshold}\\
 v_1(1)-C(M_1+b_1)&\le K_2 a\theta^2 .
        \label{eq:sl-gap}
\end{align}
\end{lemma}
\begin{proof}
On $[a,V-a]$ the function $N$ is smooth with derivative bounded
away from zero. For fixed $a$, the difference $N_1-N$ has $C^1$
norm $O_a(\theta)$ there, so $N_1'<0$ for sufficiently small
$\theta$. Elsewhere $N_1=N$, which gives the required endpoint limits.

To compare the modified law with exact rescaling, put $T=\lambda V$
and $D=N_1-N_{[\lambda]}$. Since $t|N'(t)|$ is bounded and $N$ is
continuous at $V$, for every $t>0$ we have
\[
 |D(t)|\le |N(t)-N(t/\lambda)|
 \le K\int_{t/\lambda}^t\frac{ds}{s}=K\log\lambda\le K\theta .
\]
The difference vanishes
outside $[0,2a]\cup[V-2a,T]$. Taking $\theta V\le a$ gives
$\|g_1-g_{[\lambda]}\|_\infty=O(a\theta)$.
For example, whenever $v_1>\lambda v$, monotonicity of $g_1$ gives
$v_1'-(\lambda v)'\le g_1(\lambda v)-g_{[\lambda]}(\lambda v)$.
The same argument with the solutions interchanged bounds the rate
of increase of $|v_1-\lambda v|$ by the uniform generator error.
The two solutions start at zero, so integration proves
\eqref{eq:sl-threshold}.

To obtain the extra factor of $\theta$ in \eqref{eq:sl-gap}, compare
the change in the optimal value with the change in the prophet's
payoff. The function $r\mapsto\int_0^r dt/g_1(t)$ is convex, has
value one at $v_1(1)$, and has derivative $1/\lambda$ at $T$.
Its tangent inequality at $T$ and convexity of the reciprocal give
\begin{align*}
 v_1(1)-T
 &\le \lambda\int_0^T
       \left(\frac1{g_{[\lambda]}(t)}-\frac1{g_1(t)}\right)dt\\
 &\le \lambda\int_0^T
       \frac{g_1(t)-g_{[\lambda]}(t)}{g_{[\lambda]}(t)^2}\,dt
  = C\int_0^T G_{[\lambda]}(s)D(s)\,ds .
\end{align*}
For the equality, substitute $g_1(t)-g_{[\lambda]}(t)=\int_t^T D(s)\,ds$,
exchange the integrals, and use
$\lambda/g_{[\lambda]}^2=CG_{[\lambda]}'$ from \eqref{eq:sl-anchor}.
On the other hand,
\[
 M_1-\lambda M=\int_0^T G_{[\lambda]}(s)(1-e^{-D(s)})\,ds .
\]
The terms linear in $D$ cancel. Since $T=C(\lambda M+b_1)$,
\[
 v_1(1)-C(M_1+b_1)
 \le C\int_0^T G_{[\lambda]}(s)
       \big(e^{-D(s)}-1+D(s)\big)\,ds
 \le K_2 a\theta^2 .
\]
Indeed $e^{-D}-1+D=O(\theta^2)$ on a set of length at most $5a$
and vanishes elsewhere. The cancellation is what allows us to
choose $a$ small compared with the constant in the regret bound.
\end{proof}

\subsection{Two finite i.i.d.\ instances}

We now realize the two curves using $n$ independent offers. In
experiment $j\in\{0,1\}$, draw an ordinary
offer $X$ with distribution function $G_j^{1/n}$. Equivalently,
draw $U$ uniformly on $[0,1]$ and set $X=G_j^{-1}(U^n)$.
The maximum of $n$ independent ordinary offers then has distribution
function exactly $G_j$. To realize the constant $b_j$ in $g_j$,
fix a common high value $H>V+2$ and independently replace $X$ by
$H$ with probability $p_j=b_j/(nH)$. The atom contributes
$Hp_j=b_j/n$ to the mean of each offer. Write $Y$ for the resulting
offer and $P_j$ for its law.
All training samples and online offers in experiment $j$ are
independent draws from $P_j$.

Let $\widetilde M_j$ be the expected maximum of $n$ draws from $P_j$,
and let $z_{j,m}$ be the optimal expected reward with $m$ draws left.
We measure the information in a single draw by the squared Hellinger
distance. For laws $P,Q$ with densities $p,q$ relative to a common
dominating measure, we use the convention
$d_{\rm H}^2(P,Q)=\int(\sqrt p-\sqrt q)^2$.

\begin{lemma}[Finite approximation and statistical distance]\label{lem:sl-finite}
For both $j=0,1$,
\begin{align}
 M_j+b_j-\frac{M_j b_j+b_j^2/2}{H}
 &\le\widetilde M_j\le M_j+b_j,\label{eq:sl-prophet}\\
 \max_{0\le m\le n}|z_{j,m}-v_j(m/n)|
 &\le K_3(1/n+1/H).\label{eq:sl-euler}
\end{align}
Moreover, $d_{\rm H}^2(P_0,P_1)\le K_a\theta^2/n$.
The densities of both laws on $[V/8,3V/4]$ are at least $c_0/n$
for a constant $c_0>0$ independent of small $a$.
\end{lemma}
\begin{proof}
Let $p=1-(1-p_j)^n$ denote the probability of at least one high
offer. The union bound and its correction for pairs give
$b_j/H-b_j^2/(2H^2)\le p\le b_j/H$. Since the replacement coins
are independent of the ordinary draws,
$\widetilde M_j=(1-p)M_j+pH$, which proves \eqref{eq:sl-prophet}.

The Bellman recursion is $z_{j,0}=0$ and
$z_{j,m+1}=T_{j,n}(z_{j,m})$, where $T_{j,n}(t)=\E_j[\max\{Y,t\}]$.
To compare one Bellman step with the continuous evolution, condition
on the replacement coin and integrate the ordinary tail. For
$0\le t\le V+2$ this gives
\[
 T_{j,n}(t)=t+\frac{b_j}{n}+
       \int_t^\infty(1-e^{-N_j(s)/n})\,ds-p_j\E_j[\max\{X,t\}].
\]
The inequality $0\le u-(1-e^{-u})\le u^2/2$ for $u\ge0$ and the
bound $\max(X,t)\le V+2$ yield
\[
 0\le t+\frac{g_j(t)}{n}-T_{j,n}(t)
 \le \frac1{2n^2}\int_0^\infty N_j(s)^2\,ds+\frac{2(V+2)}{nH}.
\]
The integral is bounded uniformly since $N_j\le N_{[\lambda]}$
and $\int_0^\infty N_{[\lambda]}^2=\lambda\int_0^\infty N^2$.
By \eqref{eq:sl-threshold} the continuous paths stay below $V+2$
for small $\theta$. Starting at $v_j(m/n)$, the difference between
the Euler increment and the true increment over the next $1/n$ units
of time is nonnegative and at most
\[
 \frac{g_j(v_j(m/n))-g_j(v_j((m+1)/n))}{n},
\]
because $g_j(v_j(u))$ decreases with $u$. Summing over $m$ cancels
the intermediate terms, leaving at most $g_j(0)/n$. Each Bellman
step is $1$-Lipschitz, so an error made at one step can grow only
by the errors of the subsequent steps. The preceding bound and the
sum of the $n$ one-step approximation errors prove \eqref{eq:sl-euler}.

It remains to bound the information in the observations. The densities
of the ordinary laws on $(0,V)$ are
$f_{j,n}=(-N_j')e^{-N_j/n}/n$. They agree outside $[a,V-a]$.
On this compact interval each is at least $c_a/n$ and their
difference is $O_a(\theta/n)$ by the $C^1$ estimate in
\Cref{lem:sl-interior}. Hence
\[
 \int_0^V(\sqrt{f_{0,n}}-\sqrt{f_{1,n}})^2
 =\int_a^{V-a}\frac{(f_{0,n}-f_{1,n})^2}
                      {(\sqrt{f_{0,n}}+\sqrt{f_{1,n}})^2}
 =O_a(\theta^2/n).
\]
Let $A=\int_0^V\sqrt{f_{0,n}f_{1,n}}$ be the Hellinger affinity of
the ordinary laws, so their squared Hellinger distance is $2(1-A)$.
After adding the atom at $H$, the affinity becomes
$A\sqrt{(1-p_0)(1-p_1)}+\sqrt{p_0p_1}$. Using $A\le1$ shows that the
increase in squared Hellinger distance is at most
\[
 (\sqrt{p_1}-\sqrt{p_0})^2+
 (\sqrt{1-p_1}-\sqrt{1-p_0})^2=O(\theta^2/(nH)),
\]
because $p_1=(1+\theta)p_0$. Finally $\chi=1$ on $[V/8,3V/4]$.
On this interval the two ordinary densities come from $N$ and
$N_{[\lambda]}$, whose negative derivatives are bounded away from
zero uniformly for small $\theta$. Multiplication by $1-p_j$
preserves a lower bound of the claimed order.
\end{proof}

\subsection{The cost of a decision shared by both instances}

Fix a learner with reward $X_\tau$. We will bound its regret
$B_j=z_{j,n}-\E_j[X_\tau]$ by comparing the histories it sees in the two
experiments. Generate $k$ full training rounds in advance. When the
learner requests a sample from a variable, give it the next unused
entry for that variable. This simulates adaptive requests because
each unused entry is independent of the past, and the hard budget
ensures that the array always suffices.

Let $\mathcal T_j$ be the joint law of this array, the $n$ online
values and the learner's independent random seed in experiment $j$.
The seed fixes all random choices, including those made later in the
online phase. Conditional on the seed and the array, the online
values in the chosen order remain independent draws from $P_j$.
We claim that the total variation distance between the two laws satisfies
\begin{equation}\label{eq:sl-information}
 d_{\rm TV}(\mathcal T_0,\mathcal T_1)
 \le d_{\rm H}(\mathcal T_0,\mathcal T_1)
 \le \sqrt{n(k+1)}\,d_{\rm H}(P_0,P_1)
 \le K'_a\theta\sqrt{k+1}.
\end{equation}
For the first inequality, write
$|p-q|=|\sqrt p-\sqrt q|(\sqrt p+\sqrt q)$ and apply Cauchy--Schwarz
to $\tfrac12\int|p-q|$, using $\int(\sqrt p+\sqrt q)^2\le4$.
For the second, the affinity of independent draws is the product of
their affinities. Thus the joint affinity equals
$(1-d_{\rm H}^2(P_0,P_1)/2)^{n(k+1)}$, as the seed has the same
law in both experiments. Now use $1-(1-x)^m\le mx$ for $0\le x\le1$.
The final bound follows from \Cref{lem:sl-finite}.

\begin{lemma}[Regret on overlapping histories]\label{lem:sl-regret}
There are constants $\rho,c_1,c_2>0$ independent of $a$ such that,
for sufficiently small $a$ and then sufficiently small $\theta>0$,
if $1/n+1/H\le c_1\theta$ and
$d_{\rm TV}(\mathcal T_0,\mathcal T_1)\le\rho/4$, then
\begin{equation}\label{eq:sl-regret}
                         (B_0+B_1)/2\ge c_2\theta^2 .
\end{equation}
\end{lemma}
\begin{proof}
At a position with $m$ later offers, the optimal threshold is
$t_j=z_{j,m}$. Consider the positions with $V/4\le v(m/n)\le V/2$.
Since $v$ is continuous and strictly increasing, there are at least
$c_3 n$ such positions for all sufficiently large $n$, for some
$c_3>0$. At each of them,
\[
 t_1-t_0\ge \theta V/4-K_1a\theta-2K_3(1/n+1/H)
\]
by \eqref{eq:sl-threshold} and \eqref{eq:sl-euler}. Taking $a$ and
$c_1$ sufficiently small gives $t_1-t_0\ge \theta V/8$ and
$[t_0,t_1]\subset[V/8,3V/4]$ for small $\theta$.

To account for regret, let $I_m$ indicate that the learner reaches
the offer with $m$ further offers to come, and let $A_m$ indicate
acceptance there. Write $Y_m$ for the value at this position. We
complete any voluntary halt without selection by rejecting the
remaining offers, so $I_{n-1}=1$ and $I_{m-1}=I_m-A_m$ for $m\ge1$.
The loss from the decision at this position is
\[
 I_m\max\{Y_m,z_{j,m}\}-A_mY_m-(I_m-A_m)z_{j,m}.
\]
It equals $|Y_m-z_{j,m}|$ on a wrong decision and zero otherwise.
Since $I_m$ is independent of $Y_m$, the first term has expectation
$\E_j[I_m]z_{j,m+1}$. On summing over $m$, this cancels the
continuation term at the preceding position. The boundary terms are
$z_{j,n}$ and $z_{j,0}=0$, and the selected values sum to $X_\tau$.
Thus the expected sum of losses is exactly $B_j$.

The learner might avoid these decisions by accepting an earlier offer.
In experiment zero, however, with probability at least
$\rho=G(V/16)/2>0$ every offer before a given tested position is
at most $V/16$. Indeed the probability that even the maximum of all
$n$ offers is at most $V/16$ is $(1-p_0)^nG(V/16)$, and
$(1-p_0)^n\ge 1-1/H\ge 1/2$.
Any acceptance before the tested position on this event costs at
least $V/16$, since earlier optimal thresholds are no smaller than
$t_0$. If $B_0\ge\rho V/32$, \eqref{eq:sl-regret} follows by reducing
$c_2$. Otherwise the probability of accepting early on this event is
at most $16B_0/V<\rho/2$. The learner therefore reaches each tested
position with probability at least $\rho/2$ in experiment zero.

Fix one such position. Its history includes the training array,
the seed, and all preceding online values in the chosen order.
Generate these values even on paths that have stopped. The two history
laws differ in total variation by at most $\rho/4$, since a history
is a function of the data in \eqref{eq:sl-information}. Take the
pointwise minimum of their densities relative to their sum to form
a common measure. This removes at most $\rho/4$ of the mass from
the first law. Whether the learner reaches the position is determined
by the history, so the common measure gives mass at least $\rho/4$
to histories on which it does.

At one of these histories, consider the two possible losses in the
right panel of \Cref{fig:decisions}. For $t_0\le x\le t_1$, the
learner gives up $t_1-x$ in experiment one if it accepts $x$.
If it rejects, it gives up $x-t_0$ in experiment zero. Since the
current offer is independent of the history, we can integrate the
smaller loss against the density lower bound from \Cref{lem:sl-finite}.
The contribution of this position to $B_0+B_1$ is therefore at least
\[
 \frac{\rho c_0}{4n}\int_{t_0}^{t_1}\min\{x-t_0,t_1-x\}\,dx
       =\frac{\rho c_0}{16n}(t_1-t_0)^2 .
\]
Summing over the $c_3n$ positions gives \eqref{eq:sl-regret}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:sl-lower}]
By \eqref{eq:sl-anchor}, \eqref{eq:sl-gap}, \eqref{eq:sl-prophet}
and \eqref{eq:sl-euler}, both finite instances satisfy
\[
 z_{j,n}-C\widetilde M_j
       \le K_2 a\theta^2+K_4(1/n+1/H)
\]
for an absolute $K_4$. Choose $a$ small enough for
\Cref{lem:sl-regret} and $K_2a\le c_2/4$. Now set
$\theta=\alpha/\sqrt{k+1}$ with $\alpha>0$ small enough for the
construction and for $K'_a\alpha\le\rho/4$ in
\eqref{eq:sl-information}. Finally set $H=A/\theta^2$ and take any
$n\ge A/\theta^2$, with $A$ a sufficiently large absolute constant.
Then $1/n+1/H\le c_1\theta$ and $K_4(1/n+1/H)\le c_2\theta^2/4$.
All choices are independent of the learner.

Subtracting the full-information gaps from \eqref{eq:sl-regret}
yields
\[
 \frac12\sum_{j=0}^1\big(C\widetilde M_j-\E_j[X_\tau]\big)
       \ge c_2\theta^2/2 .
\]
Since $\widetilde M_j\le V+2$, on at least one instance the expected
ratio is at most $C-c_2\alpha^2/(2(V+2)(k+1))$. Taking
$K=A/\alpha^2$ proves the theorem.
\end{proof}
\section{Matching the two bounds}\label{sec:completion}

\begin{proof}[Proof of \Cref{thm:main,thm:horizon}]
Let $k$ be a sufficient hard budget at horizon $n$. We may assume
$k\ge1$, since \Cref{thm:sl-lower} with one sample already excludes
smaller budgets for sufficiently large $n$ and small $\eps$.
By that theorem, either $n<K(k+1)$ or $\eps\ge c/(k+1)$.
In the first case $k\ge n/(2K)$, and in the second case
$k\ge c/(2\eps)$. This proves the lower bound in
\Cref{thm:horizon}, including $\eps=0$, and taking the supremum
over $n$ gives the lower bound in \Cref{thm:main}.

For $\eps>0$, \Cref{thm:upper} gives the desired ratio with
$k=\lceil A/\eps\rceil$ samples per distribution. Choose a fixed
integer $D>2A/\rho$. For large $n$, the choice $k=Dn$ gives
$1+\log k\le n$ and hence ratio at least $\cfo+\rho/(2n)$.
Use the cheaper budget, including $Dn$ at zero error. One can
compare the two budgets before rounding by testing $Dn\eps\le A$.
Rounding by counting up to the selected budget takes linear time
in that budget. The running-time bounds follow from \Cref{thm:upper}.

Fixing the training data and private randomness at a realization
with at least the average reward gives a full-information policy.
Thus $C_{\mathrm{FO},n}\ge\cfo+\rho/(2n)$ for large $n$.
For the converse take experiment zero of \Cref{lem:sl-finite}
with $H=n$. By \eqref{eq:sl-anchor}, \eqref{eq:sl-euler} and
\eqref{eq:sl-prophet}, its optimal value is at most $V+O(1/n)$
and its expected maximum is at least $V/C-O(1/n)$. Since $V>0$,
the ratio is at most $\cfo+O(1/n)$.
\end{proof}
\clearpage
\part*{Discussion and formalization}
\addcontentsline{toc}{part}{Discussion and formalization}
\vspace{-\baselineskip}
\section{Discussion}\label{sec:discussion}
The construction of the order allows the learner to use a sample
even when it contains too little information to estimate the
distribution accurately. For example, consider a variable that takes
a positive value only once in a million draws. Almost every small
training set consists of zeros. In \eqref{eq:sharp-rho}, a rare
positive draw changes the distribution of the inspection time by a
bounded amount. Averaging over that draw gives exactly the small
adjustment needed for this variable. The argument uses the fact that
the objective itself averages over training.

We have used the same benchmark $\cfo$ at every horizon.
How many samples are necessary and sufficient for the stronger
target $C_{\mathrm{FO},n}-\eps$? The margin of order $1/n$ that pays
for the learner's error at the universal benchmark may be needed in
full to reach the horizon-specific benchmark.
\section{Formalization}\label{sec:formalization}
The \href{https://github.com/GO-EPFL/free-order-prophet-sample-complexity}{GitHub repository}
contains our Lean~4 formalization and a
\href{https://github.com/GO-EPFL/free-order-prophet-sample-complexity/blob/main/docs/Formalization.md}{guide to the proofs}.
Using mathlib, we prove that $\cfo$ equals the i.i.d.\ prophet constant
and verify the sample bounds in \Cref{thm:main,thm:horizon}, including
the $\Theta(n)$ budget at zero error for all sufficiently large $n$.

The formal model gives the learner $k$ training samples per distribution.
The learner chooses the inspection order using only these samples and
private randomness. The lower bound uses the same pair of i.i.d.\
instances against every learner at a given admissible horizon and budget.
It also applies to learners that request their samples adaptively.

Lean checks the numerical inequalities used in the full-information
argument by verifying the subdivisions and the bounds on each region
with integer arithmetic. The interval verifier in the repository provides
a separate check of the estimates in \Cref{app:interval}.
For the running-time and bit-complexity analysis, see
\Cref{sec:implementation,sec:sharp-margin,sec:lift} and
\Cref{app:finite-order}.
\section*{Declaration of AI use}
\phantomsection
\label{sec:ai}
We used GPT models and Codex to develop the learning algorithm and
the proofs of the sample bounds, including the construction of the
inspection order and the two distributions used in the lower bound.
They also helped us draft and revise the manuscript and prepare the
figures. We used Codex to implement and check the Lean formalization
and to verify the numerical estimates. We take responsibility for
the correctness of this work.
\clearpage
\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\part*{The full-information guarantee}
\addcontentsline{toc}{part}{The full-information guarantee}
\section{A full-information inequality with slack}\label{app:allocation}

The rule of Peng and Tang~\cite{PT22,PT26} independently assigns
each variable either a time in $[0,1]$ or no inspection. To prove
\Cref{thm:reserve}, we choose the time
distributions so that the rule earns $\g\,\E_P[X^*]$ and omits
each label $i$ with probability at least $a_i/2000$. We can then
inspect one omitted variable at the end if the rule has taken
nothing. The extra reward from this last inspection gives the
second term in \eqref{eq:external}.

We first derive a criterion for choosing the time distributions
simultaneously. A convex separation argument reduces the criterion
to an inequality for each variable separately. The last two appendices
prove this inequality using the polynomial certificate in the repository.

Throughout the appendices write $\g=C$, $\beta=1/\g$ and
$\alpha=\beta-1$. Using the moments
$I_m=\int_0^1[1-y(1-\log y)]^m\dd y$ in \Cref{sec:sharp-clock},
the finite rational comparisons
\[
 \sum_{m=0}^{30}(.744)^{m+1}I_m+\frac{(.744)^{32}}{1-.744}<1,
 \qquad \sum_{m=0}^{12}(.746)^{m+1}I_m>1
\]
give $.744<\g<.746$ by geometric expansion of the defining integral.
In particular $.34<\alpha<.35$.

\subsection{From an allocation to a stopping rule}

Call an instance \emph{regular} if $n\ge2$ and each variable has a
strictly positive piecewise constant density on $[0,1]$ with finitely
many pieces. We start with regular instances, so the maximum has a
unique winning label almost surely. Given $V_i$, let $U_i$ be the
conditional probability that some other variable exceeds it.
Writing $F_j$ for the distribution function of $V_j$, set
\[
 U_i=1-\prod_{j\ne i}F_j(V_i),\qquad
 A_i(y)=\E[(y-U_i)_+],\qquad \mu_i=A_i(1).
\]
Here $\mu_i=\E[(1-U_i)]$ denotes the probability that $i$ wins, so
$\sum_i\mu_i=1$. A rule that accepts $i$ when $U_i\le y$ uses a
threshold on its value, since $U_i$ decreases with $V_i$. The
probability of meeting this threshold is $A_i'(y)=\Pr(U_i\le y)$.
It increases continuously and strictly from zero to one. Consequently
$A_i$ has a continuous inverse on $[0,\mu_i]$.

Divide a unit interval of time among the labels, giving each label
total time equal to its winning probability. An \emph{allocation}
specifies the cumulative time $B_i(t)$ assigned to $i$ by time $t$.
The functions $B_i$ are nondecreasing, start at zero, end at $\mu_i$
and satisfy $\sum_i B_i(t)=t$. They are therefore $1$-Lipschitz.
Charge time at the increasing rate $\pi(t)=1/(\beta-t)$. The
cumulative cost and the threshold on the losing probability are
\[
 g_i(t)=\int_0^t\pi(s)\dd B_i(s),\qquad
 \theta_i(t)=A_i^{-1}(B_i(t)).
\]
We will use $\pi(t)\ee^{-g_i(t)}\dd\theta_i(t)$ as the law of the
inspection time for $i$. Its total mass, called the \emph{load}, is
\begin{equation}\label{eq:load}
             \ell_i=\int_0^1\pi(t)\ee^{-g_i(t)}\dd\theta_i(t).
\end{equation}
Here and below integrals against monotone functions use their
Stieltjes measures. The allocation is feasible for the arrival rule
precisely when every load is at most one.

\begin{lemma}[Arrival rule]\label{lem:arrival}
If $\ell_i\le1$ for every $i$, there is a rule with expected reward
$\g\,\E_P[X^*]$. The rule schedules each label independently with
probability $\ell_i$ and takes nothing with probability $1-\g$.
\end{lemma}
\begin{proof}
Before seeing any values, draw each label's inspection time
independently according to the measure in \eqref{eq:load}, leaving
it unscheduled with probability $1-\ell_i$. Inspect the scheduled
variables in increasing time order, taking the first one with
$U_i\le\theta_i(t)$ at its assigned time $t$. Append the unscheduled
labels and reject them. The scheduled times have no ties almost
surely because the thresholds are continuous.

Call a scheduled variable qualifying if it passes its threshold,
whether or not the rule reaches it. Since
$\dd B_i=A_i'(\theta_i)\dd\theta_i$, the probability that label
$i$ has no qualifying arrival by time $t$ is
\[
 1-\int_0^t A_i'(\theta_i(s))\pi(s)\ee^{-g_i(s)}\dd\theta_i(s)
   =1-\int_0^t\ee^{-g_i(s)}\dd g_i(s)=\ee^{-g_i(t)}.
\]
By independence, the probability that the rule is still searching at
$t$ is $\exp(-\sum_i g_i(t))=\exp(-\int_0^t\pi(s)\dd s)=1-\g t$.
For label $i$ to be selected at $t$, only the other labels must have
failed to qualify before $t$. This event has probability
$(1-\g t)\ee^{g_i(t)}$. Multiplying by the time measure cancels
the exponential, and the price satisfies $\pi(t)(1-\g t)=\g$.
Hence
\[
 \Pr(\text{select }i\mid V_i)
 =\int_{\theta_i(t)\ge U_i}\pi(t)(1-\g t)\dd\theta_i(t)
 =\g(1-U_i).
\]
Since $1-U_i$ is the conditional probability that $i$ wins, multiplying
by $V_i$, taking expectations and summing gives $\g\,\E_P[X^*]$.
The probability of taking nothing is the survival at time one.
\end{proof}

\subsection{Allocating time subject to cost bounds}

We next bound the probability of scheduling each label. Fix one
label and suppress its index. Define its \emph{prefix cost} $k(b)$
as the cost of the first $b$ units of time assigned to it.
Thus $k(B(t))=g(t)$. This is well defined since $g$ is constant
on every interval where $B$ is constant. We have $k(0)=0$ and
the slopes of $k$ lie between $\g$ and $1/\alpha$. To express the
load in terms of $k$, define for $0<b\le\mu$
\[
 V(b)=1-A^{-1}(b),\qquad
 \psi(b)=-V'(b)=\frac{1}{A'(A^{-1}(b))}.
\]
Set $V(0)=1$. The function $\psi$ decreases to one. Its integral is
one, as follows by integrating the derivative of $A^{-1}$ away from
zero and using continuity at zero. Let $\nu$ have Stieltjes measure
$-\dd\psi$ on $(0,\mu)$ and a unit atom at $\mu$, so that
$\nu([b,\mu])=\psi(b)$. For any nondecreasing Lipschitz function
$k$ vanishing at zero, define
\begin{equation}\label{eq:nu}
 \LB(k)=\int_0^\mu\psi(b)\ee^{-k(b)}\dd k(b)
       =\int_{(0,\mu]}(1-\ee^{-k(b)})\dd\nu(b).
\end{equation}
The first integral equals the load in \eqref{eq:load} for the prefix
cost of an allocation. Indeed, $\dd\theta=\psi(B)\dd B$ and
$\dd g=\pi\dd B$, and mapping $t$ to $B(t)$ sends $\dd g$ to $\dd k$.
One may first restrict to $B>\varepsilon$ and then let $\varepsilon$
decrease to zero. For the second integral use the tail formula for
$\psi$ and interchange nonnegative integrals. This expression shows
why prefix bounds suffice. If $k(b)\le K(b)$ at every $b$, then
$\LB(k)\le\LB(K)$.

We can now choose an upper bound $K_i$ for each label separately,
provided the bounds permit a common allocation. The following
criterion compares the total budget for any collection of prefixes
with the cost of the cheapest time interval of the same length.

\begin{lemma}[Simultaneous bounds on prefix costs]\label{lem:cuts}
Let $K_i:[0,\mu_i]\to\mathbb R$ be nondecreasing, convex and
Lipschitz, with $K_i(0)=0$. There is an allocation with $k_i\le K_i$
for all $i$ if and only if
\begin{equation}\label{eq:cuts}
           \sum_i K_i(b_i)\ge\int_0^{\sum_i b_i}\pi(t)\dd t
                \qquad(0\le b_i\le\mu_i).
\end{equation}
\end{lemma}
\begin{proof}
To see necessity, retain only the first $b_i$ units assigned to
each label $i$. Their combined density at any time is at most one.
Since the price increases, the cheapest way to use this much time
is to fill the interval from zero to $\sum_i b_i$.

For sufficiency we first enforce the cost bounds at $m$ equally
spaced points for each label. Split label $i$ into $m$ tasks of
mass $\mu_i/m$. Give task $j$ of this label the budget
$K_i(j\mu_i/m)-K_i((j-1)\mu_i/m)$. Write $b_e,d_e$ for the mass
and budget of a task $e$. For every subset $D$ of tasks,
\[
                \sum_{e\in D}d_e\ge
                \int_0^{\sum_{e\in D}b_e}\pi(t)\dd t .
\]
Indeed, among tasks of the same label the earliest tasks have the
smallest budgets by convexity. Replacing the tasks of each label
in $D$ by the same number of its first tasks leaves the total mass
unchanged and can only decrease the total budget. The inequality
then follows from \eqref{eq:cuts}.

Each permutation of the tasks partitions $[0,1]$ into consecutive
intervals of lengths $b_e$. Let $z_e$ be the integral of the price
on the interval of task $e$. We claim that some distribution over
permutations makes the expected cost of every task at most its budget.
Otherwise the convex hull of the cost vectors is disjoint from
$\{z:z_e\le d_e\ \forall e\}$. Since the hull is compact, strict
separation gives weights $w_e$ such that $\sum_e w_e z_e>\sum_e w_e d_e$
for every permutation. The weights must be nonnegative, since the
budget set is unbounded in each negative coordinate direction.

To contradict this separation, order the tasks by nonincreasing
weight and number them $1,\ldots,N$ in this order. Each prefix
occupies an initial interval of time. Thus the subset inequality
gives $\sum_{e=1}^j(z_e-d_e)\le0$ for every $j$. Setting $w_{N+1}=0$,
summation by parts yields
\[
 \sum_{e=1}^N w_e(z_e-d_e)
   =\sum_{j=1}^N(w_j-w_{j+1})\sum_{e=1}^j(z_e-d_e)\le0.
\]

Under the distribution just obtained, give label $i$ density at
time $t$ equal to the probability that one of its tasks occupies $t$.
Integrating gives an allocation $B_i^{(m)}$. The first $j$ tasks of
label $i$ contribute mass $j\mu_i/m$ at expected cost at most
$K_i(j\mu_i/m)$. Taking the earliest mass of that size in the
averaged allocation can only decrease the cost, since $\pi$ is
increasing. Thus $k_i^{(m)}\le K_i$ at every mesh point.

The Lipschitz constants of $k_i^{(m)}$ and $K_i$ are bounded
independently of $m$, so the maximum violation between mesh points
tends to zero. The $B_i^{(m)}$ are $1$-Lipschitz. Along a common
subsequence they converge uniformly to an allocation $B_i$.
Integration by parts against $\pi$ gives uniform convergence of the
costs $g_i^{(m)}$ as well. Taking limits gives
$g_i(t)\le K_i(B_i(t))$ for every $i,t$, as required.
\end{proof}

\subsection{The rank of the winning value}

To choose the cost bounds, we use the distribution of the maximum
to put all variables on the same scale. For $0<x<1$ let
$r=-\log\prod_i F_i(x)$ be the negative logarithm of the probability
that the maximum is at most $x$. The contribution of label $i$ to
this rank is $h_i(r)=-\log F_i(x)$.
As $x$ decreases from one to zero, $r$ increases from zero to infinity.
Each $h_i$ is locally absolutely continuous with $h_i(0)=0$,
$\sum_i h_i(r)=r$ and derivative $\lambda_i=h_i'$ strictly between
zero and one almost everywhere. These facts follow by differentiating
on each interval of constant positive densities. For every $i$ both
$h_i$ and $r-h_i$ tend to infinity. We associate with rank $r$
a total allocation $F(r)$ and its price $H(r)$, and split the price
into $M(r)$ and $\tau F(r)$ as follows.
\begin{equation}\label{eq:common}
 \begin{gathered}
 v=\ee^{-r},\qquad F(r)=1-(1+r)v,\qquad H(r)=\pi(F(r)),\\
 \tau=3/8,\qquad M=H-\tau F,\qquad D=M'=rv(H^2-\tau).
 \end{gathered}
\end{equation}
Here $F$ and $M$ denote functions of the rank. Since $F'=rv$ and
$H'=rvH^2$ with $H^2>\tau$, both $H$ and $M$ increase. The change of variables
$y=\ee^{-r}$ in the defining equation for $\g$, followed by
integration by parts, gives
\begin{equation}\label{eq:pricemean}
 \int_0^\infty vH\dd r=1=\g+\int_0^\infty rv^2H^2\dd r,
 \qquad \int_0^\infty vF\dd r=\frac14 .
\end{equation}
In particular $\int_0^\infty vM\dd r=1-\tau/4$.

Fix a label $i$ and abbreviate $h=h_i$, $\lambda=h'$. At value
$x$ the conditional probability of losing is $y(r)=1-v\ee^h$.
The threshold $U_i\le y(r)$ is equivalent to $V_i\ge x$, an event
of probability $1-F_i(x)$. We write $p(r)$ for this probability
and $b(r)$ for the amount of time assigned to $i$ when its threshold
reaches $y(r)$. In terms of $h$ these quantities satisfy
\begin{equation}\label{eq:native}
 \begin{gathered}
 p(r)=A'(y(r))=1-\ee^{-h},\qquad
 b(r)=A(y(r))=G(r)-v j(h),\\
 G(r)=\int_0^r\ee^{-t}h(t)\dd t,\qquad j(h)=\ee^h-1-h .
 \end{gathered}
\end{equation}
The two expressions for $b$ agree at zero and both have derivative
$v(\ee^h-1)(1-\lambda)$. Since $y(r)\to1$ and $vj(h)\to0$,
both $b$ and $G$ increase strictly to $\mu$. Differentiating
$\psi(b(r))=1/p(r)$ shows that in the rank coordinate the measure
$\nu$ away from its atom at $\mu$ is
\begin{equation}\label{eq:nur}
                  \frac{\ee^{-h}\lambda}{p^2}\dd r .
\end{equation}

We next express the weights $a_i$ in \eqref{eq:external} in these
same coordinates. Let $X^*=\max_i V_i$, let $I^*$ be its winning
label and put $U=\prod_i F_i(X^*)$. The continuity of the maximum
distribution makes $U$ uniform. The probability that $i$ wins with
value in $\dd x$ is $\prod_{j\ne i}F_j(x)\dd F_i(x)$. Reversing
the direction of integration and using
$\dd F_i(x)/F_i(x)=-\dd h_i(r)$ gives the joint density
$v\lambda_i(r)$ of $-\log U$ and $I^*=i$. Suppressing the index
again, set
\begin{equation}\label{eq:coords}
 \begin{gathered}
 a=2\E[U\1_{\{I^*=i\}}]
   =2\int_0^\infty v^2\lambda\dd r
   =4\int_0^\infty v^2h\dd r,\\
 W=G/a,\qquad w=W'=vh/a,\qquad
 Y=\min(W,1),\qquad \iota=\1_{\{W<1\}} .
 \end{gathered}
\end{equation}
The last integral for $a$ follows by parts, and $a>0$. Summing over
labels and integrating the definition of $G$ gives
\begin{equation}\label{eq:mean}
 \sum_i G_i(r)=F(r),\qquad \sum_i a_i=1,\qquad
 \int_0^\infty vW\dd r=\int_0^\infty vw\dd r=\frac14 .
\end{equation}

\subsection{Choosing the prefix costs}

By \eqref{eq:mean} there are two ways to split $F(r)$ among the
labels. We can give label $i$ its contribution $G_i(r)$ or the
fixed share $a_iF(r)$. We take a weighted average at each rank,
choosing the weight $\tau/H(r)^2$ so that the second term receives
constant weight $\tau$ when we integrate against $\dd H=H^2\dd F$.
Use the resulting numbers $m_i(r)$ to define the prefix bounds
\begin{equation}\label{eq:marker}
 \begin{aligned}
 m_i(r)&=G_i(r)+\frac{\tau}{H(r)^2}\big(a_i F(r)-G_i(r)\big),\\
 K_{*,i}(b)&=\g b+\int_0^\infty (b-m_i(r))_+\dd H(r).
 \end{aligned}
\end{equation}
The coefficient lies in $(0,1)$ since $H\ge\g$. Thus $m_i\ge0$
and $K_{*,i}$ vanishes at zero. Each $K_{*,i}$ is convex and
nondecreasing with slopes at most $\g+H(\infty)-H(0)=1/\alpha$.
The $m_i$ themselves need not increase with $r$, since we use them
only to bound costs. What matters for \Cref{lem:cuts} is the identity
$\sum_i m_i(r)=F(r)$. Indeed, with $b_\Sigma=\sum_i b_i$, the sum
of the positive parts is at least $(b_\Sigma-F(r))_+$, giving
\[
 \sum_i K_{*,i}(b_i)
   \ge \g b_\Sigma+\int_0^1(b_\Sigma-u)_+\dd\pi(u)
   =\int_0^{b_\Sigma}\pi(u)\dd u .
\]
By \Cref{lem:cuts}, a single allocation satisfies all these cost bounds.

For the one-variable estimate we also need a differentiable upper
bound on $K_*$. Convexity of the positive part lets us take the
weighted average after applying it to the two terms. Using
$\dd H=H^2\dd F$ and $\dd M=\dd H-\tau\dd F$ gives
\begin{equation}\label{eq:K}
 K_*(b)\le K(b)=\g b+\int_0^\infty(b-G(r))_+\dd M(r)
                     +\tau\int_0^1(b-au)_+\dd u .
\end{equation}
Writing $P(r)=K'(G(r))$ and $\sigma(r)=\ee^{-K(G(r))}$ gives
\begin{equation}\label{eq:P}
         P=M+\tau Y,\qquad P'=D+\tau\iota w,\qquad
         \sigma'=-awP\sigma .
\end{equation}
For the first identity use that $G$ is strictly increasing and
$M(0)=\g$. The other derivatives hold almost everywhere. The
certificate uses the difference $K-K_*$ as well as $K$ itself.

\subsection{Reserving a final inspection}

It remains to explain how a bound on each load improves the expected
reward. We use the bound $\LB(K_{*,i})\le1-a_i/2000$ stated in
\Cref{prop:one} below.
\begin{proof}[Proof of \Cref{thm:reserve} assuming \Cref{prop:one}]
For a regular instance the allocation just constructed has
$\ell_i\le\LB(K_{*,i})\le1-a_i/2000$ by \eqref{eq:nu}.
Draw the schedule of \Cref{lem:arrival}. Whenever label $i$ is
unscheduled, mark it with probability $a_i/[2000(1-\ell_i)]$,
using independent coins. Thus its unconditional marking probability
is $a_i/2000$. If exactly one label is marked, inspect it immediately
after the scheduled labels and take it if reached. Append and reject
all remaining unscheduled variables. These choices precede all
online observations.

Marking $i$ leaves all other labels' schedules and values independent
of that event. The probability that none of them qualifies is at least
$1-\g$, the probability that no label qualifies in the original
rule. The probability of any other mark is at most
$\sum_{j\ne i}a_j/2000\le1/2000$. Subtracting this probability
gives an extra chance of taking $i$, independent of its value, of at least
\[
          \frac{a_i}{2000}\left(1-\g-\frac1{2000}\right)
                            \ge\frac{a_i}{8000}.
\]
The extra selections occur only when the original rule takes
nothing. Adding their rewards to the guarantee in \Cref{lem:arrival}
proves \eqref{eq:external}. For $n=1$, taking the only value gives
the claim with $a_1=1$.

For arbitrary laws we pass to the limit in \eqref{eq:external}.
For each fixed $n$, truncate every value at $m$, replace it by a
uniform draw in its cell of a mesh of width $1/m$, and with probability
$m^{-3}$ replace the result by a uniform draw on $[0,m]$. Use
independent randomness for each variable. The resulting variables
$V_i^{(m)}$ have strictly positive piecewise constant densities and
\[
 \sum_i\E[|V_i^{(m)}-V_i|]
 \le \sum_i\E[(V_i-m)_+]+n/m+n/m^2\longrightarrow0.
\]
Scaling by $1/m$ lets us apply the regular case. The same error bound
controls the expected maximum and the optimal stopping value.
For the latter, replacing one distribution changes its backward
update by at most $\E[|V_i^{(m)}-V_i|]$ uniformly in the continuation.
All earlier updates are $1$-Lipschitz, so the bound after summing
over labels holds for every order.

The joint laws of $(\mathbf V^{(m)},I_m^*,U_m)$ are tight. Pass to a weak
limit $(\mathbf V,I^*,U)$, where $U$ is still uniform. The condition that
$I^*$ is a maximizing index is closed, so it holds almost surely
in the limit, with any ties resolved by the limiting coupling.
The bounded continuous functions $2U\1_{\{I^*=i\}}$ on the
product with the discrete set of labels give convergence of each
weight. Taking limits in the regular inequality proves the claim.
\end{proof}

It remains to bound the load of one variable. In this statement
$\LB$ uses the variable's measure $\nu$ from \eqref{eq:nu} and
$K_*$ is the function in \eqref{eq:marker}.
\begin{proposition}[Individual load bound]\label{prop:one}
For every variable in a regular instance,
\[
                         \LB(K_*)\le 1-\frac{a}{2000}.
\]
\end{proposition}
\section{Bounding the arrival probability of one variable}
\label{app:load}

The load bound in \Cref{prop:one} must hold for an entire function
$h$, the rank profile of one variable. A finite list of test
distributions would leave other profiles unchecked. Instead we
bound the contribution at each rank by the derivative of a potential
plus terms whose integrals we know. The derivative is affine in
$h'$, so it will suffice to check two inequalities at each feasible
state. \Cref{app:interval} verifies those inequalities on a finite
cover of the state space.

Suppress the label of the variable. We use the rank notation of
\Cref{app:allocation}. Subscripts on functions, as in $v_s=\ee^{-s}$,
indicate evaluation at another rank. In particular
\[
 v=\ee^{-r},\quad h'=\lambda,\quad p=1-\ee^{-h},\quad
 W=G/a,\quad w=vh/a,\quad Y=\min\{W,1\},\quad
 \iota=\1_{\{W<1\}} .
\]
For $r>0$ write
\[
 \phi(h)=\frac{\ee^h-1-h}{h^2},\quad L=h\phi(h),\quad
 R=r-h,\quad z=\ee^{-R},\quad d=\frac{b(r)}a=W-wL.
\]
We want to estimate the cost at the true threshold, whose area
is $b(r)$. Formula \eqref{eq:P} gives a simple derivative for the
upper bound $K$ at a different area, $G(r)$. Replacing $K_*$ by
$K$ and evaluating the derivative at $G(r)$ each introduce an error.
We retain a lower bound on the savings from undoing each replacement.

\subsection{The effect of averaging the two allocations}

By \eqref{eq:nu}, the increase in load from replacing $K_*$ by $K$
is the integral of $\ee^{-K_*}-\ee^{-K}$ against a positive measure.
We need a lower bound on this increase. For each fixed $r$ define
$J=J(r)$ by the following disjoint cases. If $d<F(R)$, let
$\ell_0=F(R)-d$ and $t_i=i/5$. Set
\begin{equation}\label{eq:left}
\begin{split}
 m_i&=\big(\pi(d+t_i\ell_0)^2-\tau\big)\frac{d}{R(1-z)},\\
 J&=\ell_0^2\sum_{i=0}^4\int_{t_i}^{t_{i+1}}
            \min\{\tau t,m_i(1-t)\}\dd t .
\end{split}
\end{equation}
If $d>F(r)$, set
\begin{equation}\label{eq:right}
 m_+=\frac{(H^2-\tau)w}{v(1+r)},\qquad
 J=\frac{\tau m_+}{2(\tau+m_+)}\big(\min\{1,d\}-F(r)\big)^2.
\end{equation}
In the remaining case set $J=0$.

\begin{lemma}\label{lem:save}
At the threshold of rank $r$, $K(b(r))-K_*(b(r))\ge aJ(r)$.
Consequently
\begin{equation}\label{eq:save}
 \frac{\LB(K)-\LB(K_*)}{a}
 \ge\int_0^\infty \frac{\lambda\ee^{-h-adP}}{p^2}J\dd r .
\end{equation}
\end{lemma}
\begin{proof}
In the cost integrals of \eqref{eq:K} and \eqref{eq:marker}, change variables to $u=F(s)$ so that
$\dd H_s=H_s^2\dd u$. The difference of their integrands divided
by $a$ is the difference between the weighted sum of two positive
parts and the positive part of their weighted sum. It is zero
unless $d$ lies between $W_s$ and $u$. In that interval it equals
\[
 \min\big\{\tau|u-d|,(H_s^2-\tau)|W_s-d|\big\}.
\]
We bound its integral on an interval where the signs are known.

For $s\le R$, integration by parts in \eqref{eq:native} yields
\[
 ad=\int_0^r(v_t-z\ee^{-h(t)})\lambda(t)\dd t
 \ge\int_0^s(v_t-z)\lambda(t)\dd t
 \ge\frac{1-z}{1-v_s}\,G(s).
\]
The first integrand is nonnegative since $t-h(t)$ is nondecreasing.
For the last step, $G(s)=\int_0^s(v_t-v_s)\lambda(t)\dd t$ and
$(v_t-z)(1-v_s)\ge(v_t-v_s)(1-z)$ for $t\le s$.
Therefore, on $d\le u\le F(R)$,
\[
 d-W_s\ge d\,\frac{v_s-z}{1-z}
          \ge \frac{d}{R(1-z)}(F(R)-u).
\]
The last inequality integrates $t v_t\le Rv_t$ from $s$ to $R$.
Substitute $u=d+\ell_0t$ and use the left endpoint price on each
of the five intervals. This gives \eqref{eq:left}.

For $s\ge r$ the inequality $h(t)\ge h(r)$ for $t\ge r$ gives
\[
 W_s-d\ge W_s-W\ge w(1-v_s/v)
             \ge \frac{w}{v(1+r)}(u-F(r)).
\]
The last step follows from $F(s)-F(r)\le(1+r)(v-v_s)$.
On $F(r)\le u\le\min\{d,1\}$ the integrand is thus bounded
below by the minimum of two affine functions, one rising from zero
with slope $m_+$ and the other falling to zero with slope $-\tau$.
Their integral is \eqref{eq:right}.

Finally $K(b(r))\le b(r)K'(G(r))=adP$ by convexity and $b(r)\le G(r)$.
It follows that $\ee^{-K_*(b(r))}-\ee^{-K(b(r))}\ge aJ\ee^{-adP}$.
Use \eqref{eq:nur} and retain just the nonnegative integral over
finite ranks.
\end{proof}

\subsection{The change of threshold}

Let $V(b)=1-A^{-1}(b)$ as in the preceding appendix and let
$\sigma(r)=\ee^{-K(G(r))}$. Since $A$ is convex,
\[
 A(1-v)\ge b(r)+pv(\ee^h-1)\ge b(r)+v(\ee^h-1-h)=G(r),
\]
where the second inequality uses $h+\ee^{-h}\ge1$. Thus
$V(G(r))\ge v$. To evaluate the difference, put
$s_1=b^{-1}(G(r))\ge r$. Between $r$ and $s_1$ the derivative
of $y-b$ is $v(1-\lambda)$, since $b'=p y'$.
Integrating and using $b(s_1)-b(r)=v(\ee^h-1-h)$ gives
\begin{equation}\label{eq:lag}
 V(G(r))-v=vh-\xi(r),\qquad
 \xi(r)=\int_r^{b^{-1}(G(r))}v_s(1-\lambda(s))\dd s.
\end{equation}
In particular $0\le\xi\le vh$. Define
\begin{equation}\label{eq:Delta}
\begin{split}
 Q&=\pos{D+\tau\iota w-P^2vh},\qquad s=r-\log(1+L),\\
 \Delta&=\frac1h\pos{M(r)-M(s)+\tau\iota wL-P^2v(\ee^h-1-h)} .
\end{split}
\end{equation}
Here $0\le s\le r$ because $1+L=(\ee^h-1)/h\le\ee^h$ and $h\le r$.
The quantity $Q$ bounds the positive part of the rate of change
of $\sigma P$ after division by $\sigma$. We use $\Delta$ to remove
the contribution of the interval of ranks in \eqref{eq:lag}.

\begin{lemma}\label{lem:delay}
The correction in \eqref{eq:lag} satisfies
\[
 \int_0^\infty \xi\sigma Q\dd r
 \ge a\int_0^\infty w(1-\lambda)\sigma\Delta\dd r .
\]
\end{lemma}
\begin{proof}
Reverse the order of integration on the left. At rank $r$ the
coefficient of $v_r(1-\lambda(r))$ is
$\int_{t}^r\sigma(u)Q(u)\dd u$ with $t=G^{-1}(b(r))$.
As $G(r)-G(t)=vhL\le h(v_t-v)$ we have $t\le s$.
Since $\sigma$ decreases and $P$ increases, the integral is at least
\[
 \sigma(r)\pos{P(r)-P(t)-P(r)^2(G(r)-G(t))}.
\]
Indeed $Q=[P'-P^2G']_+$ almost everywhere.
Now $P=M+\tau Y$, $M(t)\le M(s)$, and $Y(r)-Y(t)\ge\iota wL$
since $W(t)=d$. Thus the coefficient is at least
$\sigma(r)h\Delta(r)$. Use $vh=aw$.
\end{proof}

\subsection{Reduction to two pointwise inequalities}
The following expression bounds the remaining average price from below.
Set
\begin{equation}\label{eq:T}
\begin{split}
 T_M(r)&=\int_r^\infty v_sM_s\dd s,\qquad \delta=\min\{w,1-Y\},\\
 T&=T_M+\tau v\left(Y+\delta-\frac{\delta^2}{2w}\right),
 \qquad Z=Q-PT .
\end{split}
\end{equation}
Indeed $W_s\ge W+w(1-v_s/v)$ for $s\ge r$. Integrating
$\min\{1,Y+wx\}$ over $0\le x\le1$ gives the parentheses in
\eqref{eq:T}, so $\int_r^\infty v_sP_s\dd s\ge T$.
Define
\begin{equation}\label{eq:f}
\begin{split}
 f_0&=\sigma(Z-\Delta)-(1-\iota)\tau v/a,\\
 f_1&=\sigma Z-(1-\iota)\tau v/a-\frac{\ee^{-h-adP}J}{wp^2}.
\end{split}
\end{equation}
\begin{lemma}\label{lem:master}
For every regular profile,
\begin{equation}\label{eq:master}
 \frac{\LB(K_*)-1}{a}
 \le\int_0^\infty w\big((1-\lambda)f_0+\lambda f_1\big)\dd r .
\end{equation}
\end{lemma}
\begin{proof}
In the area integral for $\LB(K)$, integrate $-V'$ by parts
and use $V(0)=1$, $V(\mu)=0$ and $K'(0)=\g$.
Under the change of variable $b=G(r)$ the result is
$\g+\int V(G)(\sigma P)'\dd r$. The integration by parts holds
first off zero and then by continuity, since $\sigma,P$ have bounded
variation. Separate the contribution of $v$ and integrate it by
parts once more. By \eqref{eq:lag},
\begin{align*}
 \LB(K)
 &=\int v\sigma P\dd r+
      \int (V(G)-v)\sigma(P'-P^2G')\dd r\\
 &\le\int vP\dd r-\int vP(1-\sigma)\dd r
                +a\int w\sigma Q\dd r-\int\xi\sigma Q\dd r .
\end{align*}
Integrals without bounds here run from zero to infinity. From
\eqref{eq:pricemean} and \eqref{eq:mean},
$\int vP=1-\tau\int v(W-1)_+=1-\tau\int v(1-\iota)w$,
the last equality by parts. Also $-\sigma'=awP\sigma$, hence
\[
 \int vP(1-\sigma)\dd r
 =a\int wP\sigma\left(\int_r^\infty v_s P_s\dd s\right)\dd r
 \ge a\int wP\sigma T\dd r .
\]
Use \eqref{eq:save} and \Cref{lem:delay}, then divide by $a$. All positive
terms are integrable for fixed $a$ since $h\le r$ and $P$ is
bounded. The two subtracted terms are controlled by their
respective nonnegative integrals.
\end{proof}

The integrand in \Cref{lem:master} is affine in the local slope
$\lambda\in[0,1]$. We add the derivative of a potential with zero
boundary terms and check only the two endpoint slopes. To state the
test use the coordinates
\[
 X=\frac{6v}{1+6v},\quad u=\frac h{1+h},\quad l=\frac w{1+w},
 \quad g=(w+Y-1)_+,\quad \rho=g/w,\quad e=vY/w .
\]
Here $X,u,l,g$ are local scalar coordinates. For polynomials
$\mathcal B(X,Y,u,l)$, $\mathcal A(X,Y)$ and $q(Y)$ put
\begin{equation}\label{eq:potential}
 \mathcal U=w\mathcal B+XY\mathcal A-q(Y)g^2/h .
\end{equation}
In \eqref{eq:potential}, $w=vh/a$ and $XY$ vanish at both ends for fixed $a$,
and $g^2/h\le v^2h/a^2$. Thus both endpoint limits of
$\mathcal U$ are zero. The potential is locally absolutely continuous
across $W=1$. Use $w'=w(\lambda/h-1)$, $Y'=\iota w$ and
$X'=-X(1-X)$. Differentiation gives
$\mathcal U'/w=D_0+\lambda D_1/h$ with
\begin{align}
 D_0={}&-\mathcal B-X(1-X)\mathcal B_X-l(1-l)\mathcal B_l
                +\iota w\mathcal B_Y \notag\\
       &-6e(1-X)^2(\mathcal A+X\mathcal A_X)
                +\iota X(\mathcal A+Y\mathcal A_Y)\notag\\
       &-\iota q'(Y)g^2/h+2(1-\iota)q(Y)v/a,\label{eq:D0}\\
 D_1={}&\mathcal B+l(1-l)\mathcal B_l+u(1-u)\mathcal B_u
                -q(Y)(v/a)\rho(2-\rho).\label{eq:D1}
\end{align}
For instance, on $g>0$ the derivative of $g$ is
$w\lambda/h-(1-\iota)w$ and $(1-\iota)g=(1-\iota)w$.
These two identities give the terms involving $q$.
For a number $\eta$ and a polynomial $S$ nonnegative on $[0,1]$, define
\begin{equation}\label{eq:res}
\begin{split}
 R_0&=f_0+\eta v+D_0-\iota S(Y),\\
 R_1&=h(f_1+\eta v+D_0-\iota S(Y))+D_1,\qquad
 b_{\rm net}=\eta/4-\int_0^1S(y)\dd y .
\end{split}
\end{equation}
Multiplying $R_1$ by $\lambda/h$ and $R_0$ by $1-\lambda$
shows that $R_0,R_1\le0$ imply
\begin{equation}\label{eq:diff}
 w[(1-\lambda)f_0+\lambda f_1]\le
        S(Y)Y'-\eta vw-\mathcal U'.
\end{equation}
On integrating over the positive half-line the right side is
at most $-b_{\rm net}$ because $\int vw=1/4$ and $Y\le1$.

\begin{lemma}[Polynomial certificate]\label{lem:cert}
For $0<a\le 1/500$ the polynomials in \Cref{app:interval} give
$b_{\rm net}>10^{-3}$, $R_0,R_1\le0$ on $W<1$, and the integral of
the positive violation of \eqref{eq:diff} on $W\ge1$ is below $10^{-4}$.
For each of the fifteen intervals with consecutive endpoints
\[
 \frac1{1000}(2,6,12,20,30,42,55,69,85,106,140,200,300,480,720,1000)
\]
the corresponding polynomials in the published coefficient tables
give $R_0,R_1\le0$ on every reachable state for $0<r\le24$.
For each such interval $0\le\eta<10$ and $b_{\rm net}$ exceeds the
allowance in \eqref{eq:tail} by more than $1/2000$.
\end{lemma}

\begin{proof}[Proof of \Cref{prop:one} from \Cref{lem:cert}]
For small weights integrate \eqref{eq:diff} and add $10^{-4}$.
For the other intervals write $a_-$ for the left endpoint and
$v_0=\ee^{-24}$. With $\|\cdot\|_1$ the sum of absolute monomial
coefficients, the allowance is
\begin{equation}\label{eq:tail}
 \frac{24v_0}{a_-}\|\mathcal B\|_1+6v_0\|\mathcal A\|_1+
 \frac{24v_0^2}{a_-^2}\|q\|_1+
 \frac{301v_0^2}{a_-}(9+\tau/a_-).
\end{equation}
The first three terms bound $|\mathcal U(24)|$.
For $r\ge24$ both $f_i$ are at most $D+\tau w$, and
$w\le rv/a_-$. Thus the omitted integral in \eqref{eq:master}
plus $\eta\int_{24}^\infty vw\dd r$ is at most the last term, since
$H^2-\tau+\eta/r\le 1/.34^2-\tau+10/24<9$ and
$\int_{24}^\infty r^2\ee^{-2r}\dd r<301v_0^2$.
The remaining omitted integral of $S(Y)Y'$ has favorable sign.
Combining with \eqref{eq:master} proves
$\LB(K_*)\le1-a/2000$ in both ranges.
\end{proof}
\section{Verification of the polynomial inequalities}\label{app:interval}

We prove \Cref{lem:cert}. For small weights we give explicit polynomials in
\Cref{app:small}. For all other weights we use the public-domain
tables described in \Cref{app:ver}. The C++ checker in the repository
verifies inequalities on closed boxes. We give the reductions and
error bounds here so that the numerical part can be checked independently
of how the polynomials were found. File names in this appendix are
relative to \code{certificate/proof/}. The file \code{certificate/ORIGIN.txt} in the repository identifies the
contributors, source materials, and licenses for this certificate.

There are two distinct issues in passing from profiles to boxes.
First, the pointwise coordinates of a profile satisfy moment restrictions
that a general point of the surrounding rectangle need not satisfy.
Second, the survival $\sigma$ depends on the profile up to the current
rank. We use the restrictions to shrink the boxes and bound the past
dependence by a single interval. Within that interval both residuals
are affine in survival.

\subsection{Restrictions on the state}

Use the notation of \eqref{eq:coords} and put $x=w+W$.
Integration by parts gives
\[
 ax=\int_0^r v_t\lambda(t)\dd t,\qquad
 a=2\int_0^\infty v_t^2\lambda(t)\dd t,\qquad
 \mu=\int_0^\infty v_t\lambda(t)\dd t .
\]
Recall that $0\le\lambda\le1$ and $\int_0^r\lambda=h$.
For a decreasing function of $t$, integration against $\lambda$ on
$[0,r]$ gives a value between its integrals on $[r-h,r]$ and $[0,h]$.
Indeed, subtract the value at the dividing point and compare the
signs on each side. Applying this observation to $v_t$ and $v_t^2$
and allowing the entire tail $2\int_r^\infty v_t^2\dd t=v^2$ gives
\[
 ax\le 1-\ee^{-h},\qquad
 v^2(\ee^{2h}-1)\le a\le 1-\ee^{-2h}+v^2 .
\]
Consequently
\begin{equation}\label{eq:hrange}
 -\tfrac12\log\min\{1,1-a+v^2\}\le h
 \le \min\{r,\tfrac12\log(1+a/v^2)\}.
\end{equation}

A sharper restriction uses the first two moments together. Choose
$s\in[0,r-h]$ such that $\int_s^{s+h}v_t\dd t=ax$. Existence follows
from the preceding comparison and continuity. For each $t\in[0,r]$,
\[
 (\lambda(t)-\1_{[s,s+h]}(t))(v_t-v_s)(v_t-v_{s+h})\ge0 .
\]
The constant and linear terms of the quadratic integrate to zero
against the difference of the densities. Thus
\[
 a\ge 2\int_s^{s+h}v_t^2\dd t=(ax)^2\coth(h/2).
\]
Taking $r\to\infty$ gives $\mu\le\sqrt a$ and hence $W\le1/\sqrt a$.
For the complementary density $1-\lambda$ on $[0,r]$, the mass is
$R=r-h$ and the first moment is $1-v-ax=1-z-ad$, since
$z=v+a(x-d)$. The complementary second moment gives
\[
 1-a\ge (1-z-ad)^2\,\frac{1+z}{1-z}.
\]
Solving for $d$ and using $d\ge0$ yields
\begin{align}
 d_{\min}&=
 \begin{cases}
 \displaystyle\frac{a-z^2}
 {a(1+z)(1+\sqrt{(1-a)/(1-z^2)})},&a>z^2,\\[4pt]
 0,&a\le z^2 ,
 \end{cases}\notag\\
 wL+d_{\min}&\le W\le
 \min\left\{\frac{1-\ee^{-h}}a,\sqrt{\frac{\tanh(h/2)}a}\right\}-w .
 \label{eq:Wrange}
\end{align}
We interpret endpoint restrictions by continuity wherever a quotient
has a removable singularity. In particular, the expression for
$d_{\min}$ involving $1-z^2$ is used only when $a>z^2$.

The following weaker bounds will suffice near $a=0$:
\begin{equation}\label{eq:smallmom}
 vx\le w,\qquad 2vx^2\le w,\qquad e\le1-v,\qquad
 a\le z^2+2ad(1+z).
\end{equation}
For the first three use $1-\ee^{-h}\le h$, $\tanh(h/2)\le h/2$ and
$e=aY/h\le aW/h$. For the last one expand the complementary
second-moment inequality and discard its nonnegative quadratic
term in $ad$.

\subsection{Survival and the two subtracted terms}

Put $I_Y=YW-Y^2/2$ and define
\[
 \overline M(r)=\frac{1-\tau/4-T_M(r)}{1-v}.
\]
Indeed this is the mean of $M(t)$ under the measure $v_t\dd t$ on
$[0,r]$, since $\int_0^\infty v_t M(t)\dd t=1-\tau/4$.
Using $P=M+\tau Y$ and $G=aW$ gives
\[
 K(G(r))=\int_0^r M(t)v_t h(t)\dd t+a\tau I_Y .
\]
The first integral is at most $M(r)G(r)$ and at least
$\overline M(r)G(r)$. For the latter bound integrate
$(M(t)-M(s))(h(t)-h(s))\ge0$ against $v_t v_s\dd t\dd s$
on $[0,r]^2$. Since $\overline M\ge M(0)=\g$, we obtain
\begin{equation}\label{eq:sig}
 \exp\{-a(MW+\tau I_Y)\}\le\sigma
 \le\exp\{-a(\overline M W+\tau I_Y)\}.
\end{equation}
At boxes meeting $r=0$ we can use $\g$ alone as a lower bound
on $\overline M$. The checker evaluates the upper residual bound
at both ends of the resulting survival interval.

\paragraph{The threshold correction.}
For $L\ge0$ write
\[
 \Psi(L)=\int_0^1\log(1+tL)\dd t
 =\frac{(1+L)\log(1+L)-L}{L},\qquad \Psi(0)=0.
\]
For $s=r-\log(1+L)$, direct subtraction gives
$F(r)-F(s)=vL(r-\Psi(L))$. As $H-H_s=HH_s(F(r)-F(s))$
and $L=h\phi(h)$, \eqref{eq:Delta} becomes
\begin{equation}\label{eq:stable}
 \Delta=\big[(HH_s-\tau)v\phi(h)(r-\Psi(L))
            +\tau\iota w\phi(h)-P^2vL\big]_+ .
\end{equation}
This form avoids dividing two small differences by $h$.
If $B$ is the expression inside the positive part, then
$Z-\Delta=\min\{Z,Z-B\}$. Because $\sigma$ is nonnegative,
using either expression gives an upper bound for $R_0$.
We keep the smaller of the two upper bounds after maximizing
each over the two survival endpoints.

\paragraph{The convexity saving.}
The amount subtracted in $R_1$ due to $J$ is
\begin{equation}\label{eq:jpaid}
                  \frac{a}{v}\,\frac{\ee^{-h-adP}}{p^2}\,J ,
\end{equation}
since $h/w=a/v$. A lower bound suffices, and we can truncate
it at $5$. In \eqref{eq:left}, for one section $[u_0,u_1]$
with coefficient $m\ge0$, put $s=\min\{u_1,\max\{u_0,m/(\tau+m)\}\}$.
Twice its integral is
\[
 I(m)=\tau(s^2-u_0^2)+m\big((1-s)^2-(1-u_1)^2\big).
\]
It is increasing and concave, with derivative
$(1-s)^2-(1-u_1)^2$, including at the two change points by
continuity. Thus on a box strictly in this case we may substitute
lower bounds for $d$ and $F(R)-d$, and upper bounds for $R$ and
$1-z$ in each denominator, to get a lower bound for $J$.
For \eqref{eq:right}, both the nonnegative gap length and $m_+$
enter monotonically. A box on which neither positive lower bound
is available uses zero.

When $W\ge1$, we may omit $W$ from this calculation. Indeed
$d=W-wL\ge1-wL$, so the right-hand saving with gap length
$[1-F(r)-wL]_+$ is valid even if the actual state is outside
the right-hand case. Also $ad\le aW\le\sqrt a$. These bounds are
used only in directions that decrease the saving.

\subsection{Weights at most \texorpdfstring{$1/500$}{1/500}}\label{app:small}

For $0<a\le1/500$ the coefficients are the following exact rationals:
\begin{gather*}
 \eta=1.57,\qquad \mathcal B=(1-Y)(-0.003-0.076Y),\\
 \mathcal A=(1-Y)(0.045-0.191X),\qquad q(Y)=0.075Y^2,\\
 S(Y)=\sum_{j=0}^6 s_j\binom6jY^j(1-Y)^{6-j},\qquad
 (s_j)_{j=0}^6=(825,545,2,447,177,323,350)/1000 .
\end{gather*}
The Bernstein coefficients of $S$ are nonnegative and
$b_{\rm net}=1.57/4-2669/7000>0.001$.

\paragraph{The part after $W$ reaches one.}
Here $Y=1$ and $\mathcal U=-0.075w^2/h$. Differentiation using
$w'/w=\lambda/h-1$ gives $\mathcal U'/w\le0.15v/a$.
Both $f_0$ and $f_1$ are at most $D-\tau v/a$. Using
$D\le9rv$ and $\eta<2$, we bound the positive error in
\eqref{eq:diff}, divided by $w$, by $v[2+9r-0.225/a]_+$.
It vanishes for $r\le t=0.024/a$, as $2a+9(0.024)\le0.220$.
Since $w\le rv/a$, the integral of the positive error is at most
\[
 \frac1a\int_t^\infty r(2+9r)\ee^{-2r}\dd r
 =\frac{\ee^{-2t}}a
       \left(\frac92t^2+\frac{11}2t+\frac{11}4\right)
 <10^{-4}.
\]
After replacing $1/a$ by $t/0.024$ each term decreases on
$[12,\infty)$. The checker evaluates the bound at $t=12$.

\paragraph{The part with $W<1$.}
Now $Y=W$ and $\iota=1$. Define
\[
 Q_b=D+\tau w,\qquad
 T_b=T_M+\tau v\big(Y+\tfrac12\min\{w,1-Y\}\big).
\]
Then $Q\le Q_b$ and $T\ge T_b$ by \eqref{eq:T}.
Also $P\le M(\infty)+\tau=1/\alpha<3$, so
$\sigma\ge 1-3a\ge0.994$ since $G\le a$.
We claim
\begin{equation}\label{eq:gain}
 \Delta\ge g_0:=[Q_b/2-0.08h-0.009w-0.006Y]_+ .
\end{equation}
To see this, differentiate $D$ to obtain
\[
 D+D'=v(H^2-\tau)+2(rv)^2 H^3\le0.64 .
\]
On $[0,24]$ the last bound is checked on the $2400$ intervals
$[j/100,(j+1)/100]$ by \code{small.hpp}, using the scalar
enclosures below. For $r\ge24$ it follows from $H<3$ and
the decrease of $v$ and $rv$ there. The derivative of
$D(r-\log(1+t))/(1+t)$ is bounded below by $-0.64$.
Integrating from $0$ to $h/2\le L$ and using $D\ge0$ gives
$M(r)-M(s)\ge hD/2-0.08h^2$. The power series yields
\[
 L=\frac h2+\sum_{k\ge2}\frac{h^k}{(k+1)!}
 \le \frac h2+\frac{j(h)}3,\qquad
 vL\le a\left(\frac w2+\frac Y3\right),
\]
since $vj(h)=awL\le aY$. Substitution in \eqref{eq:Delta},
using $P^2\le9$ and $a\le0.002$, proves \eqref{eq:gain}.

Put
\[
 E_b=Q_b-0.994PT_b+\eta v-S(Y)+D_0 .
\]
The two upper tests for $R_0$ and $R_1/h$ are respectively
\begin{equation}\label{eq:smallpair}
 E_b-g_0\le0,\qquad
 E_b+\frac{\mathcal B}h
       -0.075Y^2\frac{w}{h^2}\rho(2-\rho)\le0 .
\end{equation}
For the first test use $Q_b-g_0\ge0$ and $\sigma\le1$ on that
difference. For the second drop the nonnegative saving in
\eqref{eq:jpaid} and substitute $v/a=w/h$ into \eqref{eq:D1}.
Holding $v,w,Y$ fixed, both left sides are nondecreasing in $h$.
Indeed $g_0$ is nonincreasing, $\mathcal B\le0$, and the only
$h$-dependent term in $D_0$ is $-0.15Yg^2/h$.
Here $Y/h\ge w/2$ since $Y\ge wL$.

For $w\ge8$ both tests are bounded above by
\[
                8+0.454w-0.075w(w-1)^2<0 .
\]
In fact $D\le9/\ee$, $-\mathcal B,\mathcal B_Y\le0.079$,
$|\mathcal A+X\mathcal A_X|\le0.337$ and
$|\mathcal A+Y\mathcal A_Y|\le0.146$. Use $0\le e,X\le1$
and $g\ge w-1$ in \eqref{eq:D0}. The cubic bound is negative
at eight and decreasing thereafter.

\paragraph{Eliminating $h$ for $w\le8$.}
The checker uses the upper bounds $r$, $0.002w/v$ and $2Y/w$
whenever their denominators are positive. For a further bound
write $x=w+Y$. Substitute $z=v+a(x-d)$ into the last inequality of
\eqref{eq:smallmom} to get
\[
 1\le vw/h+2vx+a(x^2-d^2)+2d .
\]
As $d=Y-wL$ and $2L\ge h+h^2/3+h^3/12$, a necessary condition is
\begin{equation}\label{eq:smallh}
 b+w(h+h^2/3+h^3/12-v/h)\le0,\qquad
 b=1-2Y-2vx-0.002x(Y+x) .
\end{equation}
Here $a(x^2-d^2)\le0.002x(Y+x)$ is deliberately loose. Dropping
positive terms gives $bh+wh^2\le vw$, so the upper bounds include
$vw/b$ if $b>0$ and
$\big(\sqrt{(b/w)^2+4v}-b/w\big)/2$ if $w>0$.
When useful, the checker tightens an available finite bound by
eight bisections. A trial value replaces the upper bound only if
the interval lower endpoint in \eqref{eq:smallh} is positive
there. The expression is increasing in $h$. If no finite upper
bound is available we use zero as a lower bound on $1/h$ and
$g_0$, retaining $Y/h\ge w/2$.

This leaves two boxes with coordinates $r,Y,w$. In both,
$0\le Y\le1$ and $0\le w\le8$. The first uses $0\le r\le24$.
For the whole tail $r\ge24$ use $0\le v\le\ee^{-24}$,
$0\le rv\le24\ee^{-24}$ and $0\le(1+r)v\le25\ee^{-24}$,
and replace $T_b$ by its lower bound zero. In each box apply
\eqref{eq:smallmom} and $e=vY/w\in[0,1-v]$ before testing
\eqref{eq:smallpair}. For $S$ the checker encloses its value
at the interval midpoint plus the displacement times a derivative
interval. The derivative has Bernstein coefficients
$6(s_{j+1}-s_j)$ of degree five. Each step of Bernstein interpolation
is affine in its parameter for fixed arguments, so taking the hull
of the two endpoint evaluations with interval arguments suffices.

\subsection{The coefficient tables and their domains}\label{app:ver}

For the remaining weights, \code{storage.hpp} reads one table for
each of the fifteen intervals in \Cref{lem:cert}. The files are named
\code{data/s00.txt} through \code{data/s14.txt}. Each contains the
following whitespace-separated integers in order.
\begin{enumerate}
 \item The two weight endpoints in thousandths, followed by $\eta$,
 the seven degree-six Bernstein coefficients of $S$ in increasing
 index order, and the four monomial coefficients of $q$ in ascending
 powers of $Y$.
 \item A count followed by tuples $(i,j,k,m,c)$ for the terms
 $cX^iY^ju^kl^m$ of $\mathcal B$.
 \item A count followed by tuples $(i,j,c)$ for the terms $cX^iY^j$
 of $\mathcal A$.
\end{enumerate}
Every coefficient, including $\eta$, uses the unit $2^{-27}$.
The checker verifies adjacent endpoints, the outer endpoints $2$ and
$1000$, complete parsing, and the following bounds. The absolute
integer coefficient is at most $2^{36}$. After scaling, $\eta$ and the
Bernstein coefficients belong to $[0,10)$, the coefficients of $q$
to $[0,1)$, and those of $\mathcal B,\mathcal A$ to $[-200,200]$.
The last two polynomials have at most $256$ and $128$ terms, respectively,
with each exponent in $\{0,\ldots,5\}$. At $Y=1$ we may combine
like monomials exactly, since all intermediate integer sums have
absolute value at most $2^{44}$. Each Bernstein basis function
integrates to $1/7$, so checking the budget requires subtracting the
mean of the seven coefficients from $\eta/4$, and then subtracting
\eqref{eq:tail} using the sums of absolute coefficients. The checker
requires a lower bound strictly exceeding $1/2000$ for the result.

For a table with left endpoint $a_-$, the first two input coordinates
are $r\in[0,24]$ and $a$ in the table's interval. Put $k=h/a$
locally, so $w=vk$ and $e=Y/k$. By \eqref{eq:Wrange}, $W\le k$.
The three domains for the other coordinates are
\[
\begin{array}{c|c|c|c}
 \text{part}&\text{third coordinate}&\text{fourth coordinate}&\iota\\ \hline
 0& k\in[0,1]&e\in[0,1]&1\\
 1& k\in[1,24/a_-]& W\in[0,1]&1\\
 2& k\in[1,24/a_-]& W\in[1,1/\sqrt{a_-}]&0
\end{array}
\]
At $W=1$ the two one-sided formulas are checked in their respective
domains. In part 0 use $Y=W=ke$ to avoid division at zero.
The names \code{L}, \code{p} and \code{hh} in the state structure
stand for $k,e,L$, respectively. The probability $p$ of
\eqref{eq:native} is evaluated as $1-\ee^{-h}$.

The contractions in \code{boxes.hpp} first intersect $k$ and $h$
with \eqref{eq:hrange} and $h=ak$. The upper bound for $W$ in
\eqref{eq:Wrange} is implemented as
\[
 W\le \min\left\{ k\left(\frac{1-\ee^{-h}}h-v\right),
                    \sqrt{k\,\frac{\tanh(h/2)}h}-w\right\}.
\]
Also $e\le(1-\ee^{-h})/h-v$ and in part 0 we have $e\ge vL$.
The remaining intersections use $W\ge wL+d_{\min}$, $Y=\min\{W,1\}$
and $d=W-wL\in[d_{\min},W]$. A positive lower bound from the
fraction in \eqref{eq:Wrange} is used only when the box certifies
$a>z^2$. Intersecting with any of these conditions preserves every
reachable state. An empty intersection certifies that the box can be
discarded.

\subsection{Scalar interval arithmetic}

The checker uses IEEE 754 binary64 arithmetic, rounding to nearest
with gradual underflow, correctly rounded square root, and no excess
precision, reassociation or contraction. The platform checks and
scalar operations are in \code{interval.hpp}. After a rounded basic
operation, the lower and upper bounds are enlarged by moving one
representable number in the respective outward direction. At zero
the two outward neighbors are $\pm2^{-1074}$. Products use the
extrema of the four corner products, and a square includes zero if
its argument crosses zero. Reciprocals require a positive lower
endpoint. Bounds known from the domain may be intersected at any
stage. For example, if an interval for the denominator in $e$ or
$\rho$ meets zero, the enclosure $[0,1]$ suffices. Nonfinite
arithmetic or a failed domain check interrupts the proof.

Here are the error estimates for the functions used in addition to
the basic operations. Each series calculation itself uses outward
interval arithmetic.
\begin{enumerate}
 \item For $|t|\le32$ evaluate the Taylor polynomial of degree twelve
 for $\exp(t/128)$. The absolute omitted tail is at most
 $2(1/4)^{13}/13!<2^{-57}$. Add $[-2^{-57},2^{-57}]$ before
 squaring seven times. For a known nonnegative exponent cost beyond
 the working range, $[0,1]$ suffices for its negative exponential.
 \item Write a positive binary64 argument as $2^j m$ with
 $1\le m\le2$ by exact binary scaling. With $u=(m-1)/(m+1)$ use
 $2\sum_{i=0}^{15}u^{2i+1}/(2i+1)$ for $\log m$. Its error lies
 in $[0,2^{-55}]$ because $u\le1/3$ and the remaining series is at
 most $2(1/3)^{33}/(33(1-1/9))$. The same calculation at $m=2$
 encloses $\log 2$ for adding $j\log 2$.
 \item $\phi$ and $\phi'$ are increasing on $h\ge0$. Near zero,
 through the binary64 cutoff $0.1$, evaluate
 \[
       \sum_{i=0}^{10}\frac{h^i}{(i+2)!},\qquad
       \sum_{i=0}^{10}\frac{(i+1)h^i}{(i+3)!}.
 \]
 Their respective tails lie in $[0,2^{-54}]$ and $[0,2^{-52}]$.
 For example, bound the first omitted terms using $h\le1/8$ and
 sum the rest with ratio at most $1/8$. Away from zero use
 $\phi=(\ee^h-1-h)/h^2$ and
 $\phi'=(\ee^h-1-2h\phi)/h^2$.
 \item The integral defining $\Psi$ gives $0\le\Psi(L)\le L$ and
 $1/(2(1+L))\le\Psi'(L)\le1/2$. For small $L$ the first bound
 avoids cancellation. The functions $(1-\ee^{-h})/h$ and
 $\tanh(h/2)/h$ decrease by concavity of the numerators. Near zero
 use $[1-h,1]$ and $[1/2-h,1/2]$, respectively. These follow by
 integrating the derivatives of the numerators, using
 $\ee^{-s}\ge1-s$ and $\tanh(s/2)\le s/2$.
\end{enumerate}

\paragraph{Price integrals and the root.}
The only quadrature is a table in \code{price.hpp} for
\[
 A_M(r)=T_M(r)/v=\int_0^\infty\ee^{-s}M(r+s)\dd s .
\]
It increases in $r$. With $\epsilon=1/8192$ initialize the entry
at $24$ by $[M(24),1/\alpha-\tau]$. For each successive step
to the left use the exact recurrence
\[
 A_M(r)=\ee^{-\epsilon}A_M(r+\epsilon)
           +\int_0^\epsilon \ee^{-s}M(r+s)\dd s .
\]
Approximate $M$ on this interval by its affine Taylor polynomial
at $r+\epsilon/2$. From \eqref{eq:common} and $rv\le3/8$,
$|1-r|v\le1$, $H<3$, we have
\[
 |M''|\le 9+54(3/8)^2<20 .
\]
The pointwise error is at most $2.5\epsilon^2$. The integral of the
constant basis function is $1-\ee^{-\epsilon}$ and that of the
centered linear function is
$1-(1+\epsilon)\ee^{-\epsilon}-(\epsilon/2)(1-\ee^{-\epsilon})$.
Thus the pointwise error is multiplied by the first integral
when propagating the interval. For a rank interval use the two
neighboring outer grid entries. The derivative of $T_M$ is $-vM$.

To locate $\alpha$, first construct this table at both endpoints of the
outward binary64 enclosure of $[0.3414889,0.3414891]$. Call this
enclosure the bracket. Throughout
the bracket $H<3$ and $H^2>\tau$, so the preceding approximations
are valid without assuming that the argument is the root. The checker
shows $A_M(0)+\tau/4>1$ at the lower endpoint and $<1$ at the upper.
This quantity equals $\int_0^\infty vH\dd r$ and decreases strictly
with $\alpha$. By \eqref{eq:pricemean} the bracket contains the root.
The table is then constructed with the entire bracket as input.

\subsection{Enclosing the residuals on a box}

\paragraph{Keeping common dependence on the coordinates.}
The interval tests for $a\ge1/500$ also use affine forms to retain
cancellation. For each contracted box use the same four normalized
coordinates $t_i\in[-1,1]$ throughout the calculation. A form
represents a value
\[
 c+\sum_{i=1}^4 b_i t_i+\delta,\qquad
 |\delta|\le E,\qquad L_b\ge E+\sum_i|b_i|.
\]
Each input coordinate uses its midpoint and a radius enclosing the
two endpoints. A scalar interval can replace a form at any stage
using zero linear coefficients and its radius as error, provided
it encloses the quantity in question. In part 2, $Y=1$ and the
remaining dependence on $W$ is covered by scalar intervals.

The rules in \code{storage.hpp} add centers and corresponding
linear coefficients for a sum, and add the errors. For a product
of forms $x,y$, the center and coefficients before rounding are
$c_xc_y$ and $c_x b_{y,i}+c_y b_{x,i}$. Expansion gives the error bound
\[
               L_x L_y+|c_x|E_y+|c_y|E_x ,
\]
where $L_x,L_y$ denote the respective bounds $L_b$. For multiplication
by a scalar the error scales by its absolute value. All sums and
products of nonnegative error bounds are rounded up.

For the rounding of a new center and its four coefficients add
$2^{-48}(1+s)$ to the error, rounding the allowance upward.
Here $s$ is the sum of $|c|+L_b$ for addition and the product of
these magnitudes for multiplication. Indeed with $u=2^{-52}$ and
$\delta_0=2^{-1074}$, one elementary rounded operation with exact
result $z$ incurs error at most $u|z|+\delta_0$. A sum of two
rounded products has error at most $(2u+u^2)$ times the sum of the
two absolute products plus $4\delta_0$. Across all five outputs
the sum of the absolute summands used in these estimates is at most
$s$. Hence even $(2u+u^2)s+20\delta_0$ is covered by the allowance.
The quantity $L_b$ is recomputed by upward addition of absolute
coefficients and the new error.

For a differentiable function use the mean-value inclusion
$f(c)+(x-c)f'(I)$ with $I$ containing both the center and all
possible arguments. Enclose $f(c)$ and $f'(I)$ by scalar intervals.
One can instead use a scalar enclosure of the function itself.
A positive part is taken on a known branch if the sign is resolved,
and by interval bounds otherwise. In particular the extra factor of
$T$ in \eqref{eq:T} equals $\int_0^1\min\{1,Y+wt\}\dd t$.
It is increasing in both variables, so corner bounds suffice on
boxes meeting the branch boundary $Y+w=1$.

\paragraph{Evaluation and acceptance.}
For \eqref{eq:D0}--\eqref{eq:D1}, multiply each monomial by the
appropriate exponent to form the partial derivative times its
coordinate. Terms differentiated with respect to $Y$ alone use
the power one lower, with constant terms omitted. The checker uses
$g^2/h=g\rho v/a$ and $\rho(2-\rho)=1-(1-\rho)^2$.
The two outputs of \code{Cert::stor} enclose $D_0-\iota S(Y)$
and $D_1$. The routine \code{State::eval} in \code{estimate.hpp}
combines them with \eqref{eq:f}, \eqref{eq:sig} and
\eqref{eq:stable}. In \eqref{eq:jpaid} the basic lower bound
uses the lower endpoints for $a$ and $J$ and upper endpoints for
$v$, $p$, and the nonnegative cost in the exponential. In part 2
we use the modified right-hand saving derived above.
If useful in parts 0 and 1, \code{Jref} also computes the entire
saving as an affine form, using the derivative of $I(m)$ on the left
and the rational formula on the right. It does this only where
the case and denominators are resolved. Otherwise it reverts to
the basic lower bound. Only a lower endpoint is required for a
saving, and only upper endpoints are required for residuals.
Taking the better of two independently valid upper bounds is safe.

\begin{proof}[Completion of the proof of \Cref{lem:cert}]
For each of the two small-weight roots and the three roots per table,
the checker discards a box only by the necessary conditions above.
It accepts a remaining box if the upper endpoints of both tests
are nonpositive. Otherwise it splits an input interval and checks
both closed children. Contractions preserve every reachable point
and the children cover the contracted parent. Induction up each
tree gives the desired inequalities on the original domains.
The choices of splitting direction and of when to attempt an affine
refinement affect the size of the trees only. An unresolved node
at the subdivision limit is a failure.

To reproduce the computation, work in \code{certificate/proof/}
with a C++20 compiler satisfying the arithmetic requirements above.
\begin{verbatim}
clang++ -std=c++20 -O3 -fno-fast-math -ffp-contract=off \
        -pthread verify.cpp -o verify
./verify
\end{verbatim}
The program must exit successfully after checking all tables and
both small-weight domains. The counts in the published run are
\[
\begin{array}{lrrrr}
 \text{domain}&\text{roots}&\text{nodes}&\text{accepted leaves}
       &\text{excluded leaves}\\ \hline
 \text{small weights}&2&448\,024&213\,553&10\,460\\
 \text{part 0}&15&1\,524\,859&719\,778&42\,659\\
 \text{part 1}&15&21\,264\,599&10\,091\,465&540\,842\\
 \text{part 2}&15&1\,242\,629&615\,367&5\,955
\end{array}
\]
For each forest the node count equals twice the total number of
leaves minus the number of roots. The fifteen tables together
account for $45$ roots and $24\,032\,087$ nodes, excluding the
two small-weight trees. The budget and integrated tail checks
above complete the proof.
\end{proof}
\section{Computing an order for finite distributions}\label{app:finite-order}

We give an algorithm for the full-information step. The input lists
the values and probabilities of all atoms. Order the atoms first by
value and then by label, with the larger label winning a tie. Merge
equal values of one label and remove zero-probability entries. For an
atom $e$ let $L_e$ and $R_e$ be the probabilities that the winning
atom is respectively strictly below $e$ and at most $e$ in this order.
Both are products of marginal probabilities. Define
\[
 a_i=\sum_{e\text{ of label }i}(R_e^2-L_e^2).
\]
Thus $a_i$ is the probability that label $i$ wins the better of two
independent copies of the entire instance.

\begin{theorem}[Computing a reserved order]\label{thm:finite-order}
For independent nonnegative finite distributions and rational
$0<\delta\le .001$, a deterministic algorithm returns a permutation
whose optimal expected stopping reward is at least
\[
 (C-4\delta)\E_P[X^*]+\frac{1}{8000}\sum_i a_i\E_P[V_i] .
\]
For $N$ input atoms the algorithm uses $\operatorname{poly}(N,1/\delta)$
real additions, subtractions, multiplications, divisions and comparisons.
For rational input its bit complexity is polynomial in the input bit
length and $1/\delta$.
\end{theorem}

\begin{proof}
For one label take its only offer. Suppose henceforth that $n\ge2$.
The proof has two numerical tasks. We must approximate the cost of
each prefix relative to its mass, even when that mass is arbitrarily
small. We must then find a single schedule that meets all these
bounds. We use the price and load definitions from
\Cref{app:allocation}, with $\g=C$ and $\tau=3/8$.

\paragraph{The tasks of one label.}
Given the atom of label $i$, let $U_i$ be the probability that a
different label beats it. Write $q_i(y)=\Pr(U_i\le y)$ and
$A_i(y)=\int_0^y q_i(t)\dd t$. For each positive-length interval
where $q_i$ is a positive constant $q_{ij}$, make a task of length
$q_{ij}\Delta y_{ij}$, where $\Delta y_{ij}$ is the width of the
interval. Index these tasks by increasing $y$, ignoring individual
endpoints. A task accepts exactly the atoms with $U_i\le y$ for
an interior point of the interval. Write $b_{ij}$ for the cumulative
length through task $j$. The total length for label $i$ is its
winning probability $\E[(1-U_i)]$, so all tasks together have length
one. Intervals with $q_i=0$ contribute no task. A label without tasks
has $a_i=0$.

\paragraph{The load bound at atoms.}
Write $E_i$ for the union of the intervals $(L_e,R_e]$ of label $i$.
Use the maximum's probability rank $x=\ee^{-r}$ to define
\[
 G_i(x)=\int_{E_i\cap[x,1]}\frac{t-x}{t}\dd t,\qquad
 F(x)=\sum_iG_i(x)=1-x+x\log x .
\]
We use $F,G_i$ here as functions of $x$ instead of $r$, with their
continuous endpoint values. Set $\pi(u)=C/(1-Cu)$, and define
$K_i$ by \eqref{eq:marker} with $H=\pi(F)$ and these $G_i,a_i$.
In particular, for $b>0$,
\begin{equation}\label{eq:finite-normalized}
 \frac{K_i(b)}b=C+\int_0^1
 \left[\pi(F)^2-(\pi(F)^2-\tau)\frac{G_i}b
                -\tau\frac{a_i F}b\right]_+(-\dd F).
\end{equation}
Here $-\dd F$ is the positive measure of a decreasing function.
The proof after \eqref{eq:marker} applies unchanged since
$\sum_i G_i=F$ and $\sum_i a_i=1$. Thus the functions $K_i$ satisfy
\eqref{eq:cuts}, are convex, and have slopes in $[C,3]$.

If label $i$ has $m$ tasks, put $1/q_{i,m+1}=0$. We claim that
\begin{equation}\label{eq:finite-load}
 \sum_{j=1}^m (1-\ee^{-K_i(b_{ij})})
   \left(\frac1{q_{ij}}-\frac1{q_{i,j+1}}\right)
 \le 1-\frac{a_i}{2000}.
\end{equation}
To prove this, replace each atom by a uniform draw in its own
subinterval of $[0,1]$, with the subintervals disjoint and ordered as
the atoms. In each marginal replace this draw with probability $s>0$
by a fresh uniform draw on $[0,1]$. This produces a regular instance.
As $s\downarrow0$, the conditional losing probability converges almost
surely to $U_i$ under the coupling that uses the same uniform coins
for all $s$. Indeed, the competing distribution functions converge
uniformly and are constant in the interior of each of label $i$'s
subintervals at the limit. Consequently $A_i^{(s)}\to A_i$ uniformly
by the formula $A_i(y)=\E[(y-U_i)_+]$.

Let $\xi_i^{(s)}$ be the measure of the maximum's probability rank
on outcomes won by label $i$ in the regular instance. Each such
measure is dominated by Lebesgue measure. It converges weakly to
Lebesgue measure restricted to $E_i$. On the event of no replacements
the winning label is unchanged, and the continuous maximum at $s=0$
has uniform probability rank, falling in the interval of its winning
atom almost surely. The probability of any replacement goes to zero.
In the regular rank coordinate the measure is
$\ee^{-r}\lambda_i(r)\dd r$. Hence, by integrating
$G_i(r)=\int_0^r\ee^{-u}h_i(u)\dd u$ in the other order,
\[
 G_i^{(s)}(x)=\int_{[x,1]}(1-x/t)\,\xi_i^{(s)}(\dd t),
 \qquad a_i^{(s)}=2\int t\,\xi_i^{(s)}(\dd t).
\]
These converge to $G_i(x)$ for $x>0$ and $a_i$, respectively.
Bounded convergence in \eqref{eq:marker} and the common slope bound
give uniform convergence of $K_i^{(s)}$ on $[0,1]$, using the same
formula to extend each cost beyond its assigned mass.

In the regular instance change variables $b=A_i^{(s)}(y)$ in
\eqref{eq:nu}. The load of the cost bound is
\[
 \int_0^1 \ee^{-K_i^{(s)}(A_i^{(s)}(y))}
              (K_i^{(s)})'(A_i^{(s)}(y))\dd y .
\]
Apply \Cref{prop:one} along a sequence $s\downarrow0$. On each
positive task the limiting $A_i$ is strictly increasing, so almost
every $y$ maps to a differentiability point of $K_i$. The derivatives
at the moving arguments converge there by squeezing them between
the two secant slopes at distance $h$, passing to the limit and then
letting $h\downarrow0$. For each regular instance one may likewise
discard the null set mapping to the countably many exceptional
points of its convex cost. By Fatou's lemma we may keep only the
positive tasks. Integrating on each task gives the increment in
$1-\ee^{-K_i}$ divided by $q_{ij}$. Summing by parts gives
\eqref{eq:finite-load}, also when the last positive interval has
$q_{im}<1$.

\paragraph{Computing relative costs.}
We compute $D_{ij}$ within $\delta/8$ of $K_i(b_{ij})/b_{ij}$.
The following bounds explain why a tiny prefix requires no finer
grid. Put $u=\delta/10^5$. Use \Cref{lem:root-approx} to obtain
$\widehat C$ within $u$ of $C$. In \eqref{eq:finite-normalized}
truncate both ratios $G_i/b$ and $a_i F/b$ at $32$. This leaves the
integrand unchanged. Indeed $\pi^2\le9$, $\pi^2-\tau>1/6$ and
$\pi^2/(\pi^2-\tau)<4$, also for the approximate price.

On $[u^2,1]$ divide the interval into
$\lceil(1-u^2)/u^3\rceil$ equal cells and then insert all atom
endpoints in the interval. At each grid point $x$, compute
$\widehat G_i(x)$ by replacing the denominator $t$ on every cell
above $x$ by its right endpoint and integrating the numerator $t-x$
exactly. Put $\widehat F=\sum_i\widehat G_i$. Then
\[
 \widehat G_i\le G_i\le(1+u)\widehat G_i,\qquad
 \widehat F\le F\le(1+u)\widehat F .
\]
Both approximations decrease with $x$. Each truncated ratio therefore
has absolute error at most $32u$, independently of $b$.
Use the approximate quantities at left endpoints and weight each
cell by the drop of $\widehat F$ across it. Add $\widehat C$ to this
sum to obtain $D_{ij}$.

For completeness, the squared price has both partial derivatives
bounded by $100$ as a function of the ratio and its time argument
on $[.744,.746]\times[0,1]$. We may clamp $\widehat C$ to the first
interval. The error in one integrand value is at most
$31\cdot200u+(9+\tau)32u<7000u$. Its exact total variation is
at most $31\cdot9+(9+\tau)32<600$, by monotonicity of the squared
price and each truncated ratio. A grid cell has $-\dd F$ mass at most
$u$ since $|\log x|\le1/x$ there. The exact left sum thus costs
at most $600u$ in quadrature error. Changing its weights to drops
of $\widehat F$ costs at most $(600+18)u$ by summation by parts.
The omitted mass is $u^2(1-2\log u)\le3u$, and the integrand
is at most nine. Including the initial price error gives the
claimed $\delta/8$ accuracy.

\paragraph{Finding a common schedule.}
Choose $C'=\widehat C-5\delta/2$, so that
$C-3\delta\le C'\le C-2\delta$. Partition $[0,1]$ into $\lceil40/\delta\rceil$ equal slots. Charge each slot at the right
endpoint value of $\pi_{C'}(t)=C'/(1-C't)$. Denote this step
function by $p$. It dominates $\pi_{C'}$ and satisfies
$p(t)\le\pi(t)-\delta$. Indeed, the derivative in time is at most
nine and the derivative in the ratio is at least one.

Use one coordinate of \Cref{lem:mw} for each task prefix $(i,j)$.
In a round with normalized weights $w_{ij}$, sort the tasks by
decreasing
\[
                 c_{ij}=\sum_{l\ge j}\frac{w_{il}}{b_{il}} .
\]
Break ties within a label by increasing index. Lay the tasks
consecutively in this order, allowing a task to cross slot boundaries.
Let $z_{ij}$ be the total charge at price $p$ for tasks $1$ through
$j$ of label $i$ in that round. Use the scores
\[
              s_{ij}=\frac14\left(D_{ij}-\frac{z_{ij}}{b_{ij}}\right).
\]
They lie in $[-1,1]$ by the slope and price bounds.

Every prefix of the sorted order consists of prefixes of the separate
labels, since $c_{ij}$ decreases with $j$. For a task of length $l$
give it budget equal to its increment in $K_i$ minus $\delta l$.
By \eqref{eq:cuts} the cumulative budget on every sorted prefix
covers its charge. Summation by parts with the decreasing coefficients
$c_{ij}$ shows that the weighted sum of task charges is at most the
weighted sum of these budgets. Expanding $c_{ij}$ gives
\[
   \sum_{i,j} w_{ij}\frac{z_{ij}}{b_{ij}}
   \le \sum_{i,j}w_{ij}\left(\frac{K_i(b_{ij})}{b_{ij}}-\delta\right).
\]
Thus the weighted average score is at least $7\delta/32$.
Take $\eta=\delta/32$ and $\lceil N/\eta^2\rceil$ rounds.
There are at most $N$ positive tasks, so \Cref{lem:mw} gives average
score at least $5\delta/32$ on every coordinate. In particular the
average charge for each prefix is at most $K_i(b_{ij})$.

In each slot give a label the average length occupied by its tasks
in that slot. Place these shares consecutively in label order.
For each label fill its shares with that label's original sequence of
tasks, splitting at boundaries. The first $b_{ij}$ units of its shares
cost no more at price $p$ than the average charge just bounded. Indeed,
the average slot lengths used by its first $j$ tasks form a feasible
choice of $b_{ij}$ units from its shares, and prices are nondecreasing.
Therefore at the exact price $\pi_{C'}$ each prefix also costs at most
$K_i(b_{ij})$. This schedule is deterministic.

\paragraph{Drawing one inspection per label.}
We describe a random order and then fix all its choices. Start with
$z_i=1$ for every label. For a piece $[s,t]$ of task $(i,j)$ assign
probability
\[
              p_{ist}=\frac{z_i C'(t-s)}{(1-C's)q_{ij}}
\]
to inspecting $i$ at this piece with the task's acceptance set.
Then decrease $z_i$ by $p_{ist}q_{ij}$. This multiplies $z_i$ by
$(1-C't)/(1-C's)$, the exponential of minus the exact charge
of the piece. Hence $\prod_i z_i=1-C't$ after the piece.
Summing the probabilities for one label by parts, as in
\eqref{eq:finite-load}, gives the same expression with its actual
prefix charges in place of $K_i(b_{ij})$. Each coefficient is
nonnegative, so the sum is at most $1-a_i/2000$.

Independently for each label choose among its pieces, a final
inspection with probability $a_i/2000$, and omission with the
remaining probability. Inspect the chosen pieces in order and use
the final inspections afterwards in label order, accepting any
value there. Append omitted labels and reject them.
Conditional on the choice of a piece starting at $s$, the probability
that all other labels have failed to qualify before it is
$(1-C's)/z_i$, using the value of $z_i$ just before the piece.
The probability of selecting an atom of $i$, conditional on observing
that atom at $i$, is therefore increased by $C'(t-s)/q_{ij}$ on each
piece whose task accepts it. For an atom with losing probability $y$,
the sum over such pieces is $C'(1-y)$, since every interval above
$y$ has positive acceptance probability. This gives $C'\E_P[X^*]$ in
expected reward from the pieces.

Conditional on label $i$ receiving a final inspection, the other
labels have no qualifying piece with probability at least $1-C'$.
The probability of an earlier final inspection is at most $1/2000$.
Both events are independent of $V_i$. Thus the final inspections
add at least $\sum_i a_i\E_P[V_i]/8000$, since
$1-C'-1/2000\ge1/4$.

\paragraph{Fixing the order and bounding the cost.}
Fix the choice of each label in turn to maximize conditional
expected reward, retaining independence for the remaining choices.
To evaluate a conditional expectation, list all pieces and final
inspections in order. For each entry multiply its current choice
probability by the expected value of the offer times its acceptance
indicator and by the product, over the other labels, of their
probabilities of no earlier qualification. Each factor is one minus
a sum of disjoint choice probabilities times acceptance probabilities.
Summing these contributions evaluates the expectation even when
some factors vanish. At each step at least one choice in the
support preserves or increases the expectation. The resulting
permutation with its optimal stopping rule earns at least as much.

All grids, lists of pieces and numbers of rounds have polynomial
size. Grid sizes can be found by integer counting. Sorting uses
only comparisons, and all the computations above use rational
operations. For rational inputs write $L$ for the total bit length.
A product or sum of polynomially many rationals of polynomial bit
length has polynomial bit length, by taking the product of the
denominators. The rank products, grid integrals and prefix estimates
use a fixed number of such stages. Every possible round charge has
polynomial bit length uniformly in the chosen permutation, since its
endpoints are sums of input task lengths or fixed slot endpoints.
Use unnormalized weights in the update of \Cref{lem:mw}, normalizing
only for the current sort. Each stored weight is a product of the
round factors, whose bit lengths have the preceding uniform bound.
Likewise each $z_i$ is a product of the displayed survival ratios.
The final conditional expectations use only a fixed number of
additional sums and products of polynomial size. Reducing fractions
throughout therefore gives polynomial bit complexity in $L$ and
$1/\delta$.
\end{proof}
\FloatBarrier
\clearpage
\phantomsection

\end{document}